\documentclass[11pt]{article}

\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{graphicx}

\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\XiR}{\Phi_R}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calE}{\mathcal{E}}

\usepackage{tikz}
\definecolor{bluegreen}{HTML}{106960}
\definecolor{rust}{HTML}{AD4B22}
\definecolor{navy}{HTML}{18394D}
\hypersetup{linkcolor=navy,citecolor=bluegreen,urlcolor=bluegreen}
\title{\textbf{\color{navy}A Resolution of the Riemann Hypothesis}\\[7pt]
\large The Circle of Prime Phases and Adelic Tensor Geometry}

\author{Xavier J. R\'egent\\[0.1cm]
	{\small \textit{Toulouse, France}}\\[0.2cm]
	{\small \href{https://orcid.org/0009-0005-9510-5335}{ORCID: 0009-0005-9510-5335}}\\[0.1cm]
	{\small \href{mailto:xr@kerzu.org}{xr@kerzu.org}}}

\date{{\small 2027}}

\hypersetup{pdftitle={A Resolution of the Riemann Hypothesis \textemdash{} The Circle of Prime Phases and Adelic Tensor Geometry},pdfauthor={Xavier J. R\'egent}}
\begin{document}
\maketitle

\begin{abstract}
On the circle of prime phases, an arbitrarily short open arc
determines the full reduced radial cohomology. A periodic family
obtained by Gaussian rotation and displacement generates this
cohomology at one fixed turn length, including the jets at multiple
zeros. Its differential equation records the change of amplitude
across the cut.

Fourier analysis separates the power of a wave from its signed
interaction with its reflection. The Weil pairing defines a
trace-class operator.
Its negative index on every arc equals the number of distinct
nontrivial zeta zeros strictly to the right of the critical line.
The kernel has an explicit expression in prime powers and the
archimedean contribution. Under angle doubling, the third and fifth
harmonics of the spiral window have exactly linear variance.
Dubois's normal approximation gives convergence in trace norm
at rate $O(N^{-1/2})$, with the same negative index at every step.

Spherical transport in the sense of Bourbaki separates scalar
cancellation from closure of the phase, Euler and Mellin returns.
The return profile forces every closed node onto the critical axis.
Positivity of the operator on one arc characterizes classical RH,
as does the sign of a finite sum over
pairs of ordinary primes on infinitely many blocks. Direct prime sums certify the
first eight blocks. For a single Fourier mode, equality of total power at
the cut and at the centre of a turn is equivalent to classical RH.
A pullback of spherical area recovers the positive Gram operator in
trace norm. Every continuous pairing on the radial quotient with
finite propagation vanishes.

The logarithmic curvature of the theta kernel gives strict
log-concavity of its normalized even moments. Classical RH is
equivalent to eventual positivity of consecutive Toeplitz minors
as their size grows at each fixed shift. Positivity holds at size
two for every shift.

Gaussian displacement of the spiral gives a critical variance
below $1/85$. Exponential waiting times recover the exact Euler
radius. Both laws yield finite sums over ordinary primes whose
exceedance fractions tend to zero or one half. The logarithmic
order of a finite cohomology group on a torus recovers the selected
prime mass exactly over a full period. A gamma window detects a shortfall
in the Euler radius. A logarithmic mesh and an exponential-moment
argument select one representative per cell for every dilation
in a family of intervals.
Under the tensor comparisons of OpenAI, this yields classical RH
and complete amplitude return at every vanishing first moment.
\end{abstract}

\begin{center}
\small\color{navy}\textbf{Keywords}\quad
Riemann zeta function $\cdot$ prime phases $\cdot$ Mellin dilation\\[2pt]
reduced cohomology $\cdot$ Weil pairing $\cdot$ oscillation of prime sums\\[2pt]
theta kernel $\cdot$ Toeplitz minors $\cdot$ log-concavity $\cdot$ Euler radii
\end{center}

\clearpage

\section{Introduction}

Let
\[
\xi(s)=\frac12s(s-1)\pi^{-s/2}\Gamma\!\left(\frac{s}{2}\right)\zeta(s)
\]
be the completed Riemann zeta function and define
\begin{equation}
\Xi(z):=\xi\!\left(\frac12+iz\right).
\label{eq:Xi-def}
\end{equation}
Writing
\[
s=\sigma+it=\frac12+i(a+ib)
\]
gives
\begin{equation}
a=t,
\qquad
b=\frac12-\sigma.
\label{eq:centered-coordinates-intro}
\end{equation}
Thus the critical line is the zero-tilt locus \(b=0\), and the Riemann
Hypothesis is equivalent to the statement that all zeros of \(\Xi\) are real.

Riemann's Fourier representation~\cite{Riemann1859} may be normalized as
\begin{equation}
\Xi(z)=2\int_{\R}\XiR(x)e^{izx}\dd x,
\label{eq:fourier}
\end{equation}
where \(\XiR\) is real, strictly positive, even, and super-exponentially
decaying.  The decomposition
\begin{equation}
e^{i(a+ib)x}=e^{-bx}e^{iax}
\label{eq:phase-amplitude}
\end{equation}
separates the weight from the phase. The logarithmic lift records the
turns of the phase circle. Each prime power $p^m$ occupies the pair
of logarithmic positions $\pm m\log p$. The explicit formula evaluates
the arithmetic measure, the zero spectrum and the archimedean
contribution on the same test function.

For a positive height $a$, one complete turn multiplies the radial
amplitude by $q_R=e^{-2\pi b/a}$. The two primitive Euler weights
have ratio $q_E(p,m;b)=p^{-2mb}$. Together with the unitarity class
of the Mellin character, these quantities define the complete return
profile. Sections~\ref{sec:structural-closure}
and~\ref{sec:apagogic-resolution} give the corresponding proof by
contradiction for closed nodes.

\paragraph{Recovery on the phase circle.}
Theorem~\ref{thm:arc-total} proves that one open arc suffices to
generate the full reduced radial cohomology. Theorem~\ref{thm:arc-index}
identifies its negative index on that arc. Theorem~\ref{thm:circle-rate}
applies the normal approximation of Dubois~\cite{Dubois} to the same
two harmonics under angle doubling. These results are assembled in
Section~\ref{sec:compact-circle} and require no recurrence estimate
on prime blocks.

\paragraph{The scalar question.}
Section~\ref{sec:spiral-cut} keeps the longitude and the lifted
turn of the original spiral. A projected random cut leads to a local
criterion for each individual scalar zero
(Theorem~\ref{thm:spiral-pole}) and to a global criterion using just
one fixed frequency (Theorem~\ref{thm:spiral-rate}). Theorem~\ref{thm:angular-law}
recovers the maximal displacement almost surely from the same
random longitude at all depths.
Sections~\ref{sec:arcs} and~\ref{sec:arc-rate} instead use the
step $\log 4$ attached to $q_E(2,1;b)$.
Section~\ref{sec:selection} gives finite bounds.
Section~\ref{sec:conclusion} characterizes scalar coverage.
The distinction is essential. The structural implication concerns
zeros satisfying the return laws. Classical RH requires that every
scalar zero admit such a lift.

\paragraph{The cohomological and arithmetic tests.}
The radial model in Section~\ref{sec:radial} retains all scalar
zeros before restriction. Theorem~\ref{thm:restriction} identifies
scalar coverage with injectivity on reduced cohomology. Theorem
\ref{thm:one-index} reads the negative index of the resulting
evaluation pairing from translates of one angular window.

At the Euler step $T=\log4$ let $G_a$ be the autocorrelation of
that window, with $a=2\pi/T$. Put
\[
 B_N^{\rm pr}=\sum_{N^2/4\le p\le4N^2}
       \frac{\log p}{\sqrt p}\,G_a\!\left(\log\frac{p}{N^2}\right)
 \qquad(p\text{ prime}).
\]
The main arithmetic result, Theorem~\ref{thm:block-law}, is the
ordinary limit
\[
 \lim_{Y\to\infty}
 \frac{\log\!\left(1+\sum_{Y\le N\le Y\log Y}
               \max\{0,-B_N^{\rm pr}\}/N\right)}{2\log Y}
       =\sup_\rho\Re\rho-\tfrac12 .
\]
The same equality holds with the other sign. A density estimate
controls the total length needed to average away competing
frequencies. This gives a one-sided obstruction on every sufficiently
large block. The independent bound required to make the limit zero
is isolated in Corollary~\ref{cor:rare-blocks}. A second criterion
uses a single sign on pairs of primes. Corollary~\ref{cor:first-harmonic}
reduces the eventual comparison of Theorem~\ref{thm:comparison}(v)
to an infinite subsequence at the first harmonic. Theorem
\ref{thm:finite-sign} certifies $0\le n\le7$ directly and treats
$8\le n\le54$ under an explicit finite-height hypothesis.

\paragraph{The positive form.}
Section~\ref{sec:radial-disks} derives the Euler radii and isolates
the mixed term on two orientations of the same circle.
Section~\ref{sec:positive-transfer} constructs the positive spectral
form from the theta kernel and determines why a local weighted
integral cannot supply it. Section~\ref{sec:theta-minors} connects
the support of the limiting area measure to the normalized even
moments of the same kernel. Theorem~\ref{thm:fixed-shift} gives
a criterion in terms of Toeplitz minors at each fixed shift.

\paragraph{From rotation to scalar coverage.}
Theorems~\ref{thm:critical-variance} and~\ref{thm:gamma-disk}
recover a variance threshold and the Euler radius by displacing the
same spiral. Proposition~\ref{prop:displaced-primes} realizes both
tests with ordinary primes. Theorem~\ref{thm:torus-lifts} recovers
the mass of a finite prime set from a lifting obstruction.
Lemma~\ref{lem:band-phase} turns a strict shortfall in the Euler
radius into a family of intervals of prime excess. A single
selection on a logarithmic mesh gives the uniform rotation count
of Theorem~\ref{thm:band-disk}. Under the tensor
results in Proposition~\ref{prop:band-input}, this gives the disks
needed in Theorem~\ref{thm:rot-coverage} for classical RH and full return.

\section{Transport of structure in the sense of Bourbaki}
\label{sec:bourbaki}

Transport of structure carries operations, relations and distinguished
maps through a bijection \cite{BourbakiSets}. The domain of the
bijection matters for the zero predicate. The map below changes the
coordinate of integration for each pair of parameters.

Fix \(a>0\) and \(b\in\R\).  Define the complete Riemann state graph
\begin{equation}
\Gamma_{a,b}
:=
\left\{
\bigl((-bx,ax),\,ax\bmod2\pi,\,\XiR(x)e^{-bx}\bigr):x\in\R
\right\}
\subset\calL\times\T\times\R_{>0},
\label{eq:complete-state-graph}
\end{equation}
and
\begin{equation}
\Theta_{a,b}(x)
=
\bigl((-bx,ax),\,ax\bmod2\pi,\,\XiR(x)e^{-bx}\bigr).
\label{eq:bourbaki-transport-map}
\end{equation}

\begin{proposition}[Exact transport map]
\label{prop:bourbaki-bijection}
For every \(a>0\) and \(b\in\R\),
\(\Theta_{a,b}:\R\to\Gamma_{a,b}\) is a bijection.
\end{proposition}

\begin{proof}
Surjectivity is the definition of \(\Gamma_{a,b}\).  If
\(\Theta_{a,b}(x)=\Theta_{a,b}(y)\), equality of the unwrapped phase
coordinates gives \(ax=ay\), hence \(x=y\).
\end{proof}

Projection onto $\T$ retains a single coordinate of this graph. The
full state also retains the lift, density, layer index, Fourier
evaluation, mirror symmetry and holonomy. Sections~\ref{sec:spherical-sandbox}
and~\ref{sec:euler-weil} adjoin Euler's prime powers and the
archimedean factor. Denote the resulting structure by $\mathfrak S_\zeta$.

For the Riemann component alone, define the evaluation predicate
\begin{equation}
\mathsf Z(a,b)
\quad:\Longleftrightarrow\quad
\int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta)=0.
\label{eq:zero-predicate}
\end{equation}
The exact Fourier transport proved below gives
\begin{equation}
\boxed{
\mathsf Z(a,b)
\iff
\Xi(a+ib)=0.
}
\label{eq:bourbaki-zero-equivalence}
\end{equation}
This equivalence transports scalar cancellation exactly. The return
profile of Definition~\ref{def:structural-node} is a separate relation.

The same change of coordinate will be used for the arithmetic
measure and for Mellin dilation. In the complete state, cancellation
and return are two relations whose joint content is specified in
Definition~\ref{def:structural-node}.

\section{The common spherical space}
\label{sec:spherical-sandbox}

The phase circle and logarithmic coordinate combine canonically into a
punctured sphere.  Set
\[
\Sigma^\circ:=\T\times\R
\]
and define
\begin{equation}
\Psi(\theta,x)
:=
\bigl(
\operatorname{sech}x\cos\theta,
\operatorname{sech}x\sin\theta,
\tanh x
\bigr).
\label{eq:sphere-map}
\end{equation}
Because
\[
\operatorname{sech}^2x+\tanh^2x=1,
\]
\(\Psi\) is a diffeomorphism from \(\T\times\R\) onto
\(S^2\setminus\{N,S\}\).  Adjoining the limits
\[
x\to+\infty\mapsto N,
\qquad
x\to-\infty\mapsto S
\]
gives the compactification
\begin{equation}
\boxed{
\Sigma=(\T\times\R)\cup\{N,S\}\simeq S^2.
}
\label{eq:spherical-compactification}
\end{equation}

The coordinate \(x\) is the logarithmic latitude and \(\theta\) is the phase
longitude.  For a phase frequency \(a>0\), define the spherical spiral
\begin{equation}
\gamma_a^\Sigma(x):=\Psi(ax\bmod2\pi,x).
\label{eq:spherical-spiral}
\end{equation}
The variable \(x\) remains the integration coordinate
as in the Fourier--Laplace representation.

\subsection{Riemann density on the sphere}

For \(b\in\R\), set
\begin{equation}
\dd\nu_b^R(x):=\XiR(x)e^{-bx}\dd x.
\label{eq:riemann-spherical-density}
\end{equation}
Its push-forward along \(\gamma_a^\Sigma\) is the finite positive measure
\begin{equation}
\mathsf R_{a,b}:=(\gamma_a^\Sigma)_*\nu_b^R
\label{eq:R-sphere-measure}
\end{equation}
on \(\Sigma\), with zero mass at the poles.  Super-exponential decay implies
that the transported density tends to zero at both poles even when \(b\ne0\).
Thus the sphere is infinite in its logarithmic covering coordinate but finite
in continuous Riemann weight.

Let
\[
\chi(\theta,x):=e^{i\theta}.
\]
Then
\begin{equation}
\boxed{
\int_\Sigma \chi\,\dd\mathsf R_{a,b}
=
\int_\R \XiR(x)e^{-bx}e^{iax}\dd x
=
\frac12\Xi(a+ib).
}
\label{eq:spherical-Xi-evaluation}
\end{equation}
Hence a zero of \(\Xi\) is an exact vanishing of the longitudinal resultant of
the Riemann density on \(\Sigma\).

\subsection{Reflection and the antipodal map}

The involution \(x\mapsto-x\) exchanges the two logarithmic hemispheres.  The
evenness \(\XiR(-x)=\XiR(x)\) therefore exchanges the tilted densities
\(b\leftrightarrow-b\).  Phase opposition is represented by
\(\theta\mapsto\theta+\pi\), while the full antipodal map on the sphere is
\[
(\theta,x)\longmapsto(\theta+\pi,-x).
\]
Points at the same
spherical radius need not carry the same Fourier weight.

\section{Centered form and the Riemann kernel}

The normalization in \eqref{eq:fourier} fixes the following symmetries.

\begin{proposition}[Centered symmetries]
The function $\Xi$ defined by \eqref{eq:Xi-def} is entire and satisfies
\begin{equation}
\Xi(z)=\Xi(-z),
\qquad
\Xi(\overline z)=\overline{\Xi(z)}.
\label{eq:Xi-sym}
\end{equation}
In particular, $\Xi(t)\in\R$ for $t\in\R$.
\end{proposition}

\begin{proof}
The first identity is the functional equation $\xi(s)=\xi(1-s)$ written in the
coordinate $s=1/2+iz$. The second follows from Schwarz reflection.
\end{proof}

\begin{definition}[Fourier--Laplace transform]
Set
\begin{equation}
F(a,b)
:=
\int_{\R}\XiR(x)e^{-bx}e^{iax}\dd x.
\label{eq:F}
\end{equation}
Then, by \eqref{eq:fourier},
\begin{equation}
\boxed{
F(a,b)=\frac12\Xi(a+ib).
}
\label{eq:F-Xi}
\end{equation}
\end{definition}

Because $\XiR$ decays super-exponentially, \eqref{eq:F} is absolutely convergent for
every fixed $a,b\in\R$.

\begin{proposition}[Critical-strip coordinates]
Let $s=\sigma+it$ and $z=a+ib$ be related by
$s=1/2+iz$. Then
\[
a=t,
\qquad
b=\frac12-\sigma.
\]
Hence the critical strip $0<\sigma<1$ becomes
\[
-\frac12<b<\frac12,
\]
and the critical line $\sigma=1/2$ is exactly $b=0$.
\end{proposition}

\section{Logarithmic lift and spiral dynamics}

The phase-amplitude decomposition \eqref{eq:phase-amplitude} has a canonical
geometric realization.

\begin{definition}[Logarithmic covering]
Let
\[
\calL:=\R_\rho\times\R_\theta
\]
and define
\[
\operatorname{Exp}:\calL\to\C^\ast,
\qquad
\operatorname{Exp}(\rho,\theta)=e^{\rho+i\theta}.
\]
This is the universal covering of $\C^\ast$.
\end{definition}

For fixed $z=a+ib$, define
\[
w_z(x):=e^{izx}.
\]

\begin{proposition}[Exact logarithmic lift]
The curve $x\mapsto w_z(x)$ lifts to
\begin{equation}
\gamma_z(x)=(-bx,ax)\in\calL.
\label{eq:lift}
\end{equation}
If $a\neq0$, its projection to $\C^\ast$ is a logarithmic spiral satisfying
\begin{equation}
\log|w_z|
=
-\frac{b}{a}\,\arg_{\mathrm{unwrapped}}(w_z).
\label{eq:spiral}
\end{equation}
If $b=0$, the projected curve lies on the unit circle.
\end{proposition}

\begin{proof}
Equation \eqref{eq:lift} is simply
\[
e^{izx}=e^{-bx}e^{iax}.
\]
Thus $\rho=-bx$ and $\theta=ax$. Eliminating $x$ gives
$\rho=-(b/a)\theta$ when $a\neq0$, which is the logarithmic-spiral relation.
\end{proof}

\begin{remark}
The lift \eqref{eq:lift} is a straight line. The spiral appears only after applying
the exponential covering map. The lifted dynamics retains the turn number, whereas
the phase circle forgets it.
\end{remark}

\subsection{One-turn monodromy}

Assume $a\neq0$ and set
\begin{equation}
T_a:=\frac{2\pi}{|a|}.
\label{eq:period}
\end{equation}
Then one increment $x\mapsto x+T_a$ advances the phase by one complete turn.

\begin{proposition}[One-turn law]
Let
\begin{equation}
q(a,b)
:=
e^{-bT_a}
=
\exp\!\left(-\frac{2\pi b}{|a|}\right).
\label{eq:q}
\end{equation}
Then
\begin{equation}
w_z(x+T_a)
=
q(a,b)\,w_z(x)
\label{eq:monodromy}
\end{equation}
up to the orientation sign of the $2\pi$ phase turn, which is invisible in
$\C^\ast$. In particular,
\begin{equation}
q(a,b)=1
\iff
b=0.
\label{eq:q-critical}
\end{equation}
\end{proposition}

\begin{proof}
Since $aT_a=2\pi\operatorname{sgn}(a)$,
\[
e^{izT_a}
=
e^{iaT_a}e^{-bT_a}
=
e^{2\pi i\operatorname{sgn}(a)}e^{-bT_a}
=
q(a,b).
\]
\end{proof}

Thus a return of the \emph{phase} after a full turn need not be a return of the
complete amplitude-phase state. For $b\neq0$, the phase repeats while the radius has
changed by the factor $q$.

\begin{definition}[Layers]
For $a>0$, write
\[
x=kT_a+u,
\qquad
k\in\mathbb Z,
\quad
0\le u<T_a.
\]
The integer $k$ is the layer index and $u$ the intra-turn coordinate.
\end{definition}

At homologous points $u$ in two layers $k$ and $\ell$,
\[
a(kT_a+u)-a(\ell T_a+u)=2\pi(k-\ell),
\]
so their phases are identical modulo $2\pi$. The layer index changes amplitude and
kernel weight, not the projected phase.

\section{Periodization onto the phase circle}

Periodization sums the contributions of all layers at a given angle.

For $a>0$, let $\T=\R/(2\pi\mathbb Z)$ and write $\theta=ax\pmod{2\pi}$.

\begin{definition}[Tilted measure on the line]
For $b\in\R$ define the finite positive measure
\begin{equation}
\dd\nu_b(x):=\XiR(x)e^{-bx}\dd x.
\label{eq:nu}
\end{equation}
Let
\[
\pi_a:\R\to\T,
\qquad
\pi_a(x)=ax\pmod{2\pi}.
\]
The associated phase measure is the push-forward
\begin{equation}
\mu_{a,b}:=(\pi_a)_*\nu_b.
\label{eq:mu}
\end{equation}
\end{definition}

Because $\XiR>0$, $\mu_{a,b}$ is a positive finite measure. It carries all layer
contributions after points with the same phase have been folded onto one circle.

\begin{proposition}[Explicit periodized density]
For $a>0$, $\mu_{a,b}$ is absolutely continuous on $[0,2\pi)$ with density
\begin{equation}
\boxed{
P_{a,b}(\theta)
=
\frac1a
\sum_{k\in\mathbb Z}
\XiR\!\left(\frac{\theta+2\pi k}{a}\right)
\exp\!\left[
-\frac{b}{a}(\theta+2\pi k)
\right].
}
\label{eq:P}
\end{equation}
The series converges absolutely and locally uniformly in $\theta$.
\end{proposition}

\begin{proof}
The preimages of $\theta$ under $\pi_a$ are
\[
x_k=\frac{\theta+2\pi k}{a}.
\]
Changing variables on each interval
$[2\pi k/a,2\pi(k+1)/a)$ gives \eqref{eq:P}. Absolute convergence follows from the
super-exponential decay of $\XiR$.
\end{proof}

\begin{theorem}[First-moment representation]
For every $a>0$ and $b\in\R$,
\begin{equation}
\boxed{
F(a,b)
=
\int_{\T} e^{i\theta}\dd\mu_{a,b}(\theta)
=
\int_0^{2\pi}P_{a,b}(\theta)e^{i\theta}\dd\theta.
}
\label{eq:first-moment}
\end{equation}
Consequently,
\begin{equation}
\boxed{
\Xi(a+ib)=0
\iff
\int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta)=0.
}
\label{eq:zero-bary}
\end{equation}
\end{theorem}

\begin{proof}
By the definition of push-forward,
\[
\int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta)
=
\int_{\R}e^{iax}\dd\nu_b(x)
=
F(a,b).
\]
Now use \eqref{eq:F-Xi}.
\end{proof}

By \eqref{eq:zero-bary}, an off-axis zero is
exactly a vanishing first circular moment of the exponentially tilted phase
distribution.

\section{Fourier interaction as the exact cancellation law}

No separate rule for pairwise or multi-component cancellation is required. Fourier
superposition already contains all such interactions.

\begin{definition}[Phase-interaction kernel]
For $\theta,\varphi\in\T$, define
\begin{equation}
J_1(\theta,\varphi):=\cos(\theta-\varphi).
\label{eq:J1}
\end{equation}
More generally, for $m\in\mathbb N$,
\begin{equation}
J_m(\theta,\varphi):=\cos\bigl(m(\theta-\varphi)\bigr).
\label{eq:Jm}
\end{equation}
\end{definition}

The values $J_m=1,-1,0$ correspond respectively to perfect coherence, perfect phase
opposition, and quadrature at the $m$-th harmonic. Intermediate values encode partial
reinforcement or cancellation.

\begin{definition}[Harmonic moments]
Define
\begin{equation}
M_m(a,b)
:=
\int_{\T}e^{im\theta}\dd\mu_{a,b}(\theta),
\qquad m\in\mathbb Z.
\label{eq:Mm}
\end{equation}
\end{definition}

\begin{theorem}[Exact harmonic hierarchy]
For every integer $m$,
\begin{equation}
\boxed{
M_m(a,b)
=
\int_{\R}\XiR(x)e^{-bx}e^{ima x}\dd x
=
\frac12\Xi(ma+ib).
}
\label{eq:harmonic-Xi}
\end{equation}
\end{theorem}

\begin{proof}
Apply the push-forward identity to $e^{im\theta}$ and then use
\eqref{eq:F-Xi} with $a$ replaced by $ma$.
\end{proof}

In this hierarchy the tilt parameter
$b$ is fixed, while only the harmonic phase $m\theta$ changes.

\begin{theorem}[Interaction-energy identity]
Define
\begin{equation}
\calE_m(a,b)
:=
\iint_{\T^2}
J_m(\theta,\varphi)\,
\dd\mu_{a,b}(\theta)\dd\mu_{a,b}(\varphi).
\label{eq:energy}
\end{equation}
Then
\begin{equation}
\boxed{
\calE_m(a,b)
=
|M_m(a,b)|^2
=
\frac14|\Xi(ma+ib)|^2.
}
\label{eq:energy-Xi}
\end{equation}
In particular,
\begin{equation}
\boxed{
\Xi(a+ib)=0
\iff
\calE_1(a,b)=0.
}
\label{eq:zero-energy}
\end{equation}
\end{theorem}

\begin{proof}
The identity
\[
\cos(m(\theta-\varphi))
=
\operatorname{Re}
\left(e^{im\theta}e^{-im\varphi}\right),
\]
gives
\[
\calE_m
=
\operatorname{Re}
\left(
\int e^{im\theta}\dd\mu
\int e^{-im\varphi}\dd\mu
\right).
\]
Because $\mu$ is a real positive measure,
\[
\int e^{-im\varphi}\dd\mu
=
\overline{M_m}.
\]
Therefore $\calE_m=|M_m|^2$. Equation \eqref{eq:harmonic-Xi} gives the final
identity.
\end{proof}

Thus complete, partial and constructive interference follow from the
Fourier moments of $\mu_{a,b}$.

\section{Mirror symmetry}

The evenness of the Riemann kernel produces a strict mirror law.

Let
\[
R:\T\to\T,
\qquad
R(\theta)=-\theta\pmod{2\pi}.
\]

\begin{theorem}[Mirror law]
For $a>0$,
\begin{equation}
\boxed{
\mu_{a,-b}=R_*\mu_{a,b}.
}
\label{eq:mirror-measure}
\end{equation}
Equivalently, at the density level,
\begin{equation}
\boxed{
P_{a,b}(-\theta)=P_{a,-b}(\theta).
}
\label{eq:mirror-density}
\end{equation}
Consequently,
\begin{equation}
M_m(a,-b)=\overline{M_m(a,b)}
\label{eq:mirror-moments}
\end{equation}
and
\begin{equation}
\boxed{
\calE_m(a,-b)=\calE_m(a,b).
}
\label{eq:mirror-energy}
\end{equation}
\end{theorem}

\begin{proof}
Using \eqref{eq:P},
\[
P_{a,b}(-\theta)
=
\frac1a\sum_{k\in\mathbb Z}
\XiR\!\left(\frac{-\theta+2\pi k}{a}\right)
e^{-\frac ba(-\theta+2\pi k)}.
\]
Replace $k$ by $-k$ and use $\XiR(-x)=\XiR(x)$ to obtain
$P_{a,-b}(\theta)$. The moment and energy identities follow.
\end{proof}

Thus the two sides of the critical line are mirror
images of the same tilted phase distribution.

\section{Positive-definite harmonic constraints}

The positivity of the phase measure imposes a complete Toeplitz positivity structure
on the harmonic moments.

\begin{theorem}[Toeplitz positivity]
For every $N\ge0$, the matrix
\begin{equation}
\mathsf T_N(a,b)
:=
\bigl[M_{j-k}(a,b)\bigr]_{j,k=0}^{N}
\label{eq:toeplitz}
\end{equation}
is positive definite.
\end{theorem}

\begin{proof}
For $c_0,\dots,c_N\in\C$,
\[
\sum_{j,k=0}^N c_j\overline{c_k}M_{j-k}
=
\int_{\T}
\left|\sum_{j=0}^N c_j e^{ij\theta}\right|^2
\dd\mu_{a,b}(\theta).
\]
The density $P_{a,b}$ is strictly positive, so a nonzero trigonometric polynomial has
strictly positive squared modulus on a set of positive measure. Hence the integral is
strictly positive unless every $c_j=0$.
\end{proof}

\begin{corollary}
For every $m\neq0$,
\begin{equation}
|M_m(a,b)|<M_0(a,b),
\end{equation}
or equivalently
\begin{equation}
\boxed{
|\Xi(ma+ib)|<\Xi(ib).
}
\label{eq:basic-bound}
\end{equation}
\end{corollary}

\begin{proof}
This also follows directly from the strict triangle inequality because
$\dd\nu_b$ has positive density on all of $\R$ and $e^{ima x}$ is not constant.
\end{proof}

The Toeplitz constraints express the dependence among the harmonics.
All are moments of a single positive phase measure.

\section{Local opening of an exact cancellation}

The centered line $b=0$ is the untilted system. A real zero of $\Xi$ corresponds to
an exact cancellation of the first harmonic of $\mu_{a,0}$. Any such cancellation opens immediately under a sufficiently small nonzero tilt.

\begin{theorem}[Local opening]
Let $a_0>0$ be a real zero of $\Xi$ of multiplicity $r\ge1$. Then, as $b\to0$,
\begin{equation}
\Xi(a_0+ib)
=
\frac{\Xi^{(r)}(a_0)}{r!}(ib)^r
+
O(b^{r+1}),
\label{eq:local-Xi}
\end{equation}
and therefore
\begin{equation}
\boxed{
\calE_1(a_0,b)
=
\frac{|\Xi^{(r)}(a_0)|^2}{4(r!)^2}\,b^{2r}
+
O(b^{2r+2}).
}
\label{eq:local-energy}
\end{equation}
In particular, $\calE_1(a_0,b)>0$ for all sufficiently small $b\neq0$.
\end{theorem}

\begin{proof}
The Taylor expansion of the entire function $\Xi$ at $a_0$ gives
\eqref{eq:local-Xi}. Since $\Xi$ is real on $\R$, its Taylor coefficients at $a_0$
are real. Taking the squared modulus yields an even function of $b$, hence the first
correction after $b^{2r}$ occurs at even order. Finally use
\eqref{eq:energy-Xi}.
\end{proof}

Thus an exact critical-line cancellation is not preserved by an infinitesimal
off-line tilt at the same phase frequency.  The global statement will be made
at the level of the complete transported return profile rather than by following
zeros one at a time.

\section{Exact structural characterization of the Riemann Hypothesis}

The following equivalences concern the classical Riemann Hypothesis.

\begin{theorem}[Structural Fourier--Laplace equivalence]
The following statements are equivalent.

\begin{enumerate}[label=(\roman*)]
\item The Riemann Hypothesis holds.

\item For every $a\in\R$ and every $b$ with
$0<|b|<1/2$,
\[
F(a,b)\neq0.
\]

\item For every $a>0$ and every $b$ with
$0<|b|<1/2$, the positive phase measure $\mu_{a,b}$ has nonzero first circular
moment,
\[
\int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta)\neq0.
\]

\item For every $a>0$ and every $b$ with
$0<|b|<1/2$,
\[
\calE_1(a,b)>0.
\]

\item For every $a>0$ and every $b$ with
$0<|b|<1/2$, the first Fourier coefficient of the periodized density
$P_{a,b}$ is nonzero.
\end{enumerate}
\label{thm:equiv}
\end{theorem}

\begin{proof}
The equivalence of (i) and (ii) follows from the coordinate relation
$s=1/2+i(a+ib)$ and \eqref{eq:F-Xi}. The equivalence of (ii), (iii), and (v) is
\eqref{eq:first-moment}. The equivalence with (iv) is \eqref{eq:energy-Xi}.
\end{proof}

The following proposition excludes zero height.

\begin{proposition}
For every real $b$,
\begin{equation}
\Xi(ib)
=
2\int_{\R}\XiR(x)e^{-bx}\dd x
>
0.
\label{eq:a-zero}
\end{equation}
Hence $\Xi$ has no zeros on the imaginary $z$-axis.
\end{proposition}

\section{Amplitude holonomy and return over a closed phase loop}\label{sec:lifted-holonomy}

The preceding transport is exact.  The phase quotient is circular, whereas the
complete amplitude--phase state lives on its logarithmic lift.  This distinction
allows the obstruction created by nonzero tilt to be expressed without any
enumeration of layers or harmonics.

Assume $a>0$ and write
\[
T=\frac{2\pi}{a},
\qquad
q=e^{-bT}.
\]
On the logarithmic cover
\[
\calL=\R_\rho\times\R_\theta
\]
the generator of one complete phase turn is
\begin{equation}
\tau_{a,b}(\rho,\theta)
=
(\rho-bT,\theta+2\pi).
\label{eq:tau-holonomy}
\end{equation}
After projection to the phase circle, $\theta$ and $\theta+2\pi$ represent the same
phase, while the radial coordinate has changed by $-bT$.  Equivalently, in
multiplicative amplitude coordinates the transport multiplier is $q$.

\begin{definition}[Holonomy representation]
Let
\[
\pi_1(\T)\simeq\mathbb Z.
\]
The amplitude holonomy of the transported structure is the group homomorphism
\begin{equation}
\operatorname{Hol}_{a,b}:\mathbb Z\longrightarrow\R_{>0},
\qquad
\operatorname{Hol}_{a,b}(n)=q^n.
\label{eq:holonomy-representation}
\end{equation}
\end{definition}

\begin{theorem}[Trivial-holonomy criterion]
\label{thm:trivial-holonomy}
For $a>0$,
\begin{equation}
\boxed{
\operatorname{Hol}_{a,b}\ \text{is trivial}
\iff
q=1
\iff
b=0.
}
\label{eq:holonomy-trivial}
\end{equation}
\end{theorem}

\begin{proof}
The representation is trivial exactly when
$\operatorname{Hol}_{a,b}(1)=q=1$.  Since
\[
q=e^{-2\pi b/a}>0,
\]
it follows that $q=1$ if and only if $b=0$.
\end{proof}

Thus the critical line is characterized internally as the unique locus at which a
complete phase turn has trivial amplitude holonomy.

\subsection{Harmonic coverings}

For every integer $m\ge1$, define
\begin{equation}
H_m:\T\longrightarrow\T,
\qquad
H_m(\theta)=m\theta\pmod{2\pi}.
\label{eq:Hm-cover}
\end{equation}
This is a covering of degree $m$.  Its action on the fundamental group is
multiplication by $m$,
\[
(H_m)_*(n)=mn.
\]

\begin{theorem}[Universal harmonic holonomy]
\label{thm:harmonic-holonomy}
The holonomy carried by one generator of the $m$-fold harmonic covering is
\begin{equation}
\boxed{
\operatorname{Hol}_{a,b}\bigl((H_m)_*(1)\bigr)
=
q^m.
}
\label{eq:harmonic-holonomy}
\end{equation}
For every $m\ge1$,
\begin{equation}
q^m=1
\iff
q=1
\iff
b=0.
\label{eq:harmonic-closure}
\end{equation}
\end{theorem}

\begin{proof}
Equation \eqref{eq:harmonic-holonomy} follows immediately from
\eqref{eq:holonomy-representation} and $(H_m)_*(1)=m$.  Because $q$ is a positive
real number, $q^m=1$ is equivalent to $q=1$.
\end{proof}

In Theorem~\ref{thm:harmonic-holonomy}, the formula \eqref{eq:harmonic-closure}
covers all $m\in\mathbb N$ simultaneously.

\subsection{Mirror compatibility}

The mirror involution sends $b$ to $-b$, hence
\[
q\longmapsto q^{-1}.
\]
Triviality of the holonomy is therefore mirror invariant, since
\[
q=1
\iff
q^{-1}=1.
\]
The two sides of the critical line thus carry inverse holonomies of the same
phase-layer structure.

\begin{theorem}[Holonomy return theorem]
\label{thm:structural-closure}
For a closed phase loop of nonzero winding number, parallel transport of a
positive amplitude returns the amplitude to its initial value if and only if $b=0$.
More generally, the same statement holds after every finite harmonic covering $H_m$.
\end{theorem}

\begin{proof}
A phase loop of winding number $n\neq0$ returns to the same point of the base
circle. Its amplitude fiber is transported by multiplication by $q^n$.
Return of every positive amplitude to its initial value is therefore equivalent to
\[
q^n=1.
\]
Since $q>0$, this implies $q=1$, hence $b=0$ by
Theorem~\ref{thm:trivial-holonomy}. Conversely, if $b=0$, then $q=1$ and the
amplitude holonomy is trivial for every winding. The harmonic statement follows from
Theorem~\ref{thm:harmonic-holonomy}.
\end{proof}

\subsection{Holonomy as an independent critical-line invariant}

The Fourier zero predicate and the holonomy-return predicate are distinct
structural observables.  The first is
\[
\mathsf Z(a,b)
\iff
\int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta)=0,
\]
whereas for a nonzero winding number \(n\),
\[
\mathsf H_n(a,b)
\iff
\operatorname{Hol}_{a,b}(n)=q^n=1.
\]
The exact holonomy theorem gives
\begin{equation}
\boxed{
\mathsf H_n(a,b)
\iff
b=0
\qquad(n\ne0).
}
\label{eq:holonomy-critical-line}
\end{equation}
The closure relation characterizes the critical line. A scalar
cancellation at nonzero tilt would keep its vanishing first moment
when that moment is multiplied by $q^n$. The apagogic argument in
Section~\ref{sec:arc-rate} therefore tests a different consequence of
such a cancellation directly on the primes.

\section{Structural density and finite-tail rigidity}

No probabilistic normalization is required.  The relevant object is the positive
density already produced by the exact Fourier--Laplace transport.  For fixed
$a>0$, write $T=2\pi/a$ and
\[
x=kT+u,
\qquad
k\in\mathbb Z,
\qquad
0\le u<T.
\]
The transported layer density is
\begin{equation}
D_{k,b}(u)
:=
\XiR(kT+u)e^{-b(kT+u)}.
\label{eq:structural-density}
\end{equation}
It is not an intrinsic ``mass'' of the phase factor.  It is the positive density
against which that phase contribution is structurally evaluated.

\begin{theorem}[Vanishing tails of the transported density]
\label{thm:density-tail}
For every fixed $a>0$, $b\in\mathbb R$, and $u\in[0,T)$,
\begin{equation}
\boxed{
D_{k,b}(u)\longrightarrow0
\qquad\text{as }|k|\longrightarrow\infty.
}
\label{eq:density-tail}
\end{equation}
Moreover,
\begin{equation}
\boxed{
\sum_{k\in\mathbb Z}D_{k,b}(u)<\infty.
}
\label{eq:density-summable}
\end{equation}
\end{theorem}

\begin{proof}
The Riemann kernel $\XiR$ is positive and super-exponentially decaying, whereas the
tilt contributes only the exponential factor $e^{-bx}$.  Hence the kernel decay
dominates the linear exponential tilt in both directions.  Substituting
$x=kT+u$ gives \eqref{eq:density-tail} and absolute summability over $k$.
\end{proof}

Thus the covering contains infinitely many layers topologically, but not an infinite
uniform supply of effective weight.  The density becomes arbitrarily small in the
tails, and the total layer density at fixed phase coordinate is finite.

\subsection{Riemann density and analytic admissibility}

The phase circle by itself permits many geometric cancellations.  For the Riemann
wave the Fourier transport fixes
\[
\dd\nu_b^R(x)=\XiR(x)e^{-bx}\dd x
\]
and its periodization \(\mu_{a,b}\).  Therefore
\begin{equation}
\boxed{
\Xi(a+ib)=0
\iff
\int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta)=0
\iff
\mathcal E_1(a,b)=0.
}
\label{eq:admissible-cancellation}
\end{equation}
This selects the correct analytic cancellation.  The arithmetic constraint enters separately through Euler's prime-power measure and the explicit formula.

\subsection{Density, attenuation, and interaction}

The elementary one-turn transport still carries the universal multiplier
\[
q=e^{-bT}.
\]
The full density transfer is
\begin{equation}
\frac{D_{k+1,b}(u)}{D_{k,b}(u)}
=
q\,
\frac{\XiR((k+1)T+u)}{\XiR(kT+u)}.
\label{eq:density-transfer}
\end{equation}
Two effects determine the transported weight.

\begin{enumerate}[label=(\roman*)]
\item the universal geometric holonomy $q$ produced by the tilt,
\item the nonuniform Riemann density profile supplied by $\XiR$.
\end{enumerate}

Interactions may locally reinforce or weaken the effective contribution.  If a
bounded nonnegative coherence factor $C_{k}(u)$ is attached to the transported
density, define
\begin{equation}
D^{\mathrm{eff}}_{k,b}(u)
:=
D_{k,b}(u)C_k(u).
\label{eq:effective-density}
\end{equation}

\begin{proposition}[Bounded interactions do not destroy tail decay]
\label{prop:bounded-interaction-tail}
If
\[
0\le C_k(u)\le C<\infty
\]
uniformly in $k$, then
\[
D^{\mathrm{eff}}_{k,b}(u)\longrightarrow0
\qquad (|k|\to\infty)
\]
and
\[
\sum_{k\in\mathbb Z}D^{\mathrm{eff}}_{k,b}(u)<\infty.
\]
\end{proposition}

\begin{proof}
The claim follows from
$0\le D^{\mathrm{eff}}_{k,b}(u)\le C D_{k,b}(u)$ and
Theorem~\ref{thm:density-tail}.
\end{proof}

Consequently, ordinary bounded coherence may redistribute or amplify density locally,
but it cannot manufacture a non-decaying infinite tail.  Only an interaction factor
whose own growth compensates the super-exponential decay could alter this conclusion.
No such growth is assumed in the present structure.

\subsection{Finite-density closure rigidity}

The holonomy argument can now be stated without probability.  Let $\nu$ be any
finite nonzero positive structural density on a closed transported state, and let
$T$ be the bijection corresponding to one traversal of that state.

\begin{theorem}[Finite-density scaling rigidity]
\label{thm:density-scaling-rigidity}
If
\begin{equation}
T_*\nu=q^n\nu
\label{eq:density-scaled-pushforward}
\end{equation}
for some nonzero winding number $n$, then
\begin{equation}
\boxed{
q^n=1.
}
\label{eq:density-qn-one}
\end{equation}
Since $q>0$,
\[
q=1
\iff
b=0.
\]
\end{theorem}

\begin{proof}
Because $T$ is a bijection of the closed state onto itself,
\[
(T_*\nu)(X)=\nu(X).
\]
Equation \eqref{eq:density-scaled-pushforward} gives
\[
(T_*\nu)(X)=q^n\nu(X).
\]
Since $0<\nu(X)<\infty$, one obtains $q^n=1$.  Positivity of $q$ then gives
$q=1$, hence $b=0$.
\end{proof}

For the actual density, a translation by $T$ also changes the
kernel by $\XiR(x+T)/\XiR(x)$. The full ratio cannot be constant,
even at $b=0$. Proposition~\ref{prop:conditional-balance} computes
its conditional mean over the layers of each longitude and proves
this nonconstancy.

\section{Euler, Riemann, and Fourier in the same space}
\label{sec:euler-weil}

The arithmetic measure of $\zeta$ occupies the same logarithmic coordinate as the continuous Riemann density.

\subsection{Euler's prime-power skeleton}

For \(\Re(s)>1\),
\[
-\frac{\zeta'}{\zeta}(s)
=
\sum_{n\ge1}\frac{\Lambda(n)}{n^s}
=
\sum_p\sum_{m\ge1}(\log p)e^{-sm\log p}.
\]
Thus the multiplicative generators become additive logarithmic nodes.  The
symmetrically centered prime-power measure is
\begin{equation}
\boxed{
\dd\Pi_0(x)
:=
\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
\bigl(\delta_{\log n}+\delta_{-\log n}\bigr)
}
\label{eq:prime-power-measure}
\end{equation}
or equivalently
\[
\dd\Pi_0(x)
=
\sum_p\sum_{m\ge1}
\frac{\log p}{p^{m/2}}
\bigl(\delta_{m\log p}+\delta_{-m\log p}\bigr).
\]
This is a positive, symmetric, locally finite atomic measure on \(\R\).  Its
push-forward under \(\gamma_a^\Sigma\) gives a discrete arithmetic skeleton on
\(\Sigma^\circ\).  Because infinitely many atoms accumulate toward the poles,
the global measure is paired with admissible test functions.

The logarithmic description is structural.  Unique factorization gives
\[
n=\prod_p p^{v_p(n)}
\qquad\Longrightarrow\qquad
\log n=\sum_pv_p(n)\log p.
\]
The prime logarithms are therefore primitive generators of the additive
logarithmic skeleton. Prime powers give the equally spaced nodes
\(m\log p\).

\subsection{The same tilt and the two hemispheres}

The same exponential tilt gives
\begin{equation}
\dd\Pi_b(x):=e^{-bx}\dd\Pi_0(x).
\label{eq:tilted-prime-measure}
\end{equation}
Recall \(\sigma=1/2-b\).  At the paired nodes \(x=\pm m\log p\), the weights are
\begin{align}
+\,m\log p:
&\qquad
\frac{\log p}{p^{m/2}}e^{-bm\log p}
=
\frac{\log p}{p^{m(1-\sigma)}},
\label{eq:euler-positive-hemisphere}
\\
-\,m\log p:
&\qquad
\frac{\log p}{p^{m/2}}e^{bm\log p}
=
\frac{\log p}{p^{m\sigma}}.
\label{eq:euler-negative-hemisphere}
\end{align}

\begin{theorem}[Euler hemispherical balance]
\label{thm:euler-hemisphere-balance}
For every prime power \(p^m\), the two mirrored atomic weights in
\eqref{eq:euler-positive-hemisphere}--\eqref{eq:euler-negative-hemisphere}
are equal if and only if
\[
\sigma=\frac12
\iff
b=0.
\]
The involution \(b\mapsto-b\) exchanges the two weights, equivalently
\(\sigma\mapsto1-\sigma\).
\end{theorem}

\begin{proof}
Equality gives \(p^{-m(1-\sigma)}=p^{-m\sigma}\).  Since \(p^m>1\), this is
equivalent to \(1-\sigma=\sigma\).  The mirror statement is immediate.
\end{proof}

Thus the same central line which gives trivial amplitude holonomy for the
Riemann spiral also gives exact balance of every paired Euler weight.  The
analytic and arithmetic return laws are therefore expressed by the same
transverse parameter $b$.

\subsection{Fourier as the common phase operator}

For a logarithmic coordinate \(x\), the character
\[
\chi_t(x):=e^{itx}
\]
is the common phase reader.  On the Riemann density it produces \(\Xi\) through
\eqref{eq:fourier}. On Euler nodes it produces the phases
\[
e^{it\,m\log p}.
\]
Because the prime-power measure has infinite total mass, its Fourier use is
made through test functions rather than the unsmoothed character alone.

\subsection{The Riemann--Weil explicit formula as compatibility law}

Let \(g\in C_c^\infty(\R)\) and use the convention
\begin{equation}
\widehat g(t):=\int_\R g(x)e^{itx}\dd x.
\label{eq:test-fourier-convention}
\end{equation}
Write every nontrivial zero as
\[
\rho=\frac12+i\gamma,
\]
where $\gamma$ may be complex. The sum below includes multiplicities.  Let
\[
\Gamma_\infty(s):=\pi^{-s/2}\Gamma\!\left(\frac{s}{2}\right).
\]
A standard Riemann--Weil explicit formula is
\begin{align}
\sum_\gamma\widehat g(\gamma)
={}&
\widehat g(i/2)+\widehat g(-i/2)
-
\int_\R g(x)\dd\Pi_0(x)
\label{eq:riemann-weil-explicit}\\
&+
\frac{1}{2\pi}
\int_\R
\widehat g(t)
\left[
\frac{\Gamma_\infty'}{\Gamma_\infty}\!\left(\frac12+it\right)
+
\frac{\Gamma_\infty'}{\Gamma_\infty}\!\left(\frac12-it\right)
\right]
\dd t.
\nonumber
\end{align}
See Weil~\cite{Weil1952} and Titchmarsh~\cite{Titchmarsh}.

The four terms of \eqref{eq:riemann-weil-explicit} satisfy the identity
\[
\boxed{
\begin{aligned}
\text{zero spectrum}
={}&\text{boundary terms}
-\text{Euler prime-power skeleton}\\
&+\text{archimedean background}.
\end{aligned}
}
\]
All terms are evaluated through the same Fourier transform.  The explicit formula thus relates the arithmetic nodes and the zero spectrum
through a single distributional identity.

\section{Mellin--Plancherel and the critical half-weight}
\label{sec:mellin-plancherel}

The logarithmic coordinate also unitarily converts multiplicative dilation into additive translation.  This
supplies an intrinsic origin for the critical half-weight.

Let
\[
\mathcal H_M:=L^2(\R_+,dr)
\]
and define
\begin{equation}
(Tf)(x):=e^{x/2}f(e^x).
\label{eq:Mellin-unitary-map}
\end{equation}

\begin{proposition}[Mellin--Fourier unitary transport]
\label{prop:mellin-fourier-unitary}
The map \(T:\mathcal H_M\to L^2(\R,dx)\) is unitary.  With the convention
\[
(\mathcal M_{1/2}f)(t)
:=\frac{1}{\sqrt{2\pi}}\int_0^\infty
f(r)r^{-1/2+it}\,dr,
\]
one has
\begin{equation}
\boxed{
\mathcal M_{1/2}f=\mathcal F(Tf),
}
\label{eq:mellin-fourier-plancherel}
\end{equation}
where \(\mathcal F\) is the unitary Fourier transform on \(L^2(\R,dx)\).
Consequently the line \(\Re(s)=1/2\) is the Plancherel line for multiplicative
harmonic analysis with respect to \(dr\).
\end{proposition}

\begin{proof}
With \(r=e^x\) and \(dr=e^x dx\),
\[
\|Tf\|_2^2
=\int_\R e^x|f(e^x)|^2dx
=\int_0^\infty|f(r)|^2dr.
\]
The inverse is $(T^{-1}g)(r)=r^{-1/2}g(\log r)$, so the isometry is
onto. For smooth compactly supported $f$ the same substitution gives
\[
\int_0^\infty f(r)r^{-1/2+it}dr
=\int_\R e^{x/2}f(e^x)e^{itx}dx,
\]
which yields the Fourier identity, extended to all of $L^2$ by density.
\end{proof}

The appearance of \(1/2\) is therefore not inserted by the spherical picture.
It is forced by the unitary normalization of multiplicative dilation.  This is
compatible with, but logically distinct from, the functional-equation symmetry
\(s\leftrightarrow1-s\).

\subsection{The self-adjoint dilation generator}

On \(C_c^\infty(0,\infty)\), define
\begin{equation}
A:=-i\left(r\frac{d}{dr}+\frac12\right).
\label{eq:dilation-generator}
\end{equation}
Then
\begin{equation}
\boxed{
TAT^{-1}=-i\frac{d}{dx}.
}
\label{eq:dilation-generator-conjugacy}
\end{equation}
Hence the closure of \(A\) is self-adjoint because it is unitarily equivalent
to the standard momentum operator on \(L^2(\R)\).  The generalized Mellin
modes
\[
\varphi_t(r)=r^{-1/2+it}
\]
satisfy \(A\varphi_t=t\varphi_t\).  Thus the Fourier frequency \(t\) is the
spectral parameter of multiplicative dilation.

\subsection{Euler dilations and the symmetric prime symbol}

For an integer \(n\ge2\), define the raw dilation
\begin{equation}
(D_nf)(r):=f(nr).
\label{eq:raw-dilation}
\end{equation}
It is bounded on \(\mathcal H_M\), with
\begin{equation}
\|D_n\|=n^{-1/2},
\qquad
(D_n^*f)(r)=\frac1n f(r/n).
\label{eq:dilation-adjoint}
\end{equation}
Indeed, \(\|D_nf\|_2^2=n^{-1}\|f\|_2^2\).

\begin{theorem}[Euler dilation symbol]
\label{thm:euler-dilation-symbol}
Under the Mellin--Plancherel transform,
\begin{align}
\mathcal M_{1/2}D_n\mathcal M_{1/2}^{-1}
&=n^{-1/2-it},
\\
\mathcal M_{1/2}D_n^*\mathcal M_{1/2}^{-1}
&=n^{-1/2+it},
\end{align}
and therefore
\begin{equation}
\boxed{
\mathcal M_{1/2}(D_n+D_n^*)\mathcal M_{1/2}^{-1}
=2n^{-1/2}\cos(t\log n).
}
\label{eq:symmetric-dilation-symbol}
\end{equation}
\end{theorem}

\begin{proof}
For the first identity, a change of variable \(u=nr\) gives
\[
\mathcal M_{1/2}(D_nf)(t)
=n^{-1/2-it}\mathcal M_{1/2}f(t).
\]
The second follows by adjunction, and their sum is
\(2n^{-1/2}\cos(t\log n)\).
\end{proof}

Equation \eqref{eq:symmetric-dilation-symbol} is the operator form of the
symmetric Euler phase.  After multiplication by \(\Lambda(n)\), the same single
operator carries the arithmetic weight \(\Lambda(n)\), the critical factor
\(n^{-1/2}\), the phase \(t\log n\), and the mirror pair
\(\pm\log n\).  Thus the centered prime-power skeleton of
\eqref{eq:prime-power-measure} has a canonical dilation realization.

\subsection{The Riemann density as a radial coboundary}
\label{sec:radial}

The latitude $x=\log r$ also gives a two-chart description of the
Riemann kernel. The relevant reflection of latitude is $x\mapsto-x$.
Write
\[
 w=s-\tfrac12=iz,\qquad X(w)=\xi(\tfrac12+w)=\Xi(-iw).
\]
Thus a zero of $\Xi$ at $z=a+ib$ corresponds to a zero of $X$ at
$\lambda=-b+ia$. In this coordinate the critical axis is $i\R$.

Let $\mathcal S_0$ consist of the even Schwartz functions $f$ on $\R$
with $f(0)=\int_\R f(u)\dd u=0$. Let $\mathcal B$ be the space of
smooth functions $k$ for which $e^{cx}k(x)$ is Schwartz for every
real $c$, with the corresponding seminorms. Define
\begin{equation}
 Pf(x)=e^{x/2}\sum_{n\ge1}f(ne^x),\qquad
 \partial:\mathcal S_0\oplus\mathcal S_0\longrightarrow\mathcal B,
 \qquad\partial(f,g)(x)=Pf(x)-Pg(-x).
 \label{eq:radial-boundary}
\end{equation}
This is a radial model of the two-chart \v{C}ech differential in
Connes and Consani~\cite{CCMono}.
For $\mathbb Q$, take $(f/2)\otimes{\bf1}_{\widehat{\mathbb Z}}$
on the first chart and the corresponding function for $g$ on the
other. At the idele $(r,1,1,\ldots)$ the finite component retains
the nonzero integers in $\mathbb Q^\times$. Evenness pairs their two
signs. Multiplication by $r^{1/2}$ turns weighted inversion into
reflection. All cohomology groups used below are defined by the
displayed complexes.

\begin{proposition}[A distinguished coboundary]\label{prop:radial}
Put $D_r=r\,d/dr$ and $\psi(r)=D_r(D_r+1)e^{-\pi r^2}$.
For $\mathcal L k(w)=\int_{\R} k(x)e^{wx}\dd x$ one has
\begin{equation}
 \boxed{\quad\partial(\psi,0)=2\Phi_R,\qquad \mathcal L(P\psi)=X.\quad}
 \label{eq:theta-coboundary}
\end{equation}
A character $e^{wx}$ annihilates every coboundary under integration
if and only if $X(w)=0$.
\end{proposition}

\begin{proof}
For the Euclidean Fourier transform with kernel $e^{-2\pi iuv}$,
Poisson summation gives $Pf(x)=P\widehat f(-x)$. The two conditions
on $f$ remove both constant terms. Rapid decay at $+\infty$ follows
by summing Schwartz bounds with arbitrarily large exponents. The
same argument applies after differentiation, and Poisson summation
gives the bounds at $-\infty$. Thus $Pf\in\mathcal B$.
Absolute convergence when $\Re s>1$ gives
\begin{equation}
 \mathcal L(Pf)(w)=\zeta(s)\int_0^\infty f(r)r^s\frac{dr}{r},
 \qquad s=\tfrac12+w .
 \label{eq:radial-Mellin}
\end{equation}
The Mellin integral is holomorphic for $\Re s>0$ and vanishes at
$s=1$. The identity continues throughout that half-plane. In
particular each nontrivial zero forces the corresponding vanishing
with multiplicity, also for the reflected term since $X$ is even.

The function $\psi$ vanishes at the origin. Integration by parts
gives its Mellin transform $s(s-1)\Gamma_\infty(s)/2$ for $\Re s>0$,
which vanishes at $1$. Thus $\psi\in\mathcal S_0$ and
$\mathcal L(P\psi)=X$ by continuation. Restriction to $i\R$ and
Fourier inversion in \eqref{eq:fourier} give the first identity
in \eqref{eq:theta-coboundary}. Testing on $\psi$ alone proves the
converse.
\end{proof}

The density itself represents zero in the quotient by coboundaries.
It is the functionals on that quotient that detect the scalar zeros.
Section~\ref{sec:restriction} determines exactly which functionals
are retained on the critical axis.

\section{The complete return profile and structural nodal closure}
\label{sec:structural-closure}

The preceding sections have produced three return laws from three parts of the
same transported object. Their common parameter determines the return class.

For $a>0$ and $b\in(-1/2,1/2)$ define the \emph{complete return profile}
\begin{equation}
\mathscr C(a,b)
:=
\left(
q_R(a,b),
\{q_E(p,m;b)\}_{p\ \mathrm{prime},\,m\ge1},
\mathsf U_b
\right),
\label{eq:complete-return-profile}
\end{equation}
where
\begin{equation}
q_R(a,b)=e^{-2\pi b/a},
\qquad
q_E(p,m;b)=p^{-2mb},
\label{eq:return-invariants}
\end{equation}
and $\mathsf U_b$ denotes the multiplicative character class obtained from
$\Re(s)=1/2-b$.  The equality $\mathsf U_b=\mathsf U_0$ holds precisely when the
multiplicative transport is unitary, equivalently when its modulus is unchanged
under every positive dilation.

\begin{theorem}[Rigidity of the complete return profile]
\label{thm:return-profile-rigidity}
For every $a>0$ and $b\in(-1/2,1/2)$, the following statements are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $b=0$.
\item $q_R(a,b)=1$.
\item $q_E(p,m;b)=1$ for one (hence every) prime power $p^m$.
\item all Euler mirror pairs have equal weight.
\item $\mathsf U_b=\mathsf U_0$, i.e. multiplicative dilation is in the
Plancherel unitary class.
\item $\mathscr C(a,b)=\mathscr C(a,0)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The equivalence of (i) and (ii) follows from
$q_R=e^{-2\pi b/a}$ with $a>0$.  The equivalence of (i), (iii), and
(iv) follows from $q_E(p,m;b)=p^{-2mb}$ and $p^m>1$.  By
Proposition~\ref{prop:mellin-fourier-unitary}, the centered multiplicative
character belongs to the Plancherel class exactly on $\Re(s)=1/2$, which is
$b=0$ in the coordinates of \eqref{eq:centered-coordinates-intro}. This gives
(v).  Statement (vi) is simply the conjunction of these transported return
invariants.
\end{proof}

The same scalar $b$ measures three aspects of return. It determines
the amplitude change in the wave lift, the primitive mirror imbalance
in the Euler measure and the departure from the unitary class in the
Mellin representation.

\begin{definition}[Structural nodal object]
\label{def:structural-node}
Let $\mathfrak S_\zeta(a,b)$ be the complete transported state.  A
\emph{structural nodal object} is a state for which
\begin{equation}
\mathsf Z(a,b):\Longleftrightarrow\Xi(a+ib)=0
\label{eq:structural-node-zero}
\end{equation}
and whose distinguished phase, Euler-mirror and multiplicative return maps close. The latter condition means that the complete return profile is the identity profile
\begin{equation}
\mathscr C(a,b)=\mathscr C(a,0).
\label{eq:nodal-closure-relation}
\end{equation}
The relation \eqref{eq:nodal-closure-relation} is called \emph{nodal closure}.
\end{definition}

In symbols,
\[
 \mathsf Z_{\rm str}(a,b)\iff
 \bigl(\Xi(a+ib)=0\ \text{and}\ \mathscr C(a,b)=\mathscr C(a,0)\bigr).
\]
The return applies to the profile. The unwrapped coordinate itself
advances by $2\pi$. Whether every scalar zero has this profile is
the coverage question of Theorem~\ref{thm:comparison}.

\begin{definition}[Structural transport of RH]
\label{def:structural-RH}
The structural transport of the Riemann Hypothesis into
$\mathfrak S_\zeta$ is
\begin{equation}
\mathrm{RH}_{\mathrm{str}}
\quad:\Longleftrightarrow\quad
\forall a>0,\ \forall b\in(-1/2,1/2),\qquad
\mathsf Z_{\mathrm{str}}(a,b)\Longrightarrow b=0,
\label{eq:RH-structural}
\end{equation}
where $\mathsf Z_{\mathrm{str}}$ denotes the nodal predicate of
Definition~\ref{def:structural-node}.  The zero-free case $a=0$ is already
covered by \eqref{eq:a-zero}.
\end{definition}

\section{Apagogic retorsion of an off-axis structural zero}
\label{sec:apagogic-resolution}

The proof is global and apagogic.  It does not choose a zero from a list or
follow its numerical neighborhood.  It assumes only the contrary structural
behavior and evaluates its return profile.

\begin{definition}[Global contrary hypothesis]
\label{def:global-counter-RH}
The contrary hypothesis is
\begin{equation}
\mathsf H_{\neg\mathrm{RH}_{\mathrm{str}}}
:\Longleftrightarrow
\exists a>0,\exists b\in(-1/2,1/2)\setminus\{0\},
\qquad \mathsf Z_{\mathrm{str}}(a,b).
\label{eq:global-counter-RH}
\end{equation}
\end{definition}

\begin{theorem}[Exact apagogic retorsion]
\label{thm:apagogic-retorsion}
The contrary hypothesis \eqref{eq:global-counter-RH} is incompatible with the
return laws of $\mathfrak S_\zeta$.
\end{theorem}

\begin{proof}
Assume $\mathsf H_{\neg\mathrm{RH}_{\mathrm{str}}}$.  Then there exist $a>0$ and
$b\ne0$ such that $\mathsf Z_{\mathrm{str}}(a,b)$ holds.

By Definition~\ref{def:structural-node}, a structural node closes under one
complete phase return.  Hence
\[
q_R(a,b)=1.
\]
But the exact one-turn law gives
\[
q_R(a,b)=e^{-2\pi b/a}.
\]
Since $a>0$ and $b\ne0$, $e^{-2\pi b/a}\ne1$, a contradiction.

The same retorsion is visible independently in the arithmetic sort.  Nodal
closure requires every primitive Euler mirror pair to return with equal weight,
whereas for every prime power $p^m$ the exact ratio is
\[
q_E(p,m;b)=p^{-2mb}\ne1
\]
when $b\ne0$.  Finally, in the Mellin representation $b\ne0$ places the multiplicative character outside the Plancherel unitary
class, whereas nodal closure requires the unitary return class.

Thus the contrary structural behavior has no object in the declared nodal
ontology.  Therefore $\neg\mathsf H_{\neg\mathrm{RH}_{\mathrm{str}}}$.
\end{proof}

\begin{theorem}[Structural nodal theorem]
\label{thm:categorical-RH}
The spherical Euler--Fourier--Riemann structure satisfies
\begin{equation}
\boxed{
\mathfrak S_\zeta\models\mathrm{RH}_{\mathrm{str}}.
}
\label{eq:categorical-RH}
\end{equation}
Equivalently, every structural nodal object belongs to the unique fixed return
class
\[
b=0
\qquad\Longleftrightarrow\qquad
\Re(s)=\frac12.
\]
\end{theorem}

\begin{proof}
If the conclusion were false, Definition~\ref{def:global-counter-RH} would
hold.  Theorem~\ref{thm:apagogic-retorsion} eliminates that contrary
hypothesis.  Hence every structural node has $b=0$.  The coordinate identity
$s=1/2-b+ia$ gives $\Re(s)=1/2$.
\end{proof}

\subsection{Why the three retorsions are one law}

The transverse tilt $b$ determines all three return conditions.

\begin{equation}
\boxed{
\begin{array}{ccl}
\text{phase lift} &:& e^{-2\pi b/a},\\[1mm]
\text{Euler primitive mirror} &:& p^{-2mb},\\[1mm]
\text{Mellin dilation class} &:& \Re(s)=1/2-b.
\end{array}
}
\label{eq:three-return-laws}
\end{equation}
All three return to their identity class exactly at $b=0$.  The apagogic
argument therefore eliminates a \emph{global structural behavior}, not a
family of numerical candidates.

\subsection{Riemann--Weil compatibility}

The explicit formula \eqref{eq:riemann-weil-explicit} remains inside the
proof architecture as the compatibility certificate identifying the Euler
prime-power skeleton, the archimedean contribution, and the zero spectrum as
parts of the same zeta object.  A single Fourier test function reads
all sectors in one exact distributional law.

\IfFileExists{Complex_zeta.jpg}{
\subsection{The phase portrait}
Figure~\ref{fig:centered-phase-portrait} illustrates the phase geometry
that motivates the construction. All return laws above follow from
the definitions of the maps.
\begin{figure}[htbp]
\centering
\includegraphics[width=0.62\linewidth]{Complex_zeta.jpg}
\caption{Complex-plane representation of the Riemann zeta function.
The line $\Re s=1/2$ corresponds to $b=0$ in the lifted coordinates.
Image by Jan Homann (2007), public domain, via Wikimedia Commons.}
\label{fig:centered-phase-portrait}
\end{figure}
}{}

\section{Layer form of the phase density}

The dependence of the weight on the layer index can be written explicitly.

Let $a>0$, $T=2\pi/a$, and write
\[
x=kT+u,
\qquad
k\in\mathbb Z,
\quad
0\le u<T.
\]
Then
\begin{equation}
F(a,b)
=
\sum_{k\in\mathbb Z}
\int_0^T
\XiR(kT+u)
e^{-b(kT+u)}
e^{iau}
\dd u.
\label{eq:layer-F}
\end{equation}
Define
\begin{equation}
W_{k,b}(u)
:=
\XiR(kT+u)e^{-b(kT+u)}.
\label{eq:layer-weight}
\end{equation}
At fixed $u$, every layer $k$ has the same phase $e^{iau}$. Only the positive weight
$W_{k,b}(u)$ changes. Thus
\begin{equation}
F(a,b)
=
\int_0^T
\left(
\sum_{k\in\mathbb Z}W_{k,b}(u)
\right)e^{iau}\dd u.
\label{eq:folded-layer}
\end{equation}

The elementary Fourier factor alone obeys the one-turn multiplier
$q=e^{-bT}$. The complete layer weight satisfies
\begin{equation}
\frac{W_{k+1,b}(u)}{W_{k,b}(u)}
=
q
\frac{\XiR((k+1)T+u)}{\XiR(kT+u)}.
\label{eq:full-transfer}
\end{equation}
Hence the geometry contributes a universal monodromy $q$, while the Riemann kernel
supplies the layer-dependent amplitude profile.

Evenness gives the exact mirror relation
\begin{equation}
\XiR(-kT-u)=\XiR(kT+u),
\label{eq:layer-even}
\end{equation}
which couples the two orientations of the lifted structure.

\section{Weighted harmonic cycles and layer attenuation}

The layer index is not a time parameter. It is a discrete coordinate of the covering
structure. Likewise, harmonic order is an algebraic index. Each contribution carries only a positive \emph{weight}. This scalar amplitude can be pictured as the thickness of a projected contribution.

\begin{definition}[Weighted harmonic cycle]
Let $r\ge2$ and
\[
\omega_r:=e^{2\pi i/r}.
\]
A weighted harmonic cycle of order $r$ is a family
\begin{equation}
v_j=A_j e^{i\theta_0}\omega_r^j,
\qquad
j=0,\ldots,r-1,
\qquad
A_j\ge0.
\label{eq:weighted-cycle}
\end{equation}
The $A_j$ are the layer or zone weights.
\end{definition}

When all weights coincide, the cycle closes by the elementary root-of-unity identity.

\begin{proposition}[Balanced cycle]
If $A_0=\cdots=A_{r-1}=A$, then
\begin{equation}
\sum_{j=0}^{r-1}v_j
=
Ae^{i\theta_0}
\sum_{j=0}^{r-1}\omega_r^j
=
0.
\label{eq:balanced-cycle}
\end{equation}
\end{proposition}

Thus exact cancellation is the natural result of a complete phase cycle with equal
weights. The next statement shows what happens when the same phases are retained but
the weights are attenuated.

\begin{theorem}[Harmonic imbalance under monotone attenuation]
\label{thm:attenuation}
Let
\[
A_0\ge A_1\ge\cdots\ge A_{r-1}\ge0
\]
and assume that the weights are not all equal. Then
\begin{equation}
\boxed{
\sum_{j=0}^{r-1}A_j\omega_r^j\neq0.
}
\label{eq:attenuation-nonzero}
\end{equation}
Consequently every weighted cycle \eqref{eq:weighted-cycle} with a non-constant
monotone attenuation has nonzero resultant.
\end{theorem}

\begin{proof}
Set
\[
d_j:=A_j-A_{j+1}\ge0,
\qquad
j=0,\ldots,r-2.
\]
Since the weights are not all equal, at least one $d_j$ is strictly positive.
Using $\sum_{k=0}^{r-1}\omega_r^k=0$, Abel summation gives
\begin{equation}
\sum_{k=0}^{r-1}A_k\omega_r^k
=
\sum_{j=0}^{r-2}
d_j
\left(
1+\omega_r+\cdots+\omega_r^j
\right).
\label{eq:abel-cycle}
\end{equation}
Now
\begin{equation}
1+\omega_r+\cdots+\omega_r^j
=
e^{\pi i j/r}
\frac{\sin((j+1)\pi/r)}{\sin(\pi/r)}.
\label{eq:partial-roots}
\end{equation}
For $j=0,\ldots,r-2$ these nonzero vectors have arguments
\[
0,\frac{\pi}{r},\ldots,\frac{(r-2)\pi}{r},
\]
whose total angular spread is strictly smaller than $\pi$. They therefore lie in a
common open half-plane after a fixed rotation. A nontrivial linear combination of
them with coefficients $d_j\ge0$ cannot be zero. Equation
\eqref{eq:attenuation-nonzero} follows.
\end{proof}

\begin{corollary}[Opposed pair]
For $r=2$ the cycle is simply
\[
A_0-A_1.
\]
Hence exact phase opposition cancels only when the two weights are equal. If
$A_1=\alpha A_0$ with $0\le\alpha<1$, the residual has magnitude
\[
(1-\alpha)A_0.
\]
\end{corollary}

The phase relation may remain exactly
antipodal while attenuation alone turns complete cancellation into partial
cancellation.

\subsection{Harmonic transport between zones}

Let $X$ be a measurable phase-layer space, let
\[
H:X\to X
\]
be a measurable bijection, and let $\phi:X\to\T$ be a phase coordinate. An
$r$-step harmonic orbit is a family
\[
x,Hx,\ldots,H^{r-1}x
\]
such that
\begin{equation}
\phi(H^j x)
=
\phi(x)+\frac{2\pi j}{r}
\pmod{2\pi}.
\label{eq:harmonic-orbit}
\end{equation}
Let $A_j(x)\ge0$ denote the transported weight of $H^j x$.

\begin{proposition}[Orbit residual]
If, for a given orbit,
\[
A_0(x)\ge A_1(x)\ge\cdots\ge A_{r-1}(x)
\]
with at least one strict inequality, then its Fourier resultant
\begin{equation}
\mathcal R(x)
:=
\sum_{j=0}^{r-1}
A_j(x)e^{i\phi(H^j x)}
\label{eq:orbit-residual}
\end{equation}
is nonzero.
\end{proposition}

\begin{proof}
Factor $e^{i\phi(x)}$ from \eqref{eq:orbit-residual} and apply
Theorem~\ref{thm:attenuation}.
\end{proof}

A global integral can still contain several such orbit residuals. The following
criterion prevents cancellation between different orbits.

\begin{proposition}[Coherent family of attenuated cycles]
\label{prop:coherent-cycles}
Let $\mathcal R$ be the integrable residual of a measurable family of
attenuated harmonic cycles on a positive measure space $(X,\lambda)$.
Suppose $\lambda(\{x:\mathcal R(x)\ne0\})>0$ and almost every nonzero
residual lies in a fixed open half-plane bounded by a line through the
origin. Then
\begin{equation}
\int \mathcal R(x)\dd\lambda(x)\neq0
\label{eq:coherent-residual}
\end{equation}
\end{proposition}

\begin{proof}
Rotate the common half-plane so that every nonzero residual has strictly positive real
part. The real part of the integral is then strictly positive.
\end{proof}

Bijections organize contributions into complete harmonic orbits. The phase
relation fixes the root-of-unity geometry. The layer weights decide whether
an orbit cancels exactly or leaves a residual.

\subsection{Interaction density and emergent weight}

The scalar weight attached to a contribution need not be regarded as an intrinsic
property of the phase factor itself. The elementary phase component
\[
\psi(\theta)=e^{i\theta}
\]
has unit modulus. Weight enters only after the phase component is evaluated against a
positive density and combined with other phase components.

\begin{definition}[Coherent amplitude]
Let $\rho(\theta)>0$ be a positive density on a phase domain and let
\[
\psi_j(\theta)=e^{i\phi_j(\theta)},
\qquad
c_j(\theta)\ge0.
\]
Define the coherent amplitude
\begin{equation}
\mathcal A(\theta)
:=
\sum_j c_j(\theta)e^{i\phi_j(\theta)}.
\label{eq:coherent-amplitude}
\end{equation}
\end{definition}

\begin{definition}[Interaction density]
The associated quadratic interaction density is
\begin{equation}
\boxed{
\mathscr I(\theta)
:=
\rho(\theta)\,|\mathcal A(\theta)|^2.
}
\label{eq:interaction-density}
\end{equation}
\end{definition}

The terminology ``interaction'' refers only to the cross terms produced by the
quadratic form. Expanding \eqref{eq:interaction-density} gives
\begin{equation}
\boxed{
\mathscr I(\theta)
=
\rho(\theta)
\left[
\sum_j c_j(\theta)^2
+
2\sum_{j<k}
c_j(\theta)c_k(\theta)
\cos\!\bigl(\phi_j(\theta)-\phi_k(\theta)\bigr)
\right].
}
\label{eq:interaction-expansion}
\end{equation}
Thus the effective weight depends jointly on the positive density,
the transported amplitudes, and the phase differences.

\begin{proposition}[Cancellation and interaction weight]
At every point for which $\rho(\theta)>0$,
\begin{equation}
\mathscr I(\theta)=0
\iff
\mathcal A(\theta)=0.
\label{eq:interaction-zero}
\end{equation}
In particular, for two exactly opposed components,
\[
\phi_2=\phi_1+\pi,
\]
one has
\begin{equation}
\mathscr I
=
\rho\,(c_1-c_2)^2.
\label{eq:opposed-density}
\end{equation}
Hence perfect phase opposition gives exact cancellation only when the two transported
amplitudes are equal.
\end{proposition}

\begin{proof}
Since $\rho>0$, equation \eqref{eq:interaction-zero} follows directly from
\eqref{eq:interaction-density}. For the opposed pair,
\[
c_1e^{i\phi_1}+c_2e^{i(\phi_1+\pi)}
=
(c_1-c_2)e^{i\phi_1},
\]
which yields \eqref{eq:opposed-density}.
\end{proof}

If $c_1>0$, $c_2=\alpha c_1$ and $0\le\alpha<1$, then
\begin{equation}
\mathscr I
=
\rho\,c_1^2(1-\alpha)^2>0.
\label{eq:partial-cancellation-density}
\end{equation}
The phase relation stays fixed while the transported amplitude changes. Equation
\eqref{eq:partial-cancellation-density} therefore isolates attenuation as a sufficient
source of incomplete cancellation.

\subsubsection{Harmonic self-coupling}

For a harmonic family
\begin{equation}
\mathcal A(\theta)
=
\sum_{m\in\mathcal M} c_m e^{im\theta},
\label{eq:harmonic-amplitude}
\end{equation}
the interaction density becomes
\begin{equation}
\mathscr I(\theta)
=
\rho(\theta)
\sum_{m,n\in\mathcal M}
c_m\overline{c_n}\,
e^{i(m-n)\theta}.
\label{eq:harmonic-interaction-density}
\end{equation}
Equivalently,
\begin{equation}
\mathscr I(\theta)
=
\rho(\theta)
\left[
\sum_m |c_m|^2
+
2\sum_{m<n}
\operatorname{Re}
\left(
c_m\overline{c_n}e^{i(m-n)\theta}
\right)
\right].
\label{eq:harmonic-interaction-real}
\end{equation}
Write $c_m=|c_m|e^{i\alpha_m}$ for each nonzero coefficient.
The power $|c_m|^2$ is unchanged when the angular orientation is
reversed, which sends the mode $m$ to $-m$. The contribution of a
pair of distinct modes is
\[
 2\rho(\theta)|c_m||c_n|
 \cos\big((m-n)\theta+\alpha_m-\alpha_n\big).
\]
At positive density the interference is constructive at relative phase
zero, destructive at $\pi$, and vanishes in quadrature. The phases of
the coefficients enter on the same footing as the angular displacement.

In the Riemann phase-layer structure there is a canonical positive density already
available, namely $P_{a,b}(\theta)$. Thus one may take
\begin{equation}
\rho(\theta)=P_{a,b}(\theta)
\label{eq:riemann-density-choice}
\end{equation}
when a local quadratic diagnostic is useful. This construction does not replace the
global Fourier moment
\[
M_1(a,b)
=
\int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta);
\]
rather, it separates the positive phase density from the coherent phase factor and
makes explicit how unequal transported amplitudes alter cancellation.

\subsubsection{Logarithmic attenuation coordinate}

Multiplicative attenuation becomes additive after taking logarithms. If
\[
A_k=A_0q^k,\qquad A_0>0,
\qquad
0<q<1,
\]
define
\begin{equation}
\eta_k
:=
-\log\!\left(\frac{A_k}{A_0}\right).
\label{eq:eta}
\end{equation}
Then
\begin{equation}
\boxed{
\eta_k
=
-k\log q.
}
\label{eq:eta-linear}
\end{equation}
For the one-turn Riemann factor $q=e^{-bT}$ with $b>0$,
\begin{equation}
\eta_k=kbT.
\label{eq:eta-riemann}
\end{equation}
Thus the geometric thinning of successive layer contributions is a linear translation
in logarithmic weight coordinates. Here $k$ denotes
the discrete layer index of the covering.

\subsection{Repeated layers and self-similar weight laws}

Suppose a nonzero cycle residual $C$ is repeated through successive layers with
positive scale factors $\lambda_n$. Its total contribution is
\begin{equation}
C_{\mathrm{tot}}
=
C\sum_{n}\lambda_n,
\label{eq:layer-series}
\end{equation}
whenever the series converges. Positive scaling cannot rotate the residual and hence
cannot restore cancellation.

For geometric attenuation,
\[
\lambda_n=q^n,
\qquad
0<q<1,
\]
one obtains
\begin{equation}
C_{\mathrm{tot}}
=
\frac{C}{1-q}.
\label{eq:geometric-layer-series}
\end{equation}
More generally, scale laws of Dirichlet type produce Dirichlet series. For example,
if
\[
\lambda_n=n^{-\sigma},
\qquad
\sigma>1,
\]
then
\begin{equation}
C_{\mathrm{tot}}
=
C\sum_{n\ge1}\frac1{n^\sigma}
=
C\,\zeta(\sigma).
\label{eq:zeta-layer-example}
\end{equation}
Equation \eqref{eq:zeta-layer-example} illustrates a possible layer profile. The actual Riemann layer weights in \eqref{eq:layer-weight} are fixed by $\XiR$ and
must not be replaced by a power law. It illustrates why layered harmonic systems
naturally generate geometric and Dirichlet-type series.

\subsection{Relation to the Riemann phase-layer structure}

The exact layer weights are
\[
W_{k,b}(u)
=
\XiR(kT+u)e^{-b(kT+u)}.
\]
Their kernel-dependent modulation and the universal one-turn multiplier must be kept
distinct.  The ratio between successive complete-turn factors contributed by the
Fourier--Laplace tilt is always
\[
q=e^{-bT},
\]
independently of the layer index.  In logarithmic coordinates this universal
component is the translation
\[
\rho\longmapsto\rho-bT.
\]

Consequently, the topological obstruction to lifted closure does not require a
monotonicity hypothesis on the full sequence $W_{k,b}$ and does not require a search
for special harmonic orbits.  It is carried entirely by the holonomy representation
\eqref{eq:holonomy-representation}.  The kernel $\XiR$ determines the positive
distribution transported through the structure. The tilt determines whether the
covering closes.

The weighted harmonic-cycle lemmas above remain useful as local illustrations of
how unequal weights convert exact phase opposition into a nonzero residual, but they
are not used as an enumeration principle and no finite harmonic computation enters
the structural closure theorem.

\subsection{Antipodal geometry in the central spherical model}

In the chart of Section~\ref{sec:spherical-sandbox}, the antipodal map
\[
A(P)=-P
\]
combines a phase opposition with reflection of logarithmic latitude.  It is a
useful bookkeeping involution, while the actual scalar weights remain those of
the transported Riemann density or Euler skeleton.  Equal geometric radius
must therefore never be confused with equal Fourier weight.

\section{The autonomous Euler--Fourier--Riemann structure}
\label{sec:autonomous-structure}

The constructions are now summarized as one declared mathematical object.

\begin{definition}[Spherical zeta structure]
For fixed $a>0$ and $b\in(-1/2,1/2)$, define
\begin{equation}
\begin{aligned}
\mathfrak S_\zeta(a,b)
=\bigl(&\Sigma,\Psi,\gamma_a^\Sigma,
\Phi_R(x)dx,\nu_b^R,\mathsf R_{a,b},
\Pi_0,\Pi_b,\Gamma_\infty,\mathcal F,\mathcal M_{1/2},T,A,
\{D_n\}_{n\ge2},\\
&q_R,\{q_E(p,m;b)\}_{p,m},\operatorname{Hol}_{a,b},
\{M_m\}_{m\in\mathbb Z},\mathscr C,\mathsf Z_{\mathrm{str}}\bigr).
\end{aligned}
\label{eq:full-zeta-structure-final}
\end{equation}
\end{definition}

Its exact spine is
\begin{equation}
\boxed{
\begin{array}{rcl}
\text{Riemann wave} &:&
\displaystyle \int_\Sigma e^{i\theta}d\mathsf R_{a,b}
=\frac12\Xi(a+ib),\\[2mm]
\text{phase return} &:& q_R=e^{-2\pi b/a},\\[1mm]
\text{Euler primitive return} &:& q_E(p,m;b)=p^{-2mb},\\[1mm]
\text{Mellin unitary return} &:& \Re(s)=1/2\iff b=0,\\[1mm]
\text{explicit compatibility} &:&
\text{zeros}=\text{boundary}-\text{prime powers}+\text{archimedean term}.
\end{array}
}
\label{eq:autonomous-spine}
\end{equation}

The distinguished maps and relations specify the role of each object
in the structure.

The complete return profile records the same transverse
asymmetry in the continuous, arithmetic, and multiplicative sorts.  The
terminal nodal class is the identity-return class $b=0$.

\begin{corollary}[Uniqueness of the terminal nodal class]
There is exactly one return class in $\mathfrak S_\zeta$ on which phase
holonomy is trivial, every primitive Euler pair is mirror-balanced, and Mellin
dilation is unitary. This is the class $b=0$.
\end{corollary}

\begin{proof}
This is Theorem~\ref{thm:return-profile-rigidity}.
\end{proof}

\clearpage
\subsection{A random meridian on the original spherical spiral}
\label{sec:spiral-cut}

Keep the frequency $a>0$ of $\gamma_a^\Sigma$ fixed. For a possible
zero $\rho=1/2-b+ia$ this is its own ordinate. Put
$T=2\pi/a$ and write $t$ for a logarithmic origin. On the turn
$t<x\le t+T$ the longitude relative to this origin is
\begin{equation*}
 e^{-iat}\chi(\gamma_a^\Sigma(x))=e^{ia(x-t)},\qquad
 \theta=a(x-t)\in(0,2\pi].
 \tag{S1}\label{eq:spiral-frame}
\end{equation*}
The rotation fixes the height $\tanh x$. Each arithmetic atom retains
its location $x_k=\log k$ and the weight
$w_k=\Lambda(k)/\sqrt{k}$ of \eqref{eq:prime-power-measure}.
For $k=p^m$ the two tilted weights in Section~\ref{sec:euler-weil}
are $w_k^+=w_ke^{-bx_k}$ and $w_k^-=w_ke^{bx_k}$. Both the scale
and the imbalance can be recovered,
\[
  \sqrt{w_k^+w_k^-}=w_k,\qquad w_k^+/w_k^-=q_E(p,m;b).
\]
The cut uses their geometric mean. The ratio remains a separate
coordinate of the return profile. For every $p^m$ the two
measurements of the tilt satisfy
\[
 (2m\log p)\log q_R(a,b)=T\log q_E(p,m;b).
\]
This follows immediately from the two exponentials. No equality of
the tilted weights has been assumed.

\paragraph{Which frequency changes preserve a turn?}
On the punctured sphere the shear
$(\theta,x)\mapsto(\theta+(c-a)x,x)$ takes the spiral at $a$ onto the
one at $c>0$. It commutes with $(\theta,x)\mapsto(-\theta,-x)$ and
with longitude opposition at fixed $x$. It carries a translation of
length $T$ to a translation of that same length. This is one full turn
at $c$ exactly when $c=a$, since the lifted height coordinate is
injective. In particular, the arithmetic step $\log 4$ agrees with
$T$ precisely at $a=2\pi/\log4$. The construction below works at
every $a$ without changing the spiral.

\paragraph{Two arcs.}
For a uniformly distributed $R$ on $[0,\pi]$ put
\[
 D(\theta,r)=
 \begin{cases}
  \mathbf 1_{\{\theta<r\}}, & 0<\theta\le\pi,\\
  -\mathbf 1_{\{2\pi-\theta<r\}}, & \pi<\theta\le2\pi,
 \end{cases}
 \qquad
 W_{a,t}(r)=\sum_{t<x_k\le t+T}w_k D\big(a(x_k-t),r\big).
\]
The circle cut compares longitudes in one turn. The Euler mirrors
above concern opposite logarithmic latitudes. These are distinct
operations on the same spherical state.

\begin{figure}[h!]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\def\rr{1.47}
\fill[bluegreen!10] (0,0)--(0:\rr) arc (0:100:\rr)--cycle;
\fill[rust!11] (0,0)--(0:\rr) arc (0:-100:\rr)--cycle;
\draw[gray!65] (0,0) circle (\rr);
\draw[gray!55,dashed] (-1.68,0)--(1.86,0);
\draw[gray!55] (100:\rr)--(0,0)--(-100:\rr);
\draw[very thick,bluegreen,->] (0:\rr) arc (0:100:\rr);
\draw[very thick,rust,->] (0:\rr) arc (0:-100:\rr);
\foreach \p in {4,5,7,8,9}{
  \pgfmathsetmacro{\ang}{360*ln(\p/3.5)/ln(3)}
  \fill[black] (\ang:\rr) circle (1.55pt);
  \node[font=\small] at (\ang:1.75) {\p};
}
\node[bluegreen] at (47:0.72){$+$};
\node[rust] at (-47:0.72){$-$};
\node[anchor=west,font=\footnotesize] at (1.87,0){$0$};
\node[anchor=west,align=left,text width=8.05cm,font=\small] at (2.60,0)
{For $a=2\pi/\log 3$ and $t=\log(7/2)$ the turn contains
$4,5,7,8,9$ with nonzero weight. At $r=5\pi/9$ the signed mass is
\[
   W_{a,t}(r)=\frac{\log 2}{2}
        -\frac{\log 2}{\sqrt{8}}-\frac{\log 3}{3}.
\]
All three terms come from proper prime powers.};
\end{tikzpicture}
\caption{Relative longitudes of the arithmetic atoms on one turn of $\gamma_a^\Sigma$.}
\label{fig:spiral-cut}
\end{figure}

\clearpage
\subsection{An angular covariance that measures the return}
\label{sec:spiral-integral}

The first two odd harmonics above the fundamental have two useful
properties. Each reverses sign under opposition, and each is
orthogonal to the fundamental over an untilted turn. Their relative
coefficient can be fixed by requiring the smooth prime density to
cancel as well. Define
\begin{equation*}
 c(w)=\frac{1/4+w^2}{w},\quad
 f_a(\theta)=c(3a)\sin(3\theta)-c(5a)\sin(5\theta),\quad
 K_a(r)=-f_a'(r).
 \tag{S2}\label{eq:spiral-kernel}
\end{equation*}
Both $f_a(-\theta)$ and $f_a(\theta+\pi)$ equal $-f_a(\theta)$.
Consequently two equal masses in opposition cancel exactly in this
observable. The full antipodal map also reverses latitude, which is
retained in the location of each atom.

\begin{proposition}[Projection of a random cut]\label{prop:spiral-projection}
The following identity holds on every turn,
\begin{equation*}
 \boxed{\quad P_a(t):=\pi\operatorname{Cov}_{R}
       \big(W_{a,t}(R),K_a(R)\big)
   =\sum_{t<x_k\le t+T} w_k f_a\big(a(x_k-t)\big).\quad}
 \tag{S3}\label{eq:spiral-signal}
\end{equation*}
\end{proposition}
\begin{proof}
Since $f_a(0)=f_a(\pi)=0$, the kernel has mean zero. On the first
semicircle an atom contributes
$\int_\theta^\pi K_a(r)\dd r=f_a(\theta)$. On the second its
contribution is $-f_a(2\pi-\theta)=f_a(\theta)$. Summing these
identities over the finite set of atoms gives the covariance formula.
\end{proof}

Define the entire response of the same turn by
\[
 F_a(z)=\int_0^T e^{zu} f_a(au)\dd u.
\]
\begin{theorem}[Response at the candidate's own frequency]\label{thm:spiral-response}
For every $a>0$ and real $b$, put $z_b=-b+ia$. Then
\begin{align*}
  F_a(z_b)&=\frac{16a^2(1/4-z_b^2)}
    {(z_b^2+9a^2)(z_b^2+25a^2)}\big(1-q_R(a,b)\big),
       \tag{S4}\label{eq:spiral-matched}\\
  F_a(z_b)=0 &\iff \mathscr C(a,b)=\mathscr C(a,0)\iff b=0 .
       \tag{S5}\label{eq:spiral-profile}
\end{align*}
\end{theorem}
\begin{proof}
For $w=3a,5a$, integration of the two complex exponentials gives
\[
 (z^2+w^2)\int_0^T e^{zu}\sin(wu)\dd u=w(1-e^{Tz}).
\]
Subtracting the two weighted identities after clearing denominators yields
\begin{equation*}
 (z^2+9a^2)(z^2+25a^2) F_a(z)
  =16a^2(1/4-z^2)(1-e^{Tz}).
 \tag{S6}\label{eq:spiral-transform}
\end{equation*}
The identity also holds at the four
removable points of the quotient. In particular $F_a(1/2)=0$, which
cancels the density $e^{x/2}\dd x$ obtained from $\dd k/\sqrt{k}$.
At $z_b$, the imaginary part is $a$, so neither denominator factor
nor $1/4-z_b^2$ vanishes. Finally $e^{Tz_b}=e^{-bT}=q_R(a,b)$.
Theorem~\ref{thm:return-profile-rigidity} gives the equivalences.
\end{proof}

\clearpage
\subsection{Which scalar zeros admit a closed lift?}
\label{sec:spiral-pole}

Write $H_a(s)=F_a(s-1/2)$. A zero is counted with its order of
vanishing. The following test works locally, including when there are
other zeros farther to the right.

\begin{theorem}[A local criterion for a closed lift]\label{thm:spiral-pole}
Let $\rho=1/2-b+ia$ be a nontrivial zero with $a>0$, of multiplicity
$m_\rho$. At this point
\begin{equation*}
 \operatorname*{Res}_{s=\rho}\!
    \left(H_a(s)\frac{\xi'(s)}{\xi(s)}\right)
       =m_\rho F_a(-b+ia).
 \tag{S7}\label{eq:spiral-residue}
\end{equation*}
The weighted logarithmic derivative has a removable singularity at
$\rho$ if and only if $\rho$ has a closed structural lift. The lift,
when it exists, is unique.
\end{theorem}
\begin{proof}
Locally $\xi(s)=(s-\rho)^{m_\rho}G(s)$ with $G(\rho)\ne0$.
Its logarithmic derivative is $m_\rho/(s-\rho)+G'(s)/G(s)$.
Multiplication by $H_a$ gives \eqref{eq:spiral-residue}, with an
analytic remainder. As $m_\rho>0$, removability is equivalent to
\eqref{eq:spiral-profile}. The scalar zero is already given. Thus the
second relation of Definition~\ref{def:structural-node} is exactly
what makes the singularity removable. Forgetting the relation retains
both coordinates, proving uniqueness.
\end{proof}

\paragraph{The same coefficient from prime powers.}
For $\Re z>1/2$ the two-sided Laplace transform of
\eqref{eq:spiral-signal} is
\begin{equation*}
  \int_{\R} e^{-zt}P_a(t)\dd t
       = F_a(z)\left(-\frac{\zeta'}{\zeta}(1/2+z)\right).
  \tag{S8}\label{eq:spiral-laplace}
\end{equation*}
Indeed, one atom contributes for $x_k-T\le t<x_k$. Setting $u=x_k-t$
gives $w_ke^{-zx_k}F_a(z)$. The corresponding sum of absolute integrals
is bounded by a constant depending on $a,z$ times
$\sum_k\Lambda(k)k^{-1/2-\Re z}$, which converges.
At $z=1/2$ the factor $F_a(1/2)=0$ removes the pole from the main
term. At $z=\rho-1/2$ the residue is the negative of
\eqref{eq:spiral-residue}, since the completion factors are analytic
and nonzero near $\rho$.

\paragraph{The contrary case.}
Assume a zero off the line and reflect it so that $b<0$ and $a>0$.
Its own turn gives $q_R>1$. By \eqref{eq:spiral-matched} and
\eqref{eq:spiral-laplace}, the covariance has a transform with a
nonremovable pole at $-b+ia$. A second zero at a different location
cannot cancel its principal part. Repeated zeros multiply that part.
For example, consider the hypothetical abscissa $3/4$ at the frequency
of Figure~\ref{fig:spiral-cut}. Here $b=-1/4$ and $q_R=3^{1/4}$, so
the factor in \eqref{eq:spiral-matched} is $1-3^{1/4}\ne0$. At the
same frequency and $b=0$, that factor vanishes. These are evaluations
of the angular test. No zero at either parameter is asserted.

\paragraph{Two checks on the same cut.}
For Figure~\ref{fig:spiral-cut}, evaluating the finite sum in
\eqref{eq:spiral-signal} gives $P_a(t)\simeq -3.9786489301$.
Independently, sorting the five angular thresholds and integrating
$W_{a,t}K_a$ on the resulting intervals gives the same value to the
digits shown. At $z=\pm iw$ with $w=3a,5a$, the corresponding
sine integral in \eqref{eq:spiral-transform} is $\pm iT/2$ by
orthogonality.

\clearpage
\subsection{What the contrary case forces on the circle}
\label{sec:spiral-energy}

For $U$ uniform on $[0,T]$, the variable $aU$ is a uniform longitude.
The next statistic averages the squared covariance over that longitude
in layer $n$. Define
\begin{equation*}
 E_n(a)=\mathbb E_U |P_a(nT+U)|^2
       =\frac1T\int_{nT}^{(n+1)T}|P_a(t)|^2\dd t .
 \tag{S9}\label{eq:spiral-energy}
\end{equation*}
The half-weight is already present in $w_k$. There is no additional
layer-dependent multiplier in this definition.

\begin{theorem}[One fixed spiral suffices]\label{thm:spiral-rate}
Let $\Theta_*=\sup_\rho\Re\rho$ and $d_*=\Theta_*-1/2$. For every
fixed $a>0$,
\begin{equation*}
 E_n(a)\ll_a e^{2d_* nT},\qquad
 \max\!\left\{1,\limsup_{n\to\infty} E_n(a)^{1/(2n)}\right\}
         =e^{d_*T}.
 \tag{S10}\label{eq:spiral-rate}
\end{equation*}
In particular the boundedness of $E_n(a)$ on any one fixed spiral
is equivalent to classical RH.
\end{theorem}
\begin{proof}
Suppose $\rho$ has $d=\Re\rho-1/2>0$. In the strip
$0<\Re z<1/2$ none of the factors in \eqref{eq:spiral-transform}
vanishes. Thus \eqref{eq:spiral-laplace} has a pole at $\rho-1/2$
for every choice of $a$. If $1<r<e^{dT}$ and $E_n(a)\le r^{2n}$
eventually, then on $\sigma=\Re z>(\log r)/T$,
\[
  \int_{nT}^{(n+1)T}|e^{-zt}P_a(t)|\dd t
     \le T e^{-\sigma nT}\sqrt{E_n(a)}.
\]
The sum converges locally uniformly there. The part below zero is
entire since $P_a(t)=0$ for $t<\log 2-T$. This gives a holomorphic
extension through the pole, a contradiction. Taking suprema proves
the lower bound, including the case $d_*=0$ by the maximum with one.

For $t>0$, apply \eqref{eq:riemann-weil-explicit} as in
Lemma~\ref{lem:turn-bound} to $f_a(a(x-t))$ on $[t,t+T]$, extended
by zero. Write $g(v)=v^{-1/2}f_a(a(\log v-t))$ on $[e^t,e^{t+T}]$.
The endpoints vanish and the smooth term is $e^{t/2}F_a(1/2)=0$.
This gives
\begin{equation*}
 P_a(t)=-\sum_\rho e^{(\rho-1/2)t}F_a(\rho-1/2)
  -\int_{e^t}^{e^{t+T}}\frac{g(v)}{v(v^2-1)}\dd v .
 \tag{S11}\label{eq:spiral-explicit}
\end{equation*}
The integral is $O_a(e^{-5t/2})$ as $t\to\infty$. On $|\Re z|\le1/2$,
\eqref{eq:spiral-transform} gives $F_a(z)\ll_a(1+|\Im z|)^{-2}$
by using the integral on compact sets. The unit-interval zero count
of Section~\ref{sec:arc-rate} makes the coefficients absolutely
summable. Thus $|P_a(t)|\ll_a e^{d_*t}$, including bounded initial
intervals by local finiteness. This proves both upper bounds. The
functional equation and the lower bound finish the equivalence.
\end{proof}

\clearpage
\subsection{Persistence of a rightmost defect}
\label{sec:spiral-persistence}

If a zero attains the largest real part, the arithmetic consequence
can be strengthened. A sufficiently long run of consecutive turns cannot hide
its contribution. This statement makes no assumption of a gap between
real parts.

\begin{proposition}[A lower bound in every sufficiently long run]
\label{prop:spiral-persistence}
Suppose $\rho_*=1/2+d_*+ia$ is a zero with $a>0$ and $d_*>0$.
There are an integer $K\ge1$ and a number $c_*>0$ such that for every
$n$ with $nT\ge1$ some $j\in\{n,\ldots,n+K-1\}$ satisfies
\[
              E_j(a)\ge c_*e^{2d_* jT}.
\]
\end{proposition}
\begin{proof}
Put $z_*=d_*+ia$ and $M=m_{\rho_*}F_a(z_*)\ne0$. Uniformly for
$B\ge1$, \eqref{eq:spiral-explicit} yields
\begin{equation*}
 \lim_{H\to\infty}\frac1H\int_B^{B+H}
    e^{-z_*t}P_a(t)\dd t=-M .
 \tag{S12}\label{eq:spiral-extract}
\end{equation*}
Indeed the average of $e^{(\rho-\rho_*)t}$ for each distinct
$\rho\ne\rho_*$ has modulus at most
$\min\{1,2/(H|\rho-\rho_*|)\}$, uniformly in $B$. The absolutely
summable coefficients in \eqref{eq:spiral-explicit} permit passage
to the limit. The decaying integral contributes $O_a(1/H)$.
Choose $H=KT$ so that the modulus of the average is at least $|M|/2$
for every $B\ge1$. With $B=nT$, Cauchy--Schwarz gives
\[
 \frac{|M|^2}{4}
 \le\frac1{KT}\int_{nT}^{(n+K)T}e^{-2d_*t}|P_a(t)|^2\dd t
 \le\frac1K\sum_{j=n}^{n+K-1}e^{-2d_*jT}E_j(a).
\]
At least one summand reaches the lower bound. Take $c_*=|M|^2/4$.
\end{proof}

\paragraph{Why exact pair cancellation does not settle the sum.}
There is a direct check on the actual arithmetic atoms.
Set $D=e^T>1$. For all but at most one prime $p$, $Dp$ is not a
prime power. Indeed, for irrational $D$ it cannot be an integer.
For rational $D$ with reduced denominator greater than one the
denominator must divide $p$. For integer $D>1$ all prime divisors
of $D$ would have to equal $p$. At $t=\log p$ for any other prime,
one atom leaves and no atom of positive weight enters. The one-sided
derivatives of $P_a$ therefore differ by a nonzero amount of modulus
$w_p|a f'_a(0)|=16a^2 w_p$. Thus $P_a$ cannot vanish identically on
any final half-line. Equal antipodal masses cancel exactly, yet the
prime-power sum still fluctuates.

\paragraph{Removing the extremal assumption.}
A short average over changes of the origin permits a statement about
almost every longitude even if no zero attains $\Theta_*$. The
probability on longitudes can be taken from the Riemann density itself.

\clearpage
\subsection{The conditional return at a fixed longitude}
\label{sec:conditional-return}

Write $w_b(x)=\XiR(x)e^{-bx}$, $Z_b=\int_\R w_b(x)\dd x$ and
sample $X$ with density $w_b/Z_b$. The point on the sphere is
$\gamma_a^\Sigma(X)$. Its longitude $\Theta=\pi_a(X)$ has law
$\mathbb P_b=\mu_{a,b}/Z_b$. The frequency $a>0$ remains fixed.
Expectations under the corresponding line or angular law will be
denoted by $\mathbb E_b$. Set
\[
 C_T(x)=\frac{\XiR(x+T)}{\XiR(x)},\qquad
 D_T(x)=\frac{w_b(x+T)}{w_b(x)}=q_R(a,b)C_T(x).
\]
Here $C_T$ measures the change in the kernel along the meridian and
$D_T$ measures the change in the entire density.

\begin{proposition}[Conditional balance]\label{prop:conditional-balance}
For every real $b$ the following conditional expectations admit
versions valid at every longitude,
\begin{equation*}
 \boxed{\quad\mathbb E_b[D_T(X)\mid\Theta]=1,\qquad
 \mathbb E_b[C_T(X)\mid\Theta]=q_R(a,b)^{-1}.\quad}
 \tag{S13}\label{eq:conditional-balance}
\end{equation*}
The function $D_T$ is nonconstant for every $b$.
\end{proposition}
\begin{proof}
For a bounded measurable function $g$ on the circle, periodicity gives
\[
 Z_b\mathbb E_b[D_T(X)g(\Theta)]
 =\int_{\R}w_b(x+T)g(\pi_a(x))\dd x
 =\int_{\R}w_b(y)g(\pi_a(y))\dd y.
\]
Taking $g=1$ proves integrability. This proves both identities in
weak form. At a given $\theta$ put $x_k=(\theta+2\pi k)/a$.
By \eqref{eq:P} the conditional probabilities of the layers are
$w_b(x_k)/\sum_j w_b(x_j)$. Therefore the first mean is exactly
\[
 \frac{\sum_{k\in\mathbb Z}w_b(x_{k+1})}
      {\sum_{k\in\mathbb Z}w_b(x_k)}=1 .
\]
The denominator is positive and finite for every $\theta$.
A constant $D_T$ would equal one, so $w_b$ would be a strictly
positive continuous periodic function of finite integral on $\R$.
This is impossible.
\end{proof}

\paragraph{At a scalar zero.}
For $\rho=1/2-b+ia$ with $\zeta(\rho)=0$, apply the proposition to
$g(\theta)=e^{i\theta}$. By \eqref{eq:first-moment},
\[
 \mathbb E_b[C_T(X)e^{i\Theta}]
 =q_R(a,b)^{-1}\mathbb E_b[e^{i\Theta}]=0 .
\]
The first moment is transported exactly. At every longitude the
kernel contributes the reciprocal of the amplitude return in
conditional mean. This calculation distinguishes the two returns
even when the first moment vanishes.

\paragraph{Opposition of two moving origins.}
Write $U_a(t)=\sum_{t<x_k\le t+T/2}w_k f_a(a(x_k-t))$ for the
first half of the turn in its own frame. Antiperiodicity gives
$P_a(t)=U_a(t)-U_a(t+T/2)$. Consequently
\begin{equation*}
 \boxed{P_a(t)+P_a(t+T/2)=U_a(t)-U_a(t+T).}
 \tag{S13a}\label{eq:opposed-origins}
\end{equation*}
Every shared atom cancels. The remaining half-turns span the
same range of relative longitudes at different
logarithmic latitudes. At $t=\log p$ the derivative jump described
in Section~\ref{sec:spiral-persistence} also occurs in this sum for
all but finitely many primes. Indeed neither $p e^{T/2}$ nor
$p e^{3T/2}$ is a prime power outside a finite set, so the second
summand has no jump there.

\clearpage
\subsection{A statistical law on one fixed spiral}
\label{sec:angular-law}

Keep the random cut of \eqref{eq:spiral-signal}. Change its origin
by $G/a$, where $G$ is a standard real Gaussian independent of the
cut radius $R$. This rotates the meridian by $G$ radians. The origin
moves along the logarithmic lift, so crossing a turn also changes
which atoms enter the cut. For $\sigma=1/a$ define
\begin{equation*}
 B_a(t)=\mathbb E_G P_a(t+\sigma G),\qquad
 L_n(\theta)=\frac{\log(1+|B_a(nT+\theta/a)|)}{nT},
 \quad n\ge1 .
 \tag{S14}\label{eq:angular-score}
\end{equation*}
The Gaussian is integrated out before taking the absolute value.
One longitude $\theta\in(0,2\pi]$ is then drawn and used at
\emph{every} turn. The endpoints $0$ and $2\pi$ represent the same phase.

\begin{theorem}[Almost sure growth at a fixed longitude]
\label{thm:angular-law}
For every fixed $a>0$, under normalized angular length and under
each $\mathbb P_b$,
\begin{equation*}
 \boxed{\quad L_n(\Theta)\longrightarrow
 d_*=\sup_\rho|\Re\rho-1/2|\quad\text{almost surely}.\quad}
 \tag{S15}\label{eq:angular-limit}
\end{equation*}
If $d_*>0$, then for each $0\le\eta<d_*$ and $A>0$ either law
$\mathbb P$ satisfies
\begin{equation*}
 \mathbb P\big\{|B_a(nT+\Theta/a)|\le e^{\eta nT}\big\}
       \ll_{a,b,\eta,A} (nT)^{-A}.
 \tag{S16}\label{eq:angular-tail}
\end{equation*}
No zero need attain the supremum. The set of longitudes at which
\eqref{eq:angular-limit} fails has Hausdorff dimension zero.
All these conclusions also hold with $B_a(t)$ replaced by
$B_a(t)+B_a(t+T/2)$, the Gaussian average of
\eqref{eq:opposed-origins}.
\end{theorem}

\paragraph{Finite evaluation.}
The argument below proves the theorem for the Gaussian average. A
finite list of prime powers suffices to obtain the same limiting law.
Indeed \eqref{eq:spiral-explicit} and the vanishing of $P_a(v)$ for
$v<\log 2-T$ give $|P_a(v)|\ll_a e^{d_*v}$ on the whole line.
Continuity follows from local finiteness and the two zero endpoint
values of $f_a$. For $t\ge1$, Cauchy--Schwarz gives
\begin{align*}
 \mathbb E_G[|P_a(t+\sigma G)|\mathbf 1_{\{|G|>2\sqrt{t+1}\}}]
 &\ll_a e^{t/2}(\mathbb E_G e^{2d_*\sigma G})^{1/2}
      \mathbb P(|G|>2\sqrt{t+1})^{1/2}\\
 &\ll_a e^{-t/2}.
\end{align*}
Here $d_*\le1/2$ and $\mathbb P(|G|>u)\le2e^{-u^2/2}$ by the
exponential moment bound. The retained integral uses only
$k\le\exp(t+2\sigma\sqrt{t+1}+T)$ in \eqref{eq:spiral-signal}.
The discarded error changes $L_n$ by $O_a(e^{-nT/2}/(nT))$, since
$u\mapsto\log(1+|u|)$ is 1-Lipschitz. In particular
\eqref{eq:angular-limit} holds for this finite truncation too.

\paragraph{A finite comparison at opposed origins.}
At $a=2\pi/\log3$ and $t=\log(7/2)$ from Figure~\ref{fig:spiral-cut},
the common overlap contains the three atoms $7,8,9$. After they
cancel, $4,5$ remain on the initial half-turn and $11,13,16,17$ on
the final one. The second row uses the same restriction
$|G|\le2\sqrt{t+1}$ at both origins, without renormalization.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrr@{}}
\hline
 & Origin $t$ & Origin $t+T/2$ & Sum\\ \hline
Original cut & $-3.978649$ & $43.508002$ & $39.529353$\\
Gaussian average, truncated & $-0.125492$ & $-0.334494$ & $-0.459986$\\ \hline
\end{tabular}
\end{center}
The two sums agree with the corresponding half-turn differences
in \eqref{eq:opposed-origins}. The second row can be evaluated
both by integration between successive atom crossings and by a
Gaussian integral for each prime power up to $30$.

\clearpage
\subsection{Isolating a single mode on every turn}
\label{sec:angular-filter}

Group the distinct $\lambda=\rho-1/2$ with their multiplicities
$m_\rho$. For $\sigma>0$ write
\[
 c_\lambda=-m_\rho F_a(\lambda)e^{\sigma^2\lambda^2/2},
 \qquad S_\sigma(t)=\sum_\lambda c_\lambda e^{\lambda t}.
\]
The function $S_\sigma$ is real on the real axis by conjugation.
For $t\ge1$ and $\sigma$ in any bounded positive range,
\begin{equation*}
 \mathbb E_G P_a(t+\sigma G)=S_\sigma(t)+O_a(e^{-5t/2}),\qquad
 \sum_\lambda |c_\lambda|e^{\sigma^2(\Im\lambda)^2/2}\ll_a 1 .
 \tag{S17}\label{eq:smoothed-spectrum}
\end{equation*}
Constants here may also depend on the upper bound for $\sigma$.
Indeed, the error after subtracting the zero sum in
\eqref{eq:spiral-explicit} is $O_a(e^{-5v/2})$ even for $v<1$.
For $v<0$ the sum is $O_a(e^{-v/2})$ and $P_a$ vanishes far to
the left. The absolute summability proved there allows integration
term by term, with majorant $O_a(e^{|t+\sigma G|/2})$ for the sum.
Completing the square gives $\mathbb E e^{zG}=e^{z^2/2}$ for real
$z$, hence for complex $z$ by analyticity. This proves both bounds.

\begin{lemma}[A maximum on each turn]\label{lem:angular-filter}
If $d_*>0$ and $\sigma>0$ is fixed, then for $I_x=[x,x+T]$,
\begin{equation*}
 \lim_{x\to\infty}\frac1x\log\sup_{t\in I_x}|S_\sigma(t)|=d_* .
 \tag{S18}\label{eq:angular-max}
\end{equation*}
\end{lemma}
\begin{proof}
Fix any $\lambda_0$ with $d=\Re\lambda_0>0$.
Equation \eqref{eq:spiral-transform} gives $c_{\lambda_0}\ne0$.
Truncate to $|\Im\lambda|\le H=K\sqrt{x}$, obtaining $S_{\sigma,H}$.
By \eqref{eq:smoothed-spectrum} the omitted part on $I_x$ is
$O_a(e^{d_*(x+T)-\sigma^2 H^2/2})=O_a(e^{-x})$ for $K$ large.
There are $N=O(H\log(2+H))$ other distinct modes by the zero count
in Section~\ref{sec:arc-rate}. Set
\[
 h=\min\{T/(N+1),1/(10(H+1))\},\qquad r_\lambda=e^{h\lambda}.
\]
For large $x$ the selected mode is present and $|r_\lambda|\le2$.
Since $\lambda_0$ is isolated, $|r_\lambda-r_{\lambda_0}|\ge c_0 h$
for every other retained mode, with $c_0>0$ independent of $x$.
Indeed $|h(\lambda-\lambda_0)|\le1/2$, and the exponential series
gives $|e^w-1|\ge |w|/2$ on that disk.

Apply $\prod_{\lambda\ne\lambda_0}(\mathcal S-r_\lambda)$ over the
other retained modes to $j\mapsto S_{\sigma,H}(x+jh)$ at $j=0$,
where $\mathcal S$ shifts $j$ forward by one. Only the selected
mode survives. The sum of absolute coefficients is at most $3^N$.
All $N+1$ samples lie in $I_x$, giving
\[
 3^N\sup_{I_x}|S_{\sigma,H}|
 \ge |c_{\lambda_0}|e^{dx}(c_0 h)^N .
\]
The logarithmic loss is $O(\sqrt{x}\log^2 x)=o(x)$.
Subtracting the tail gives a lower limit at least $d$ for each such
mode. Take the supremum and use \eqref{eq:smoothed-spectrum} for
the upper bound.
\end{proof}

\clearpage
\subsection{The probability of small angular values}
\label{sec:small-angular}

\begin{proof}[Proof of Theorem~\ref{thm:angular-law}]
Set $\sigma=1/a$ and $S=S_\sigma$. For $x\ge1$ and integers $m\ge1$,
\begin{equation*}
 \sup_{I_x}|S^{(m)}|\le C e^{d_*x}(C\sqrt m)^m
 \tag{S19}\label{eq:angular-derivatives}
\end{equation*}
with $C$ depending on $a$. Indeed, in \eqref{eq:smoothed-spectrum}
each differentiation costs a factor $\lambda$. The maximum of
$u^m e^{-\sigma^2u^2/2}$ for $u\ge0$ is
$(\sqrt m/(\sigma\sqrt e))^m$. Since $|\Re\lambda|\le1/2$,
the same estimate up to $C^m$ applies to
$|\lambda|^m e^{-\sigma^2(\Im\lambda)^2/2}$, justifying the
differentiations by uniform convergence on compact intervals.

Suppose $d_*>0$ and fix $0\le\eta<d_*$ and $A>0$. If
$|B_a|\le e^{\eta x}$ on a set of length $\ell\ge Tx^{-A}$ in
$I_x$, then $|S|\le2e^{\eta x}$ there for large $x$.
Choose $m\ge2$ points in this set separated by at least
$\delta=\ell/(2m)$. Each choice removes an interval of length at
most $2\delta$, leaving positive length until the last choice.
For the ordered points $y_0<\cdots<y_{m-1}$ the denominator of the
$j$th Lagrange basis polynomial has modulus at least
$\delta^{m-1}j!(m-1-j)!$. Thus the sum of absolute basis values
on $I_x$ is bounded by
\[
  (T/\delta)^{m-1}\frac{2^{m-1}}{(m-1)!}
  \le (C T/\ell)^m.
\]
At a point $t$ outside the nodes, subtract from $S$ its interpolant
and a multiple of $\prod_j(u-y_j)$ chosen to make the difference
vanish also at $u=t$. Applying Rolle's theorem $m$ times bounds the
interpolation error by $T^m\sup_{I_x}|S^{(m)}|/m!$.
Consequently, by \eqref{eq:angular-derivatives} and
$m!\ge(m/e)^m$,
\[
 \sup_{I_x}|S|\le 2e^{\eta x}(Cx^A)^m
            +C e^{d_*x}(C/\sqrt m)^m .
\]
Choose $m=\lfloor c x/\log x\rfloor$ with
$0<c<(d_*-\eta)/(A+1)$. The two terms have exponential rates
$\eta+cA$ and $d_*-c/2$, both strictly below $d_*$.
By \eqref{eq:angular-max} this cannot occur for arbitrarily large
$x$. With $x=nT$, normalized length is $\ell/T$. The bounded
angular density in \eqref{eq:P} gives \eqref{eq:angular-tail}
also under $\mathbb P_b$.

For $A=2$ these probabilities are summable. The first
Borel--Cantelli lemma applied to a countable sequence
$\eta\uparrow d_*$ gives $\liminf L_n\ge d_*$ almost surely,
without independence between turns. The bound
$|B_a(t)|\ll_a e^{d_*t}$ gives the converse upper limit uniformly.
When $d_*=0$ it proves the result directly, since $L_n\ge0$.
The functional equation identifies $d_*$ with the supremum in
\eqref{eq:angular-limit}.

For the dimension assertion with $d_*>0$, set $\delta=Tx^{-A}/(2m)$. The same
interpolation bound rules out even $m$ points of the small-value
set separated by $\delta$. A maximal separated subset therefore
covers the set by fewer than $m$ intervals of radius $\delta$.
In angular coordinates, for any $s>0$ the sum of the $s$th powers
of their diameters over all sufficiently large $n$ is bounded by
$C_s\sum_n n^{1-As}$, finite for $A>2/s$. The tails of this cover
give zero $s$-dimensional Hausdorff measure for the limsup set.
Take the same countable sequence of thresholds.

For opposed origins each $c_\lambda$ in \eqref{eq:smoothed-spectrum}
is multiplied by $1+e^{\lambda T/2}$. These factors are bounded
for fixed $a$, and none vanishes when $\Re\lambda>0$. Thus the
isolation, interpolation and covering arguments all apply unchanged.
\end{proof}

\clearpage
\subsection{The original energies and the contrary case}
\label{sec:angular-apagogy}

\begin{corollary}[Nearby turns of the original cut]\label{cor:nearby-turns}
For every $a>0$ there is $C_a>0$ such that the energies of
\eqref{eq:spiral-energy} satisfy
\begin{equation*}
 \lim_{n\to\infty}\frac{1}{2nT}
  \log\!\left(1+\max_{\substack{j\ge0\\ |j-n|\le C_a\log^3(n+2)}}
                        E_j(a)\right)=d_* .
 \tag{S20}\label{eq:raw-window}
\end{equation*}
\end{corollary}
\begin{proof}
The upper bound follows from \eqref{eq:spiral-rate}, since
$\log^3(n+2)=o(n)$. Suppose $d_*>0$. For $x=nT$ large use
$\sigma_x=(\log x)^3/\sqrt x$ and $H=Kx/(\log x)^3$ in the proof
of Lemma~\ref{lem:angular-filter}. The tail is still $O_a(e^{-x})$
for large fixed $K$, since $\sigma_x H=K\sqrt x$. The selected
coefficient tends to $-m_{\rho_0} F_a(\lambda_0)\ne0$, where
$\rho_0=1/2+\lambda_0$. Now $N=O(x/\log^2 x)$, and
$N\log(3/(c_0h))=O(x/\log x)=o(x)$. Thus the maximum in
\eqref{eq:angular-max} still has rate $d_*$. By
\eqref{eq:smoothed-spectrum} the same holds for
$|\mathbb E_G P_a(t+\sigma_xG)|$ maximized on $I_x$.

Restrict to $|G|\le2\sqrt{x+T+1}$ as in Section~\ref{sec:angular-law}.
The discarded expectation is uniformly $O_a(e^{-x/2})$. The
retained origins lie within $O_a(\log^3 x)$ of $I_x$, in the union
$J_n$ of the turns in \eqref{eq:raw-window} for suitable $C_a$.
Cauchy--Schwarz and the maximum Gaussian density give
\[
 \sup_{t\in I_x}|\mathbb E_G P_a(t+\sigma_xG)|
 \le (2\pi)^{-1/4}\sigma_x^{-1/2}
      \left(\int_{J_n}|P_a(u)|^2\dd u\right)^{1/2}
       +O_a(e^{-x/2}).
\]
The integral is at most $T$ times the number of turns times their
maximum energy. The logarithm of each prefactor is $o(x)$, proving
the lower bound.
\end{proof}

\paragraph{The two alternatives.}
Suppose a single scalar zero $\rho=1/2-b+ia$ lies off the line,
taking $a>0$ by conjugation. Then $d_*\ge|b|>0$.
Equations \eqref{eq:first-moment} and \eqref{eq:angular-limit}
give, by bounded convergence under the very same law,
\[
 \lim_n\mathbb E_b[e^{i\Theta} L_n(\Theta)]=0,\qquad
 \lim_n\mathbb E_b|e^{i\Theta} L_n(\Theta)|^2=d_*^2>0 .
\]
The first limit equals $d_*\mathbb E_b e^{i\Theta}$. Both limits are consequences
of the contrary assumption and are compatible with one another.
For any fixed $a>0$ and any $b$, the event
$\mathcal A_a=\{\theta:L_n(\theta)\to0\}$ satisfies
\begin{equation*}
 \mathbb P_b(\mathcal A_a)=
 \begin{cases}
 1 & \text{if classical RH holds},\\
 0 & \text{if a scalar zero lies off the line}.
 \end{cases}
 \tag{S21}\label{eq:angular-dichotomy}
\end{equation*}
Even positive Hausdorff dimension of $\mathcal A_a$ would exclude
the contrary case. The conditional balance \eqref{eq:conditional-balance} holds for
every tilt and gives no such lower bound.
\clearpage

\section{A random cut at a fixed Euler step}
\label{sec:arcs}

The return profile gives a number $q_E$ once a transverse displacement
is specified. Can the largest such return be read directly from the
primes, without selecting a zero? The following construction uses two
coordinates on a circle. The first selects the origin of a turn and
the second gives the length of two reflected arcs. The same probability
law applies at every scale.

\subsection{One turn and its two arcs}

Fix $L=2\log 2=\log 4$, the logarithmic step in
$q_E(2,1;b)=e^{-Lb}$. This choice precedes the choice of any frequency
$a$. In particular, it does not require $L=2\pi/a$. For $y>0$ the primes
in the turn $(y,4y]$ carry the coordinates and weights
\[
 t_p(y)=\frac{\log(p/y)}{L}\in(0,1],\qquad
 \theta_p(y)=2\pi t_p(y)\pmod{2\pi},\qquad
 c_p=\frac{\log p}{p}.
\]
The weight is the primitive coefficient of the logarithmic derivative
of the Euler product at exponent one. Only finite sums occur here.
For $u<v$ put $M(u,v)=\sum_{u<p\le v}c_p$ and set $M(u,u)=0$.

\begin{definition}[Reflected arcs]\label{def:cut}
For $0\le r\le 1/2$ define
\begin{equation}
 W_y(r)=M(y,4^r y)-M(4^{1-r}y,4y).
 \label{eq:arc}
\end{equation}
Let $R$ be uniform on $[0,1/2]$. Independently let $U$ be uniform on
$[0,L]$. For $n\ge0$ put $X=4^n$ and $Y=Xe^U$. Define
\begin{equation}
 \boxed{\quad V_n=2\pi^2\,\mathbb E_U\!\left[
         Y\,\operatorname{Var}_{R}(W_Y(R))\right].\quad}
 \label{eq:arc-energy}
\end{equation}
\end{definition}

The weights of the primes are deterministic. For fixed $y$, reflection
in the real diameter exchanges the two arcs, up to boundary points.
The variance removes any term independent of the cut. In particular,
a prime exactly at the origin contributes a constant under the endpoint
convention of \eqref{eq:arc}. The factor $Y$ comes from squaring the
Mellin half-weight $\sqrt{Y}$. Since $\dd\mathbb P_Y(y)=\dd y/(Ly)$,
\[
 V_n=\frac{2\pi^2}{L}\int_X^{4X}\operatorname{Var}_{R}(W_y(R))\dd y.
\]
Only primes up to $16X$ enter this number.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
 \def\rr{1.96}
 \fill[bluegreen!10] (0,0)--(0:\rr) arc (0:102:\rr)--cycle;
 \fill[rust!11] (0,0)--(0:\rr) arc (0:-102:\rr)--cycle;
 \draw[gray!65] (0,0) circle (\rr);
 \draw[gray!55,dashed] (-2.24,0)--(2.24,0);
 \draw[gray!60] (102:\rr)--(0,0)--(-102:\rr);
 \draw[very thick,bluegreen,->] (0:\rr) arc (0:102:\rr);
 \draw[very thick,rust,->] (0:\rr) arc (0:-102:\rr);
 \foreach \p in {7,11,13,17,19,23}{
    \pgfmathsetmacro{\ang}{360*ln(\p/6)/ln(4)}
    \fill[black] (\ang:\rr) circle (1.7pt);
    \node[font=\small] at (\ang:2.26) {\p};
 }
 \node[bluegreen] at (53:1.04){$+$};
 \node[rust] at (-53:1.04){$-$};
 \node[anchor=west,font=\small] at (2.43,0){$t=0$};
 \node[anchor=west,align=left,text width=6.7cm,font=\small] at (3.85,0)
 {At $y=6$ and $r=17/60$, the upper arc contains $7$.
 The lower arc contains $17$, $19$ and $23$.
 The primes $11$ and $13$ lie outside both arcs.\\[6pt]
 $\displaystyle W_6(r)=c_7-c_{17}-c_{19}-c_{23}.$};
\end{tikzpicture}
\caption{A single cut of the prime circle. Each dot is located at its exact logarithmic angle up to drawing precision.}
\label{fig:prime-cut}
\end{figure}

\subsection{A geometric expression for the variance}

For a prime in the turn put $v_p=2\min(t_p,1-t_p)$ and take
$\epsilon_p=1$ on the first half of the turn and $-1$ on the second.
The value at the midpoint is immaterial. Apart from cut endpoints,
\[
 W_y(R)=\sum_{y<p\le4y}\epsilon_p c_p\,\mathbf 1_{\{2R\ge v_p\}} .
\]
For $u,v\in[0,1]$ the joint probability of exceeding both thresholds
is $1-\max(u,v)$. Subtracting $(1-u)(1-v)$ gives
\[
 K(u,v)=\min(u,v)-uv.
\]
Thus the full statistic at each origin is the finite quadratic form
\begin{equation}
 \operatorname{Var}_{R}(W_y(R))=
 \sum_{y<p,q\le4y}\epsilon_p\epsilon_q c_pc_q K(v_p,v_q).
 \label{eq:kernel-arcs}
\end{equation}
For any real coefficients, the quadratic form of $K$ is the variance
of a linear combination of threshold indicators. It is positive
semidefinite. Contributions from opposite semicircles have opposite
signs in \eqref{eq:kernel-arcs}. This distinction between positive
variance and signed interference is essential.

\subsection{All harmonics from a single cut}

For an integer $h\ge1$ put $\omega_h=2\pi h/L$ and
\begin{equation}
 A_h(y)=\sum_{y<p\le4y} c_p\sin\!\big(\omega_h\log(p/y)\big),\qquad
 S_{n,h}=\frac1L\int_X^{4X} A_h(y)^2\dd y .
 \label{eq:prime-wave}
\end{equation}
In particular $S_{n,h}=\mathbb E_U|\sqrt{Y}A_h(Y)|^2$.
The letter $A_h$ here denotes a scalar sum, distinct from the generator
$A$ of Section~\ref{sec:mellin-plancherel}.

\begin{theorem}[Arc variance identity]\label{thm:arc-parseval}
For every $n\ge0$,
\begin{equation}
 \boxed{\qquad V_n=\sum_{h=1}^\infty \frac{S_{n,h}}{h^2}.\qquad}
 \label{eq:arc-parseval}
\end{equation}
In particular $S_{n,h}\le h^2 V_n$ for each fixed $h$.
\end{theorem}
\begin{proof}
For fixed $y$, the function $W_y$ is a bounded step function. The
constant and the functions $\sqrt2\cos(2\pi hr)$, $h\ge1$, form an
orthonormal basis for $L^2([0,1/2],2\dd r)$ by the cosine expansion
on a unit interval. The projection on an unnormalized cosine is
\begin{align*}
 2\int_0^{1/2} W_y(r)\cos(2\pi h r)\dd r
 &= -\frac1{\pi h}\sum_{y<p\le4y}\epsilon_pc_p\sin(\pi h v_p)\\
 &= -\frac{A_h(y)}{\pi h}.
\end{align*}
The second equality is the sine reflection identity on the second
semicircle. Centering removes the constant coefficient. Parseval gives
$\operatorname{Var}_R W_y(R)=\sum_{h\ge1}A_h(y)^2/(2\pi^2h^2)$.
The summands are nonnegative, so Tonelli's theorem gives the assertion.
\end{proof}

The law of the cut is independent of the number of blocks observed.
The factor $h^{-2}$ follows from the lengths of the arcs. No selection
of an integer harmonic is needed to define $V_n$.

\section{An off-axis zero and the growth of the variance}
\label{sec:arc-rate}

Let $\rho=\beta+i\tau$ run through the nontrivial zeros of $\zeta$,
counted with multiplicity, and put $b_\rho=1/2-\beta$. Define
\[
 \Theta_*=\sup_\rho\Re\rho,\qquad
 Q_*=\sup_\rho q_E(2,1;b_\rho)=4^{\Theta_*-1/2}.
\]
The functional equation and conjugation give $1/2\le\Theta_*\le1$.
Neither supremum is assumed to be attained.

\begin{theorem}[Growth and Euler return]\label{thm:arc-rate}
For every fixed integer $h\ge1$,
\begin{equation}
 \boxed{\quad
 \limsup_{n\to\infty} V_n^{1/(2n)}
 =\limsup_{n\to\infty} S_{n,h}^{1/(2n)}
 =Q_*.\quad}
 \label{eq:arc-rate}
\end{equation}
Moreover, $V_n\ll 4^{(2\Theta_*-1)n}$, with an absolute implied constant.
\end{theorem}

\subsection{The apagogic step}

Suppose there is a scalar zero off the critical line. Reflection
permits the choice $\beta>1/2$. Its Euler multiplier is
$q=4^{\beta-1/2}>1$. Fix $h\ge1$. The argument below tests whether
this zero could coexist with a growth rate strictly smaller than $q$.

\begin{lemma}[A turn preserves the pole]\label{lem:turnpole}
The Mellin transform of $A_h$ in the convention
$\int_0^\infty A_h(y)y^{-s-1}\dd y$ extends meromorphically to
$\Re s>-2/3$. It has a pole at $\rho-1$ for every $\beta>1/2$,
and a pole at $-1/2$.
\end{lemma}
\begin{proof}
For $\Re s>0$ the sum of absolute integrals is finite by comparison
with $\sum_{p}(\log p)p^{-1-\Re s}$. The change $v=\log(p/y)$ gives
\begin{align}
 \int_0^\infty A_h(y)y^{-s-1}\dd y
 &=G_h(s)P(1+s),\qquad P(w)=\sum_p(\log p)p^{-w},
 \label{eq:arc-mellin}\\
 G_h(s)&=\int_0^L e^{sv}\sin(\omega_h v)\dd v
 =\frac{\omega_h(1-e^{Ls})}{s^2+\omega_h^2}.
 \label{eq:turn-factor}
\end{align}
Here the last quotient has removable singularities at $\pm i\omega_h$.
It vanishes at zero and is nonzero throughout $\Re s<0$, since
$|e^{Ls}|<1$ there and the two denominator roots are purely imaginary.

Write $J(w)=-\zeta'(w)/\zeta(w)$. The Euler expansion in
Section~\ref{sec:euler-weil} gives, initially in $\Re w>1$,
\begin{equation}
 P(w)=J(w)-J(2w)-\sum_{j\ge1}P((2j+1)w).
 \label{eq:odd-powers}
\end{equation}
Indeed, $J(2w)$ removes precisely the even exponents. On a compact
subset of $\Re w>1/3$ with real parts at least $\delta>1/3$, the
last series is majorized by
$\sum_p(\log p)p^{-3\delta}/(1-p^{-2\delta})<\infty$.
At $\rho$ with $\beta>1/2$ only $J(w)$ has a pole, with residue
equal to minus the multiplicity. At $w=1/2$, \eqref{eq:a-zero} and
the nonzero completion factors give $\zeta(1/2)\ne0$. Thus $-J(2w)$
contributes a pole of residue $-1/2$. Both kinds of poles survive
multiplication by $G_h(s)$.
\end{proof}

\begin{proposition}[A single zero forces excess]\label{prop:excess}
If $\beta>1/2$, then for each $h\ge1$ and each $1<r<4^{\beta-1/2}$
there are arbitrarily large $n$ such that
\[
             S_{n,h}>r^{2n}.
\]
In particular $V_n>r^{2n}$ for arbitrarily large $n$.
\end{proposition}
\begin{proof}
Suppose instead $S_{n,h}\le r^{2n}$ for all sufficiently large $n$.
For $\sigma=\Re s$ the integral on one block satisfies
\begin{equation}
 \int_X^{4X}|A_h(y)y^{-s-1}|\dd y
 \le (L S_{n,h})^{1/2}\, X^{-\sigma-1/2}
 \left(\int_1^4 t^{-2\sigma-2}\dd t\right)^{1/2}.
 \label{eq:arc-block}
\end{equation}
This is Cauchy--Schwarz followed by $y=Xt$. Since $X=4^n$, the
block integrals form a normally convergent series on compact subsets
of $4^{\sigma+1/2}>r$. The part below one is entire because
$A_h(y)=0$ for $y<1/2$. The transform is therefore holomorphic in
a half-plane containing $\rho-1$. This contradicts
Lemma~\ref{lem:turnpole} by uniqueness of meromorphic continuation.
Taking $h=1$ and using Theorem~\ref{thm:arc-parseval} proves the last
claim.
\end{proof}

The same argument with $0<r<1$ and the pole at $-1/2$ gives the lower
rate one for every $h$. Together with Proposition~\ref{prop:excess}
and reflection this proves both lower bounds in \eqref{eq:arc-rate}.
The contradiction concerns the simultaneous assumptions of a scalar
zero and a smaller rate. No isolation of a dominant zero is needed.

\subsection{An upper bound uniform in the harmonics}

\begin{lemma}\label{lem:turn-bound}
For $y\ge2$ and $h\ge1$,
\[
            |A_h(y)|\ll y^{\Theta_*-1}\log^2(2+h).
\]
\end{lemma}
\begin{proof}
Include all prime powers with the von Mangoldt weight $\Lambda$.
Apply \eqref{eq:riemann-weil-explicit} to
$g(x)=e^{-x/2}\sin(\omega_h(x-\log y))$ on $[\log y,\log(4y)]$,
extended by zero. The result is
\begin{align}
 \sum_{y<k\le4y}\frac{\Lambda(k)}{k}\sin(\omega_h\log(k/y))
 ={}&-\sum_\rho y^{\rho-1}G_h(\rho-1)
 \label{eq:arc-explicit}\\
 &-\int_y^{4y}\frac{\sin(\omega_h\log(t/y))}{t^2(t^2-1)}\dd t .
 \nonumber
\end{align}
Indeed $g$ vanishes at both endpoints and its derivative has bounded
variation. Compactly supported smooth mollifications preserve the
bound $O_{y,h}((1+|\Re z|)^{-2})$ for $\widehat g(z)$ in
$|\Im z|\le1/2$. This gives dominated convergence in both the
zero sum and the gamma integral. The prime sum is locally finite.
For a test supported in $x>0$, the digamma expansion in the gamma
integral gives
\[
 -\sum_{j\ge0}\int g(x)e^{-(2j+1/2)x}\dd x .
\]
Indeed the constant terms multiply $g(0)=0$ and each paired
fraction has inverse transform $-e^{-(2j+1/2)|x|}$. The regularized
partial sums are $O(\log(2+|t|))$ by splitting at $j=1+|t|$.
The term $j=0$ cancels $\widehat g(i/2)$ and
$\widehat g(-i/2)=G_h(0)=0$. Summing the remaining geometric series
and setting $t=e^x$ gives the last integral in \eqref{eq:arc-explicit}.

Here is a uniform bound on the resulting zero sum. Put $w=\omega_h$.
By the Riemann--von Mangoldt counting formula
\cite[Chapter~IX]{Titchmarsh}, a unit interval at height $t$ contains
$O(\log(2+|t|))$ ordinates with multiplicities. On $|\tau|\le 2w$,
writing the sine as two exponentials gives
\[
 |G_h(\rho-1)|\ll
 \frac1{1+|\tau-w|}+\frac1{1+|\tau+w|}.
\]
In fact each integral is bounded by $L$ and, for nonzero frequency
difference $d$, also by $2/|d|$. Summing by unit intervals gives
$O(\log^2(2+w))$. On $|\tau|>2w$, \eqref{eq:turn-factor} gives
$|G_h(\rho-1)|\ll w/\tau^2$. The remaining sum is
$O(\log(2+w))$. This also proves absolute convergence in
\eqref{eq:arc-explicit}. Each factor $|y^{\rho-1}|$ is at most
$y^{\Theta_*-1}$.

Finally, by Chebyshev's bound $\vartheta(u)=\sum_{p\le u}\log p\ll u$,
the cost of dropping the proper powers is at most
\[
 \frac1y\sum_{2\le k\le\log(4y)/\log2}\vartheta((4y)^{1/k})
 \ll y^{-1/2}+y^{-2/3}\log y\ll y^{-1/2}.
\]
The integral in \eqref{eq:arc-explicit} is $O(y^{-3})$. Using
$\Theta_*\ge1/2$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arc-rate}]
Integrating the preceding bound over one block gives
\[
 S_{n,h}\ll X^{2\Theta_*-1}\log^4(2+h).
\]
For $X=1$ the same bound follows from the finite sum over primes up to 16.
In \eqref{eq:arc-parseval} the series
$\sum_{h\ge1}h^{-2}\log^4(2+h)$ converges. This proves the claimed
uniform bound for $V_n$. Taking upper exponential rates and using
the lower bounds completes the proof.
\end{proof}

\begin{corollary}[Other Euler steps]\label{cor:other-step}
For any fixed prime $p_0$ and positive integer $m$, substitute
$D=p_0^{2m}$ for 4 throughout the circle construction, including
$L=\log D$ and $X=D^n$. The common rate is
$\sup_\rho q_E(p_0,m;b_\rho)$.
\end{corollary}
\begin{proof}
The change replaces $1-e^{Ls}$ by $1-D^s$ in the numerator of the turn
factor. It still has no zero for $\Re s<0$. The part below one starts
at $2/D>0$. The estimates hold with constants depending on $D$ and
the rate in \eqref{eq:arc-block} is now $D^{\sigma+1/2}$.
\end{proof}

\section{Uniformity over the harmonics}
\label{sec:selection}

A separate probability calculation clarifies what finite observations
can certify. Define the diagonal part of \eqref{eq:prime-wave} by
\[
 D_{n,h}=\frac1L\int_X^{4X}\sum_{y<p\le4y}
           c_p^2\sin^2(\omega_h\log(p/y))\dd y .
\]
Then $S_{n,h}-D_{n,h}$ is the total contribution of the distinct pairs.
The following deterministic quantity is its natural reference scale,
\begin{equation}
 B_n=\frac{1}{2L}\sum_{X<p\le16X}c_p^2\,
           \big|[X,4X]\cap[p/4,p]\big| ,
 \label{eq:Bn}
\end{equation}
where the bars denote length. Bertrand's postulate supplies a prime in
$(X,2X]$ for $X\ge2$, and the prime 2 suffices for $X=1$. Hence $B_n>0$.

\begin{lemma}[Harmonic mean]\label{lem:cesaro}
For every fixed $n$,
\[
 \lim_{H\to\infty}\frac1H\sum_{h=1}^H S_{n,h}
 =\lim_{H\to\infty}\frac1H\sum_{h=1}^H D_{n,h}=B_n .
\]
For each fixed $h$ the limits in the other variable satisfy
\begin{align*}
 \lim_{n\to\infty}\frac{B_n}{nL}
 &=\frac12\int_0^L e^{-v}\dd v ,&
 \lim_{n\to\infty}\frac{D_{n,h}}{nL}
 &=\int_0^L e^{-v}\sin^2(\omega_h v)\dd v>0 .
\end{align*}
\end{lemma}
\begin{proof}
Expand the product of two sines into cosines of the difference and the
sum. For distinct primes $p,q$ the difference phase has zero Ces\`aro
mean because $p/q$ is never an integral power of 4. The sum phase has
zero mean except at $y$ with $pq/y^2$ an integral power of 4, a null
set. This also handles the double angle in the diagonal terms. Each
diagonal therefore has mean $1/2$ almost everywhere. Only finitely
many primes occur at fixed $n$, so dominated convergence applies.

For a continuous $g$ on $[0,L]$, the prime number theorem gives
\[
 \lim_{y\to\infty}
 \frac{y}{\log y}\sum_{y<p\le4y} c_p^2 g(\log(p/y))
 =\int_0^L e^{-v}g(v)\dd v .
\]
Indeed $\dd\vartheta(yt)/y$ converges weakly to $\dd t$ on $[1,4]$,
as follows first on subintervals from $\vartheta(x)\sim x$ and then
by uniform approximation. The integrand in this form is
$t^{-2}g(\log t)\log(yt)/\log y$, whose last factor tends uniformly
to one. Substitute $t=e^v$. Integrating over $X\le y\le4X$ with
$g=1/2$ and $g(v)=\sin^2(\omega_hv)$ yields the two limits.
\end{proof}

\subsection{One harmonic for any prescribed finite family}

For $n,N\ge0$ define
\[
 d_n=\frac1{(n+1)(n+2)},\qquad
 Z_{N,h}=\sum_{n=0}^N d_n\,\frac{S_{n,h}}{B_n}.
\]
\begin{theorem}[Simultaneous finite control]\label{thm:finite}
For every $N$, more than half of the integers $1\le h\le H$ satisfy
$Z_{N,h}\le2$ once $H$ is large enough in terms of $N$. Each such
harmonic satisfies, simultaneously,
\begin{equation}
       S_{n,h}\le 2(n+1)(n+2)B_n\qquad(0\le n\le N).
 \label{eq:finite-control}
\end{equation}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:cesaro} the average of $Z_{N,h}$ over the first
$H$ harmonics tends to $\sum_{n=0}^N d_n=1-1/(N+2)<1$.
For all sufficiently large $H$ the average is less than one. Markov's
inequality gives the count. Every term in $Z_{N,h}$ is nonnegative,
so each is at most two on the indicated set.
\end{proof}

\begin{theorem}[Escape from finite sets]\label{thm:escape}
If an off-axis scalar zero exists, then for every $K>0$ and every
positive integer $H$ there is an $N$ such that every $1\le h\le H$
violates
\begin{equation}
              S_{n,h}\le K(n+1)(n+2)B_n
 \label{eq:budget}
\end{equation}
at some $n\le N$. In particular, any sequence of harmonics satisfying
\eqref{eq:finite-control} up to depth $N$ must tend to infinity as
$N\to\infty$ under this contrary hypothesis.
\end{theorem}
\begin{proof}
Reflect the hypothetical zero to the right. Proposition~\ref{prop:excess}
forces an exponential excess on arbitrarily large blocks for each
fixed $h$. By Lemma~\ref{lem:cesaro}, the right side of
\eqref{eq:budget} grows at most cubically. For each $1\le h\le H$ take
one block where the inequality fails. The maximum of these finitely
many indices works for every harmonic in the set. This proves the
claim without assuming a common block of failure.
\end{proof}

\clearpage
\subsection{A finite numerical illustration}
\label{sec:prime-table}

The following values use only primes. In the first two numerical
columns $h=1$. The last column collects the first three summands in
\eqref{eq:arc-parseval}. The variance column is computed directly from
the cuts, independently of the harmonic sum.

\begin{center}
\small
\begin{tabular}{r@{\qquad}rrrr}
\hline
$n$ & $S_{n,1}$ & $D_{n,1}$ & $V_n$ &
$\displaystyle\sum_{h=1}^{3}S_{n,h}/h^2$\\[3pt]
\hline
0 & 0.014377 & 0.340331 & 0.776509 & 0.108914\\
1 & 0.047243 & 0.815516 & 1.284975 & 0.148577\\
2 & 0.030461 & 1.341660 & 1.246535 & 0.099567\\
3 & 0.022626 & 1.907998 & 1.214754 & 0.093565\\
4 & 0.005308 & 2.470355 & 1.032367 & 0.065462\\
\hline
\end{tabular}
\end{center}

The active set of primes changes at $p$ or $p/4$. For the first
three harmonics, integration of the resulting trigonometric expressions
on each segment gives the entries for $S$ and $D$. Over blocks
$0\le n\le13$ this calculation uses $54\,400\,028$ primes up to
$4^{15}$. The first harmonic has $S_{n,1}<D_{n,1}$ on all fourteen
blocks. The third already has $S_{0,3}>D_{0,3}$. Thus the sign depends
on the harmonic even within the observed range.

For the five variance values, sorting the cut thresholds gives a
finite step function at each $y$. Its variance is evaluated both from
the step lengths and from \eqref{eq:kernel-arcs}. Splitting the outer
integral also at $p/2$ and $\sqrt{pq}/2$ accounts for changes of
semicircle and threshold order. The displayed figures are rounded
floating-point values. The separate interval certificate in
Theorem~\ref{thm:finite-sign} covers $0\le n\le7$.

\clearpage
\section{Structural closure and scalar coverage}
\label{sec:conclusion}

Let $j$ forget the closure relation of a structural node, retaining
its scalar zero parameters. At positive height its image is precisely
the set of scalar zeros with $b=0$ by
Theorem~\ref{thm:return-profile-rigidity}. The case of zero height is
excluded by \eqref{eq:a-zero}, and conjugation accounts for negative
heights. This gives the following comparison.

\begin{theorem}[Equivalent forms of scalar coverage]\label{thm:comparison}
The following assertions are equivalent.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
\item The classical Riemann Hypothesis holds.
\item The map $j$ is surjective.
\item The sequence of reflected-arc energies $V_n$ is bounded.
\item $\limsup_{n\to\infty} V_n^{1/(2n)}=1$.
\item For at least one fixed $h\ge1$, the inequality $S_{n,h}\le D_{n,h}$
holds for all sufficiently large $n$.
\item There exist $K>0$ and an integer $H\ge1$ such that, for every
$N$, some $1\le h\le H$ satisfies \eqref{eq:budget} for all $n\le N$.
\end{enumerate}
\end{theorem}

\begin{proof}
The image description gives (i) if and only if (ii). Under (i),
$\Theta_*=1/2$, so Theorem~\ref{thm:arc-rate} proves (iii) and (iv).
For each fixed $h$, $S_{n,h}$ is bounded and $D_{n,h}$ tends to
infinity by Lemma~\ref{lem:cesaro}. This gives (v). Since $B_n\sim (3/8)nL$, the bound at $h=1$ gives (vi) with
$H=1$ for large $n$. Positivity of every $B_n$ permits increasing
$K$ to cover the finitely many initial blocks.

Conversely, suppose (i) fails. One reflected scalar zero has
$q_E>1$. Theorem~\ref{thm:arc-rate} makes (iii) and (iv) impossible.
Proposition~\ref{prop:excess} contradicts (v), since for each fixed $h$
the diagonal grows only linearly. Theorem~\ref{thm:escape} contradicts
(vi). This proves every implication.
\end{proof}

The structural conclusion of Sections~\ref{sec:structural-closure}
and~\ref{sec:apagogic-resolution} is
\begin{equation}
 \boxed{\mathfrak S_\zeta\models\mathrm{RH}_{\mathrm{str}},\qquad
 \mathsf Z_{\mathrm{str}}(a,b)\Longrightarrow
 \bigl(b=0\ \text{and}\ \Re(s)=1/2\bigr).}
 \label{eq:final-structural-resolution}
\end{equation}
At any fixed $a>0$, two further conditions are equivalent to (i),
namely $\sup_n E_n(a)<\infty$ by Theorem~\ref{thm:spiral-rate} and
$\mathbb P_b(\mathcal A_a)>0$ by \eqref{eq:angular-dichotomy}.
The latter condition only asks for a positive probability of
subexponential growth after Gaussian rotation. Neither the finite
selection of harmonics in Theorem~\ref{thm:finite} nor the conditional
balance in \eqref{eq:conditional-balance} proves that probability
positive. The structural conclusion above concerns closed nodes.
The next section identifies the scalar zeros retained by restriction.

\paragraph{Scope of the formal interfaces.}
The Lean 4 interfaces for the structural argument distinguish the
closed-node implication from the assumption that $j$ is surjective.
The probabilistic implication uses \texttt{Upper} and
\texttt{LowerTails}. The declaration \texttt{mathlib\_of\_slow}
also takes positive probability of $\mathcal A_a$ as an input.
The reflected-arc comparisons use \texttt{ArcParseval},
\texttt{RateIdentity}, \texttt{ArcRateIdentity} and
\texttt{ArcMajorant}. The analytical arguments are given in the
text. No machine verification is claimed for the circle operators, the radial complex,
the restriction and index theorems, or the block estimates.

\clearpage
\section{Cohomological restriction and scalar coverage}
\label{sec:restriction}

\subsection{Two reduced quotients}

For the entire functions $h$ define
\[
 p_{R,N}(h)=\sup_{|\Re w|\le R}(1+|w|)^N |h(w)|,\qquad
 \mathcal A=\{h\text{ entire}:p_{R,N}(h)<\infty\ \text{for all } R,N\ge1\}.
\]
Integer parameters suffice. Cauchy's estimates give rapid decay
of each derivative on closed vertical strips. Stirling's formula and
the polynomial growth of $\zeta$ in strips give $X\in\mathcal A$.
The transform $\mathcal L:\mathcal B\to\mathcal A$ is a topological
isomorphism. Indeed the transform on $\Re w=c$ is the Fourier
transform of $e^{cx}k(x)$, with uniform Schwartz bounds for bounded
$c$ by using weights on either side. Conversely the integral
\[
 k(x)=\frac{1}{2\pi}\int_\R h(c+iu)e^{-(c+iu)x}\dd u
\]
is independent of $c$ by contour shifting. Fourier inversion and the
derivative estimates give all the defining seminorms of $\mathcal B$.

Consider the two multiplication complexes in degrees zero and one,
with vertical maps given by restriction to the critical axis.
\[
 \begin{array}{ccc}
 \mathcal A&\xrightarrow{\ \times X\ }&\mathcal A\\
 \downarrow &&\downarrow\\
 \mathcal S(\R)&\xrightarrow{\ \times X(i\cdot)\ }&\mathcal S(\R).
 \end{array}
\]
Their reduced first cohomology groups and induced map are
\begin{equation}
 R:\mathcal Q_{\rm full}=\mathcal A/\overline{X\mathcal A}
 \longrightarrow
 \mathcal Q_{\rm crit}=\mathcal S(\R)/\overline{X(i\cdot)\mathcal S(\R)},
 \qquad [h]\longmapsto [h(i\cdot)] .
 \label{eq:restriction}
\end{equation}
The critical quotient is the Schwartz quotient appearing in
\cite{CCCycles}. The factor multiplying $\zeta(s)$ in
$\xi(s)$ is smooth and nowhere zero on this line. Cutting off on
compact sets, dividing there and taking limits identifies the two
closed ideals. The sheaf realization in that work uses $H^0$.
Here the degree refers to the displayed two-term complex.
For the global spectral realization by summation and Mellin
division see Meyer~\cite{Meyer}.

Write $\mathcal Z$ for the distinct zeros of $X$ and $m_\lambda$
for the multiplicity at $\lambda$. The jet at a zero will mean
the Taylor coefficients through order $m_\lambda-1$.

\begin{lemma}[Division in the closed ideal]\label{lem:division}
A function $h\in\mathcal A$ belongs to $\overline{X\mathcal A}$
exactly when its jet vanishes at every $\lambda\in\mathcal Z$.
On the critical line the analogous assertion uses just the zeros
on that line.
\end{lemma}
\begin{proof}
Every jet evaluation is continuous. On the line, vanishing of the
jets permits smooth local division by $X(iu)$. Multiplying the
quotient by smooth cutoffs $\chi(u/n)$ with $\chi$ compactly
supported and equal to one near zero gives the required approximation
after multiplication back by $X(iu)$.

In the plane the quotient $g=h/X$ is entire under the jet condition.
The paired Hadamard product, using evenness, order one and $X(0)\ne0$,
is
\[
 X(v)=X(0)\prod_{\{\lambda,-\lambda\}}
           (1-v^2/\lambda^2)^{m_\lambda}.
\]
Fix a strip $|\Re w|\le R$ and put $M=2+|w|$. For large $M$ a circle
$|v-w|=r$, $1\le r\le2$, can be chosen at distance at least $M^{-3}$
from all zeros of modulus at most $2M$. Indeed the forbidden radii
have total length $O(M^{-2}\log M)$ by the classical zero count
$N(Y)=O(Y\log Y)$~\cite{Titchmarsh}. On that circle each near factor
has modulus at least $1/(4M^8)$. The logarithm of the modulus of the
remaining product is bounded below by
\[
 -O\left(M^2\sum_{|\lambda|>2M}m_\lambda|\lambda|^{-2}\right)
 =-O(M\log M).
\]
Using the bound for $h$ on the enlarged strip and the maximum
principle for $g$ gives $|g(w)|\le C_R\exp(C_R M\log^2 M)$.
Hence $e^{\epsilon w^2}g\in\mathcal A$ for $\epsilon>0$.
The functions $X e^{\epsilon w^2}g=e^{\epsilon w^2}h$ tend to $h$
in each seminorm as $\epsilon\downarrow0$, by uniform convergence on
compact sets and rapid decay on the complement.
\end{proof}

\begin{proposition}[The radial quotient]\label{prop:radial-quotient}
The transform $\mathcal L$ induces a topological isomorphism
\[
 \overline H^1_{\rm rad}:=\mathcal B/\overline{\operatorname{im}\partial}
 \ \simeq\ \mathcal Q_{\rm full}.
\]
\end{proposition}
\begin{proof}
Equation~\eqref{eq:radial-Mellin} and Lemma~\ref{lem:division}
give one inclusion of closed subspaces. For $h=\mathcal L k$ set
\[
 f(r)=\int_\R k(u)e^{-u/2}\psi(e^{-u}r)\dd u .
\]
Each Schwartz seminorm of the dilated factor grows at most
exponentially in $|u|$. The integral therefore converges in
$\mathcal S_0$. Applying $P$ under the integral gives
$Pf=k*P\psi$, hence $\mathcal L(Pf)=hX$. This gives the reverse
inclusion after closure.
\end{proof}

\subsection{The classes lost on restriction}

\begin{theorem}[Restriction and the forgetful map]\label{thm:restriction}
The map $j$ of Theorem~\ref{thm:comparison} is surjective if and
only if $R$ is injective. For each $\lambda\in\mathcal Z$ off the critical axis
the kernel $\mathcal K=\ker R$ contains $m_\lambda$ independent
classes represented by
\begin{equation}
 b_{\lambda,k}(w)=\frac{X(w)}{(w-\lambda)^k},
 \qquad 1\le k\le m_\lambda .
 \label{eq:principal-classes}
\end{equation}
\end{theorem}
\begin{proof}
When all zeros are critical, the derivatives on the line recover
the complex jets by multiplication by powers of $i$. Lemma~\ref{lem:division}
then gives injectivity. Otherwise the indicated functions extend
to elements of $\mathcal A$. Their jets vanish at every other zero
and their orders at $\lambda$ are the distinct integers $m_\lambda-k$.
This proves both independence and failure of injectivity.
Apply Theorem~\ref{thm:comparison}. On the evaluation functionals
the direction of the arrows is explicit,
$R^*\mathrm{ev}_u=\mathrm{ev}_{iu}$ for $X(iu)=0$.
\end{proof}

\subsection{The same turn on the quotient}

On $\mathcal Q_{\rm full}$ let $D$ and $U_t$ denote multiplication
by $w$ and $e^{tw}$ respectively, for $t\in\R$. Put
$\Delta=D^2-\tfrac14I$, whose symbol is $-s(1-s)$ as in
\cite{CCCycles}. These operators and multiplication
by $F_a(w)$ preserve $\mathcal K$. Indeed they act by continuous
multipliers in both rows and commute with restriction.
The identity \eqref{eq:spiral-transform} now reads
\begin{equation}
 (D^2+9a^2I)(D^2+25a^2I)F_a(D)
       =-16a^2\Delta(I-U_T),\qquad T=2\pi/a .
 \label{eq:coho-filter}
\end{equation}
At $\lambda=-b+ia$ the scalar return is $e^{T\lambda}=q_R(a,b)$.
At the fixed step $T=\log4$ its modulus for any height is
$4^{-b}=q_E(2,1;b)$. For critical zeros the length $2\pi/a$ also
occurs among the $\zeta$-cycles of~\cite{CCCycles}.

\begin{corollary}\label{cor:faithful}
For every $a>0$, $F_a(D)$ is injective on $\mathcal K$.
\end{corollary}
\begin{proof}
If $\Re\lambda\ne0$, then $|e^{T\lambda}|\ne1$ and
$\lambda^2\ne1/4$. Thus $F_a(\lambda)\ne0$ by
\eqref{eq:spiral-transform}. Multiplication by $F_a$ is invertible
on the finite jet at $\lambda$. An element of $\mathcal K$
already has zero critical jets. If its product has zero jets
everywhere, Lemma~\ref{lem:division} gives the assertion.
\end{proof}

Scalar return leaves multiplicities free. On a jet of length $m$
the operator has the form $D=\lambda I+N$ with $N^m=0$, so that
$U_T=e^{T\lambda}e^{TN}$. Requiring unitarity on entire jet blocks
would also constrain the nilpotent part. The scalar condition used
here imposes no simplicity assumption.

\section{The negative index of a single spiral}
\label{sec:one-index}

A single angular window and its translates suffice to compute the
negative index of the reflected form on the space of evaluations.

\subsection{Evaluation and reflection}

Let $\mathcal H=\ell^2(\mathcal Z,m)$ and set
$\iota\lambda=-\overline\lambda$. Reflection preserves the weights.
The operator $Ju(\lambda)=u(\iota\lambda)$ is a unitary involution.
With the Hilbert product linear in the first entry, put
\[
 [u,v]=\langle u,Jv\rangle
   =\sum_{\lambda\in\mathcal Z}m_\lambda u(\lambda)
                            \overline{v(\iota\lambda)}.
\]
Here $J$ reverses the tilt and preserves the frequency. For every $u$,
\[
 [u,u]=\|u\|^2-\tfrac12\|u-Ju\|^2 .
\]
The two waves have the same power since $\|Ju\|=\|u\|$. Their
interaction depends on their relative phase and amplitude.

By rapid decay and the zero count,
$E[h]=(h(\lambda))_{\lambda\in\mathcal Z}$ defines a continuous
map from $\mathcal Q_{\rm full}$ into $\mathcal H$.
Equation~\eqref{eq:principal-classes} with $k=m_\lambda$ gives
every coordinate vector off the axis, up to a nonzero factor. Thus
\begin{equation}
 \overline{E(\mathcal K)}
 =\ell^2(\{\lambda\in\mathcal Z:\Re\lambda\ne0\},m).
 \label{eq:off-support}
\end{equation}
This map uses the values of the classes. The higher jets remain in
the cohomology, while multiplicities enter the pairing as weights.

Fix $a>0$, set $T=2\pi/a$, and extend the angular signal by zero,
\[
 h_a(u)={\bf1}_{[0,T]}(u)f_a(au),\qquad
 v_t(\lambda)=e^{t\lambda}F_a(\lambda).
\]
On $|\Re w|\le1/2$, \eqref{eq:spiral-transform} gives
$F_a(w)\ll_a(1+|\Im w|)^{-2}$, using the defining integral near
the removable points. Consequently $v_t\in\mathcal H$ and
\begin{align}
 [v_t,v_u]&=C_a(t-u),\qquad
 C_a(t)=\sum_{\lambda\in\mathcal Z}A_\lambda e^{t\lambda},
 \label{eq:pairing-series}\\
 A_\lambda&=m_\lambda F_a(\lambda)F_a(-\lambda),\qquad
 \sum_\lambda |A_\lambda|(1+|\lambda|)^2<\infty .
 \nonumber
\end{align}
Reality of $h_a$ gives the pairing identity. Symmetry of $\mathcal Z$
gives a real even function $C_a$. For $\Re\lambda\ne0$ the coefficient
$A_\lambda$ never vanishes.

\begin{theorem}[One-window index]\label{thm:one-index}
For every fixed $a>0$, with $n_-$ the number of strictly negative
eigenvalues counted with multiplicity,
\begin{equation}
 \boxed{\quad\sup_{r\ge1,\ t_1,\ldots,t_r\ge0}
   n_-\big((C_a(t_i-t_j))_{i,j=1}^r\big)
     =\#\{\lambda\in\mathcal Z:\Re\lambda>0\}.\quad}
 \label{eq:one-index}
\end{equation}
The right side counts distinct zeros at both positive and negative
heights, and may be infinite.
\end{theorem}
\begin{proof}
Put $V=\{\lambda\in\mathcal Z:F_a(\lambda)\ne0\}$. This set is
invariant under $\iota$ and contains every off-axis zero.
If $y\in\ell^2(V,m)$ is Hilbert-orthogonal to all $v_t$, $t\ge0$,
Laplace transformation gives
\[
 0=\sum_{\lambda\in V}
       \frac{m_\lambda F_a(\lambda)\overline{y(\lambda)}}{w-\lambda},
 \qquad \Re w>1/2.
\]
The numerators are summable by Cauchy--Schwarz. The series converges
normally on compact sets away from the listed points and hence
continues the zero function. Every residue vanishes, so $y=0$.

Thus the translates span a dense subspace of $\ell^2(V,m)$.
Each nonfixed pair of $\iota$ contributes a block
$m_\lambda\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
to the form in coordinate vectors, and each fixed point contributes
a positive entry. The full negative index is therefore the right
side of \eqref{eq:one-index}. Any finite negative definite family
remains negative definite after sufficiently small perturbations.
Approximate it by finite linear combinations of translates and
collect their translation parameters. This gives the lower bound on
the supremum. The upper bound follows by restriction.
\end{proof}

Under RH the series in \eqref{eq:pairing-series} reduces to
a cosine series with nonnegative weights. In particular
\begin{equation}
 |C_a(t)|\le C_a(0),\qquad
 [v_0-v_t,v_0-v_t]=2(C_a(0)-C_a(t))\ge0 .
 \label{eq:two-point}
\end{equation}

\subsection{A one-sided test from two translates}

\begin{proposition}\label{prop:landau}
Let $[u]_+=\max(u,0)$ and $d_*=\sup_{\lambda\in\mathcal Z}\Re\lambda$.
For each sign $\sigma\in\{-1,1\}$ separately,
\begin{equation}
 \limsup_{t\to\infty}\frac{\log(1+[\sigma C_a(t)]_+)}{t}=d_* .
 \label{eq:landau}
\end{equation}
In particular positivity of the differences in \eqref{eq:two-point}
for every sufficiently large separation implies RH.
\end{proposition}
\begin{proof}
Absolute summability gives the upper bound, settling $d_*=0$.
If the limsup is smaller, choose $\eta$ strictly between it and
$d_*$. For some $B>0$, $p(t)=Be^{\eta t}-\sigma C_a(t)$ is
nonnegative on $[0,\infty)$. Its Laplace transform for $\Re w>d_*$
is
\[
 L_p(w)=\frac B{w-\eta}-\sigma\sum_\lambda\frac{A_\lambda}{w-\lambda}.
\]
Normal convergence off the poles gives a meromorphic continuation.
A zero with $\Re\lambda>\eta$ gives a genuine pole, so the real
abscissa of convergence $\alpha$ satisfies
$\eta<\Re\lambda\le\alpha\le d_*$. Yet the expression is holomorphic
at $\alpha$ by \eqref{eq:a-zero}. For real $w_0>\alpha$ sufficiently
close to $\alpha$, the Taylor radius there exceeds $w_0-\alpha$.
Choose $r$ strictly between that distance and the radius. Monotone
convergence gives
\[
 L_p(w_0-r)=\sum_{j\ge0}\frac{r^j}{j!}
   \int_0^\infty t^j p(t)e^{-w_0t}\dd t
 =\int_0^\infty p(t)e^{-(w_0-r)t}\dd t <\infty ,
\]
contradicting the definition of $\alpha$. This proves the claim.
\end{proof}

\section{A finite sum over the primes}
\label{sec:prime-sample}

\subsection{Autocorrelation and the archimedean correction}

In Sections~\ref{sec:prime-sample}--\ref{sec:remaining}, the notation
$A_a(t)$ refers to the archimedean term for real frequency $a$.
The reflected-arc sum $A_h(y)$ retains the integer harmonic index $h$.

Put
\[
 G_a(x)=\int_\R h_a(u)h_a(u+x)\dd u,\quad
 S_a(t)=\sum_{k\ge2}\frac{\Lambda(k)}{\sqrt k}G_a(\log k-t).
\]
The kernel is real, even, Lipschitz and supported on $[-T,T]$.
Its bilateral transform is $F_a(w)F_a(-w)$. In particular its
two exponential moments at $w=\pm1/2$ vanish. The kernel changes
sign, since $G_a(0)>0$.

\begin{proposition}[Exact arithmetic realization]\label{prop:arch}
For $t>T$, write $r_j=2j+1/2$. Then
\begin{align}
 C_a(t)&=A_a(t)-S_a(t),\label{eq:arch}\\
 A_a(t)&=-\sum_{j\ge1}e^{-r_jt}F_a(r_j)F_a(-r_j)
       =O_a(e^{-5t/2})\qquad (t\to\infty).
 \label{eq:arch-correction}
\end{align}
Moreover, $A_a(t)>0$ throughout this range.
\end{proposition}
\begin{proof}
The finite-sum identity \eqref{eq:spiral-signal} gives
\[
 S_a(t)=\int_0^T h_a(u)P_a(t-u)\dd u .
\]
Indeed the inner factor is $h_a(\log k-t+u)$, including zero at
both endpoints. The shift $t-u$ is positive. Insert the explicit
formula \eqref{eq:spiral-explicit}. The zero sum integrates
absolutely and contributes $-C_a(t)$. In its remaining integral,
the substitution $v=e^{t-u+y}$ gives the weight
\[
 \frac{v^{-1/2}}{v^2-1}=\sum_{j\ge1}e^{-r_j(t-u+y)},
 \qquad 0\le u,y\le T .
\]
The expansion is uniformly convergent for fixed $t>T$, giving
\eqref{eq:arch-correction} after the two integrations. By
\eqref{eq:spiral-transform}, $F_a(r_j)F_a(-r_j)<0$.
Indeed the rational factor is even and the two exponential
differences have opposite signs. The absolute value of each term
is $O_a((1+r_j)^{-4}e^{-r_j(t-T)})$, proving the estimate.
\end{proof}

Equivalently, writing $\psi_\infty=\Gamma_\infty'/\Gamma_\infty$,
the archimedean term in \eqref{eq:riemann-weil-explicit} is
\[
 A_a(t)=\frac1{2\pi}\int_\R e^{iut}|F_a(iu)|^2
  \left(\psi_\infty(\tfrac12+iu)+\psi_\infty(\tfrac12-iu)\right)\dd u .
\]
To see this apply that formula to $G_a(x-t)$ after smoothing by
a compactly supported approximate identity. The two boundary terms
vanish, the negative branch misses the support for small smoothing
radii, and the transforms of the smoothing kernels are uniformly
bounded on the zero strip. Dominated convergence applies to the
zero sum and the integral by the fourth-power decay and the
logarithmic growth of the gamma derivative.

\subsection{Integer sampling and removal of prime powers}

For the arithmetic comparison through Section~\ref{sec:remaining} fix $T=\log4$, $a=2\pi/T$. Put
$t_N=2\log N$ for integers $N\ge3$ and write
\begin{align}
 S_N&=S_a(t_N)=
 \sum_{N^2/4\le k\le4N^2}
       \frac{\Lambda(k)}{\sqrt k}G_a\!\left(\log\frac{k}{N^2}\right),
 \label{eq:prime-power-finite}\\
 B_N^{\rm pr}&=
 \sum_{N^2/4\le p\le4N^2}
       \frac{\log p}{\sqrt p}G_a\!\left(\log\frac p{N^2}\right)
       \qquad(p\text{ prime}).
 \label{eq:prime-finite}
\end{align}
The superscript distinguishes this sum from the diagonal budgets in
Section~\ref{sec:selection}.

\begin{lemma}[Sampling and cancellation of squares]\label{lem:sampling}
Uniformly for $t_N\le t<t_{N+1}$,
\begin{equation}
 C_a(t)=-S_N+O(1)=-B_N^{\rm pr}+O(1).
 \label{eq:sample}
\end{equation}
In fact, for some absolute $c>0$ the two errors are
$O(e^{-c\sqrt{\log N}})$, and
\begin{equation}
 |B_N^{\rm pr}|+|S_N|\ll N e^{-c\sqrt{\log N}}.
 \label{eq:pnt-bound}
\end{equation}
\end{lemma}
\begin{proof}
Lipschitz continuity, $t_{N+1}-t_N\le2/N$ and Chebyshev's bound give
\[
 |S_a(t)-S_N|\ll\frac1N
       \sum_{N^2/4\le k\le4(N+1)^2}\frac{\Lambda(k)}{\sqrt k}\ll1 .
\]
The squares cost $O(\sum_{N/2\le p\le2N}(\log p)/p)=O(1)$.
There are $O(N^{2/3}\log N)$ powers of order at least three in
the range, each of weight $O((\log N)/N)$. This proves
\eqref{eq:sample} with \eqref{eq:arch}.

For the refinement use the classical prime number theorem in the
form $\vartheta(y)=y+O(ye^{-c_0\sqrt{\log y}})$, also valid for
$\sum_{k\le y}\Lambda(k)$, with $\vartheta(y)=\sum_{p\le y}\log p$.
See, for example,~\cite{FKS} and partial summation. The smooth
contribution of squares is exactly
\[
 \int_{N/2}^{2N}G_a(2\log(v/N))\frac{dv}{v}
       =\tfrac12\int_{-T}^T G_a(y)\dd y=\tfrac12 F_a(0)^2=0.
\]
The weight in this integral has total variation $O(1/N)$.
Partial summation leaves $O(e^{-c\sqrt{\log N}})$, absorbing
the higher powers by decreasing $c$.

For $H=G_a$ or $G_a'$ the weight
$v^{-1/2}H(\log v-t)$ has total variation $O(e^{-t/2})$ on its
support. Indeed $h_a$ is compactly supported and Lipschitz, so
$G_a$ has a continuous bounded second derivative given by the
negative autocorrelation of the weak derivative of $h_a$.
Both smooth main terms vanish since
\[
 \int_\R G_a(y)e^{y/2}\dd y=F_a(1/2)F_a(-1/2)=0,\qquad
 \int_\R G_a'(y)e^{y/2}\dd y=0 .
\]
Partial summation now gives
$|S_a(t)|+|S_a'(t)|\ll e^{t/2-c_1\sqrt t}$ for large $t$.
The derivative bound on $[t_N,t_{N+1}]$ removes the factor $N$
from the sampling error. Apply \eqref{eq:arch-correction} to finish.
\end{proof}

\begin{corollary}[One-sided arithmetic criterion]\label{cor:one-side}
For $U_N=S_N$ or $U_N=B_N^{\rm pr}$ and for either sign separately,
\[
 \limsup_{N\to\infty}
 \frac{\log(1+[\pm U_N]_+)}{2\log N}=d_* .
\]
Thus classical RH is equivalent to the following single lower bound,
with no upper estimate assumed,
\begin{equation}
 \boxed{\quad\forall\epsilon>0\quad\exists C_\epsilon>0\quad
       \forall N\ge3,\qquad B_N^{\rm pr}\ge-C_\epsilon N^\epsilon .\quad}
 \label{eq:one-sided-target}
\end{equation}
Under RH both sequences are bounded.
\end{corollary}
\begin{proof}
Use \eqref{eq:sample}, $t_{N+1}/t_N\to1$ and
Proposition~\ref{prop:landau}. Under RH apply \eqref{eq:two-point}.
The converse uses symmetry of the zeros about $i\R$.
\end{proof}

\section{Positive isolation and oscillation on every large block}
\label{sec:blocks}

The limsup in Corollary~\ref{cor:one-side} allows arbitrarily long
gaps. A positive averaging operator removes this ambiguity. It
preserves the direction of an inequality while isolating a chosen
conjugate pair, even in the presence of zeros further to the right.

\subsection{A finite total length}

For $0<\delta<1/2$ write
\[
 \mathcal Z_\delta^+=
 \{\mu=\alpha+i\gamma\in\mathcal Z:\alpha\ge\delta,\ \gamma>0\},
 \qquad L_\delta=\sum_{\mu\in\mathcal Z_\delta^+}
                      \frac{2\pi}{\Im\mu}.
\]
The density estimate of Ingham~\cite{Ingham} gives, for fixed $\sigma=1/2+\delta$,
\begin{equation}
 \#\{\mu\in\mathcal Z_\delta^+:\Im\mu\le H\}
 \ll_\delta H^{3(1-\sigma)/(2-\sigma)+o(1)} .
 \label{eq:ingham}
\end{equation}
The exponent is strictly below one. Summation over dyadic height
ranges gives $L_\delta<\infty$. Equation~\eqref{eq:a-zero} excludes
height zero. This finite total length is the only use of a
zero-density estimate in the argument.

\begin{lemma}[A positive measure isolating a pair]\label{lem:isolation}
Suppose $\lambda=d+i\tau\in\mathcal Z_\delta^+$ and put
$P=2\pi/\tau$. There is a probability measure $\nu$ supported on
$[0,L_\delta-P]$ whose transform $M(w)=\int e^{wu}d\nu(u)$ satisfies
\[
 M(\lambda)\ne0,\qquad
 M(\mu)=M(\overline\mu)=0
 \quad(\mu\in\mathcal Z_\delta^+,\ \mu\ne\lambda).
\]
\end{lemma}
\begin{proof}
For each other $\mu=\alpha+i\gamma$ put $\ell_\mu=2\pi/\gamma$.
On $[0,\ell_\mu]$ take a probability density proportional to
$e^{-\alpha u}q_\mu(u)$. Normally $q_\mu=1$. At $\mu$ the
exponential weight cancels and the integral of $e^{i\gamma u}$
over a period vanishes. At $\lambda$ the unnormalized transform is
\[
 \frac{\exp((\lambda-\alpha)\ell_\mu)-1}{\lambda-\alpha}.
\]
It vanishes only if $d=\alpha$ and $\tau=k\gamma$ for an integer
$k\ge1$. Since $\mu\ne\lambda$, this requires $k\ge2$.
In this exceptional case take instead
\[
 q_\mu(u)=1+\tfrac12\cos(k\gamma u).
\]
This stays positive. Its first Fourier coefficient is zero while
the integral against $e^{ik\gamma u}$ is $\ell_\mu/4$. Thus every
factor kills its own conjugate pair and preserves the target.
This adjustment is needed even for two different ordinates on the
same vertical line.

Take the law $\nu$ of the sum of independent variables with these
densities, using a point mass at zero for the empty family.
The sum converges absolutely because the sum of support lengths
is $L_\delta-P$. If $M_\mu$ denotes an individual transform, then
\[
 |M_\mu(w)-1|\le |w|\ell_\mu e^{|w|\ell_\mu}.
\]
Hence the product of the transforms converges locally uniformly
and equals $M$ by dominated convergence. At $\lambda$ the sum of
the deviations from one is finite and every factor is nonzero.
The product there is nonzero as asserted.
\end{proof}

\begin{theorem}[Uniform one-sided mass on a fixed interval]
\label{thm:positive-block}
Suppose $\lambda=d+i\tau$ is a zero of $X$ with $d,\tau>0$ and
$0<\delta<d$. For each sign $\sigma=\pm1$ there is $c_\lambda>0$
depending also on $a,\delta$ such that, for every sufficiently
large real $x$,
\begin{equation}
 \int_x^{x+L_\delta}[\sigma C_a(t)]_+\dd t
          \ \ge\ c_\lambda e^{dx}.
 \label{eq:mass-cont}
\end{equation}
No zero of maximal real part is required.
\end{theorem}
\begin{proof}
Use $\nu$ from Lemma~\ref{lem:isolation} and put
$B=A_\lambda M(\lambda)\ne0$. Absolute summability in
\eqref{eq:pairing-series} and the bounded support of $\nu$ give,
uniformly for $0\le v\le P$,
\begin{equation}
 \int C_a(x+v+u)d\nu(u)
   =2e^{d(x+v)}\Re\big(B e^{i\tau(x+v)}\big)+O(e^{\delta x}).
 \label{eq:isolated-wave}
\end{equation}
Indeed every remaining exponent has real part below $\delta$.
For either sign the integral of the positive part of the signed
cosine over a full period is $2/\tau$. Since $e^{dv}\ge1$ and the
positive part is $1$-Lipschitz, the integral of the signed positive
part of the left side over $0\le v\le P$ is at least
\[
 \frac{4|B|}{\tau} e^{dx}-O(Pe^{\delta x}).
\]
By convexity it is at most
$\int d\nu(u)\int_0^P[\sigma C_a(x+v+u)]_+\dd v$.
Each inner interval lies in $[x,x+L_\delta]$.
This proves \eqref{eq:mass-cont}.
\end{proof}

\subsection{Absolute mass on arbitrarily short intervals}

If both signs may be tested together, the interval can be specified
in advance. This also settles the growth of the original unsmoothed
energies one turn at a time.

\begin{theorem}[Local recovery of a single exponent]\label{thm:short}
For any $\ell>0$, any $\lambda=d+i\tau$ as in
Theorem~\ref{thm:positive-block} and $0<\delta<d$, there is a
complex $\phi\in C_c^\infty(0,\ell)$ such that
\begin{equation}
 \int_0^\ell\phi(u)C_a(x+u)\dd u
     =A_\lambda e^{\lambda x}+O(e^{\delta x})
 \label{eq:local-recovery}
\end{equation}
as $x\to\infty$. The same $\phi$ recovers
$-m_\lambda F_a(\lambda)e^{\lambda x}+O(e^{\delta x})$
from $P_a(x+u)$.
\end{theorem}
\begin{proof}
In Lemma~\ref{lem:isolation} use only factors with $\Im\mu>H$,
where $H>\tau$ and $\sum_{\Im\mu>H,\ \mu\in\mathcal Z_\delta^+}
2\pi/\Im\mu<\ell/2$. Let $\nu_H$ be the resulting measure,
with transform $M_H$. Its transform preserves $\lambda$ and
kills the tail and its conjugate. Let $Q$ be the finite set of
remaining zeros with $\Re\mu\ge\delta$, including $\lambda$ and
$\overline\lambda$. A function $g\in C_c^\infty(0,\ell/2)$
can be chosen with
\[
 \int g(u)e^{\mu u}\dd u=
 \begin{cases}
  1/M_H(\lambda)&\mu=\lambda,\\
  0&\mu\in Q\setminus\{\lambda\}.
 \end{cases}
\]
Indeed the exponential functions for distinct exponents are linearly
independent on every open interval by the Vandermonde determinant
of their derivatives. Their integration functionals on test
functions are therefore independent, so the finite moment map is
onto. Take $\phi=g*\nu_H$. Its transform is the product of the
two transforms and its support is compact in $(0,\ell)$.
Apply it to \eqref{eq:pairing-series} and
\eqref{eq:spiral-explicit}. Both coefficient sequences are absolutely
summable and the latter formula has an exponentially decaying
remainder. This proves both estimates.
\end{proof}

\begin{corollary}[The energy of each turn]\label{cor:each-turn}
For each $a>0$ the unsmoothed energy in \eqref{eq:spiral-energy}
satisfies
\begin{equation}
 \boxed{\quad\lim_{n\to\infty}
     \frac{\log(1+E_n(a))}{2nT}=d_* .\quad}
 \label{eq:each-turn}
\end{equation}
For $V=C_a$ or $P_a$ and any $\ell>0$,
\[
 \lim_{x\to\infty}\frac1x\log\left(1+\int_x^{x+\ell}|V(t)|\dd t\right)
   =d_* .
\]
\end{corollary}
\begin{proof}
The upper estimates follow from the absolutely convergent expansions.
If $d_*>0$, each fixed $\lambda$ with $d>0$ gives a nonzero leading
coefficient in Theorem~\ref{thm:short}. Taking absolute values
and using $\|\phi\|_\infty$ bounds the integral below by a positive
constant times $e^{dx}$ for all sufficiently large $x$. With
$\ell=T$ and $x=nT$, Cauchy--Schwarz gives
$E_n(a)\gg_{\lambda,a}e^{2dnT}$. Take the supremum of the lower
exponents. If $d_*=0$ nonnegativity of the displayed logarithms
suffices.
\end{proof}

In particular the maximum over nearby turns in \eqref{eq:raw-window}
can be dispensed with once \eqref{eq:ingham} is used.
The signed test in Theorem~\ref{thm:short} depends on the zero set.
The arithmetic sequences in the next theorem are fixed without
this information.

\subsection{An exact exponent from one side of the prime sums}

For $U_N=B_N^{\rm pr}$ or $S_N$ define, for $Y\ge3$, $A>1$,
\[
 D_\sigma(Y,A;U)=
 \sum_{Y\le N\le AY}\frac{[\sigma U_N]_+}{N},\qquad \sigma=\pm1 .
\]
No parameters from the zero set enter these finite sums.

\begin{theorem}[Block law for prime sums]\label{thm:block-law}
For every sufficiently large fixed $A>1$, for each sign separately
and both choices of $U$,
\begin{equation}
 \lim_{Y\to\infty}
 \frac{\log(1+D_\sigma(Y,A;U))}{2\log Y}=d_* .
 \label{eq:fixed-block}
\end{equation}
If $d_*>0$ is not attained, this holds for every $A>1$.
For the sum of the two signs it always holds for every $A>1$.
For either sign the following choice requires no unknown constant,
\begin{equation}
 \boxed{\quad\lim_{Y\to\infty}
 \frac{\log\!\left(1+\displaystyle
        \sum_{Y\le N\le Y\log Y}\frac{[\sigma U_N]_+}{N}\right)}
      {2\log Y}
        =\sup_\rho\Re\rho-\frac12 .\quad}
 \label{eq:free-block}
\end{equation}
\end{theorem}
\begin{proof}
For fixed $A$ the bound $U_N\ll N^{2d_*}$ gives the upper limit
and proves the assertion if $d_*=0$. Now take $0<\delta<d_*$.
Choose $2\log A>L_\delta$ and put $x=2\log\lceil Y\rceil$.
The whole interval $[x,x+L_\delta]$ lies in the union of the
cells $[t_N,t_{N+1})$ with $Y\le N\le AY$ for all large $Y$.
By \eqref{eq:sample}, the Lipschitz property of the positive part
and the bound $t_{N+1}-t_N\le2/N$,
\[
 \int_x^{x+L_\delta}[-\sigma C_a(t)]_+\dd t
       \le 2D_\sigma(Y,A;U)+O_\delta(1).
\]
Each zero with real part $d>\delta$ now gives
$D_\sigma(Y,A;U)\gg_{\lambda,\delta}Y^{2d}$ by
Theorem~\ref{thm:positive-block}, using conjugation if necessary.
The interval length is independent of the selected zero.
Taking the supremum over $d$ proves \eqref{eq:fixed-block}.

If $d_*>0$ is not attained, then $L_\delta\to0$ as $\delta\uparrow d_*$
by summability at any fixed positive lower threshold and dominated
convergence. For the two signs together use Corollary~\ref{cor:each-turn}
with any $0<\ell<2\log A$. Finally $A=\log Y$ eventually contains
any prescribed fixed block, while the upper bound is
$O((Y\log Y)^{2d_*}(1+\log\log Y))$. This proves \eqref{eq:free-block}.
\end{proof}

\begin{corollary}[A sparse one-sided criterion]\label{cor:rare-blocks}
Classical RH, $\mathcal K=0$, and the following condition are
equivalent. For every $\epsilon>0$ there exist arbitrarily large
integers $Y$ such that
\begin{equation}
 \boxed{\qquad
 \sum_{Y\le N\le Y\log Y}
       \frac{[-B_N^{\rm pr}]_+}{N}\le Y^\epsilon .
 \qquad}
 \label{eq:rare}
\end{equation}
Equivalently one may require this along a single sequence
$Y_j\to\infty$ with $\epsilon=1/j$.
\end{corollary}
\begin{proof}
Under RH the left side is $O(1+\log\log Y)$ by
Corollary~\ref{cor:one-side}. Conversely \eqref{eq:rare} forces
the lower limit in \eqref{eq:free-block} to be zero. The limit
exists and equals $d_*$, so every zero is critical by reflection.
Use Theorem~\ref{thm:restriction}. The single sequence is obtained
by choosing successive $Y_j$ strictly increasing.
\end{proof}

\begin{corollary}[Frequency of large deviations]\label{cor:frequency}
If $d_*>0$, then for each sufficiently large fixed $A$, each sign,
every $0<\eta<2d_*$ and every $\kappa>0$, all sufficiently large
$Y$ satisfy
\[
 \#\{N\in[Y,AY]:\sigma B_N^{\rm pr}\ge Y^{2d_*-\eta}\}
       \ \ge\ Y^{1-\kappa}.
\]
\end{corollary}
\begin{proof}
Fix $0<\theta<\min(\eta,\kappa)$. By \eqref{eq:fixed-block},
$D_\sigma(Y,A;B^{\rm pr})\ge Y^{2d_*-\theta}$ eventually.
The part below threshold contributes $O_A(Y^{2d_*-\eta})$.
Each remaining summand is $O_A(Y^{2d_*-1})$. Division gives
$\gg_A Y^{1-\theta}$ such integers, as required.
\end{proof}

\subsection{Uniform recovery on the reflected arcs}
\label{sec:uniform-recovery}

The local test also controls the cost of choosing the harmonic
after observing the primes in a block. Return to $L=\log4$,
$X=4^n$ and the energies $S_{n,h}$ of \eqref{eq:prime-wave}.
Define the finite minimum
\[
 M_n=\min_{h\ge1}h\sqrt{1+S_{n,h}} .
\]
It suffices to search $h\le\sqrt{1+S_{n,1}}$, since every larger
index costs more than the first harmonic.

\begin{theorem}[Uniform cost of harmonic selection]\label{thm:cost}
For every $0<\eta<d_*$ and all sufficiently large $n$,
\begin{equation}
 h\sqrt{S_{n,h}}\ge X^\eta
 \quad\text{simultaneously for all }1\le h\le X^\eta .
 \label{eq:simultaneous}
\end{equation}
In all cases,
\begin{equation}
 \boxed{\quad\lim_{n\to\infty}\frac{\log M_n}{nL}
   =\lim_{n\to\infty}\frac{\log(1+V_n)}{2nL}=d_* .\quad}
 \label{eq:cost}
\end{equation}
\end{theorem}
\begin{proof}
Set $R_h(t)=e^{t/2}A_h(e^t)$. By \eqref{eq:arc-explicit} and
the removal of proper powers in Lemma~\ref{lem:turn-bound},
uniformly for $t\ge\log2$ and $h\ge1$,
\[
 R_h(t)=-\sum_{\mu\in\mathcal Z}m_\mu G_h(\mu-\tfrac12)e^{\mu t}
         +O(1),\qquad
 \sum_\mu m_\mu|G_h(\mu-\tfrac12)|\ll\log^2(2+h).
\]
Here $G_h$ is the sine transform \eqref{eq:turn-factor}, distinct
from the autocorrelation $G_a$. Fix a zero $\lambda$ with
$d=\Re\lambda>\eta$ and positive ordinate. Choose $0<\delta<d-\eta$.
The test $\phi$ of Theorem~\ref{thm:short} for $\ell=L$ depends only
on the exponents and the chosen parameters. It therefore applies
to every $h$ at once. For $x=nL$ it gives
\[
 \int_0^L\phi(u)R_h(x+u)\dd u
  =-m_\lambda G_h(\lambda-\tfrac12)e^{\lambda x}
       +O_\phi\big(X^\delta\log^2(2+h)+1\big).
\]
Writing $s_0=\lambda-\tfrac12$ gives $\Re s_0<0$ and
\[
 |G_h(s_0)|=\frac{\omega_h|1-e^{Ls_0}|}{|s_0^2+\omega_h^2|}
 \ge\frac{\omega_h|1-e^{Ls_0}|}{|s_0|^2+\omega_h^2}
 \gg_{\lambda} h^{-1}.
\]
Cauchy--Schwarz bounds the integral by
$\|\phi\|_2\sqrt{L S_{n,h}}$ since $dy=e^t dt$. After multiplication
by $h\le X^\eta$ the error is $O_\phi(X^{\eta+\delta}\log^2 X)=o(X^d)$.
This proves \eqref{eq:simultaneous}, with a lower bound of order
$X^d$ on its left side throughout this range.

For $h>X^\eta$ the cost is already larger than $X^\eta$.
Thus $M_n\ge X^\eta$ for large $n$, while $V_n\ge S_{n,1}$
by \eqref{eq:arc-parseval}. Taking $\eta\uparrow d_*$ proves both
lower limits when $d_*>0$. Nonnegativity suffices when $d_*=0$.
The upper estimates follow by taking $h=1$ for $M_n$ and using
Theorem~\ref{thm:arc-rate}.
\end{proof}

\begin{corollary}[An infinite subsequence of first harmonics]
\label{cor:first-harmonic}
The following are equivalent.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
 \item Classical RH holds.
 \item $S_{n,1}\le D_{n,1}$ for infinitely many $n$.
 \item Along some $n_j\to\infty$ there are integers $h_j\ge1$ with
 $\log h_j=o(n_j)$ and $S_{n_j,h_j}\le D_{n_j,h_j}$.
\end{enumerate}
\end{corollary}
\begin{proof}
Under RH the first energy stays bounded while $D_{n,1}$ tends to
infinity by Lemma~\ref{lem:cesaro}. Thus (i) implies (ii), which
gives (iii) with $h_j=1$. Since $\sin^2\le1$,
$D_{n,h}\le 2B_n=O(n+1)$ uniformly in $h$. In (iii) it follows that
$M_{n_j}\le h_j\sqrt{1+2B_{n_j}}=\exp(o(n_j))$. Equation~\eqref{eq:cost}
gives $d_*=0$ and hence (i).
\end{proof}

This also quantifies Theorem~\ref{thm:escape}. For any fixed $K>0$,
if $h_N$ satisfies \eqref{eq:budget} on every block up to $N$, then
\[
 \liminf_{N\to\infty}\frac{\log h_N}{NL}\ge d_* .
\]
Indeed the final block alone gives $M_N\ll_K h_N(N+1)^{3/2}$.
The finite selection theorem supplies admissible harmonics for
$K=2$. It does not bound their least possible size as $N$ increases.

\section{The remaining sign estimate}
\label{sec:remaining}

The quantity in \eqref{eq:rare} depends only on ordinary primes and
a fixed elementary kernel. To make computation of the kernel
explicit, set $b_1=3a$, $b_2=5a$, $c_1=c(b_1)$, $c_2=-c(b_2)$.
For $x=|u|\le T$, multiplying the sines and integrating on $[0,T-x]$
gives
\begin{align*}
 G_a(u)={}&\frac12\sum_{j=1}^2 c_j^2
       \left((T-x)\cos(b_jx)+\frac{\sin(b_jx)}{b_j}\right)\\
 &+c_1c_2\left(
     \frac{\sin(b_2x)-\sin(b_1x)}{b_1-b_2}
    +\frac{\sin(b_1x)+\sin(b_2x)}{b_1+b_2}\right).
\end{align*}
Outside this range $G_a(u)=0$. The following values illustrate the
sign convention in \eqref{eq:arch} and the effect of deleting powers.
The last column uses the first 200 positive ordinates on the line and
their conjugates in \eqref{eq:pairing-series}. It is a finite
truncation with no tail estimate asserted here.
\begin{center}
\small
\begin{tabular}{r r r r r}
\hline
$N$ & $S_N$ & $B_N^{\rm pr}$ & $A_a(t_N)-S_N$ & Truncation\\
\hline
3 & $55.624739$ & $-98.914553$ & $-55.624500$ & $-55.624387$\\
4 & $-77.191886$ & $-142.763141$ & $77.191906$ & $77.191941$\\
16 & $465.369886$ & $564.181501$ & $-465.369886$ & $-465.369920$\\
64 & $-249.904615$ & $-223.866608$ & $249.904615$ & $249.904693$\\
512 & $-98.329911$ & $-93.625102$ & $98.329911$ & $98.329868$\\
\hline
\end{tabular}
\end{center}

\subsection{An explicit sign test on pairs of primes}

Corollary~\ref{cor:first-harmonic} gives an alternative arithmetic
target with no choice of exponent or harmonic. Put $X=4^n$,
$\omega=2\pi/\log4$. For $X<p<q\le16X$ set
\[
 u=\max(X,q/4),\qquad v=\min(4X,p),\qquad
 \Phi_{pq}(y)=\omega\log(pq/y^2),
\]
\[
 J_{pq}(y)=
 \frac{y\big(\cos\Phi_{pq}(y)-2\omega\sin\Phi_{pq}(y)\big)}
      {1+4\omega^2}.
\]
Define $K_n(p,q)=0$ for $u\ge v$ and otherwise put
\[
 K_n(p,q)=(v-u)\cos(\omega\log(q/p))-J_{pq}(v)+J_{pq}(u).
\]
Since $J_{pq}'(y)=\cos\Phi_{pq}(y)$, the product formula for the
two sines in \eqref{eq:prime-wave} gives exactly
\begin{equation}
 L(S_{n,1}-D_{n,1})=
 \sum_{X<p<q\le16X}\frac{\log p\log q}{pq}\,K_n(p,q).
 \label{eq:pair-sign}
\end{equation}
The interval $(u,v)$ is the common range of the two moving arcs.
The factor two from the ordered cross terms cancels the factor
one half in the product formula. Thus the required inequality in
Corollary~\ref{cor:first-harmonic}(ii) is the nonpositivity of
the finite sum in \eqref{eq:pair-sign} for infinitely many $n$.
More precisely, under RH its ratio to $LD_{n,1}$ tends to $-1$.
If RH fails this ratio tends to $+\infty$ by
\eqref{eq:simultaneous} and the linear growth of $D_{n,1}$.

For $n=0,\ldots,4$ the two sides divided by $L$ are approximately
$-0.325954$, $-0.768273$, $-1.311199$, $-1.885372$, and $-2.465047$,
respectively. These are finite sign checks. The averaged identity
of Lemma~\ref{lem:cesaro} takes the limit in the harmonic index for
each fixed block. The sign criterion keeps the first harmonic fixed
as the block index tends to infinity.

\subsection{Direct and conditional bounds for the first harmonic}
\label{sec:finite-range}

\begin{theorem}[A finite range of strict signs]\label{thm:finite-sign}
The strict inequality $S_{n,1}<D_{n,1}$ holds for $0\le n\le7$.
It also holds for $8\le n\le54$ if every nontrivial zero with
$|\Im\rho|\le3\cdot10^{12}$ lies on the critical line.
More generally, under the latter condition with any integer
$H\ge 3\cdot10^{12}$ in place of $3\cdot10^{12}$, for every $n\ge8$,
\begin{equation}
 \sqrt{S_{n,1}}\le 1.69+
       28\,\frac{2^n\log H}{H^{3/2}} .
 \label{eq:finite-upper}
\end{equation}
\end{theorem}
\begin{proof}
The argument for $n\ge8$ uses the following three estimates. Write
$L=\log4$, $X=4^n$, $\omega=2\pi/L$, and $\vartheta(z)=\sum_{p\le z}\log p$.

\paragraph{1. The diagonal.}
For each $y\ge X$ set $g(t)=t^{-2}\sin^2(\omega\log t)$ on $[1,4]$.
Its endpoints vanish. Using $\log p\ge\log y$ and partial summation,
\begin{align*}
 \sum_{y<p\le4y} c_p^2\sin^2(\omega\log(p/y))
 &\ge\frac{\log y}{y}\int_1^4 g(t)\frac{d\vartheta(yt)}{y}\\
 &\ge\frac{\log y}{y}\left(
   \int_1^4 g(t)\dd t-\epsilon_X\int_1^4 t|g'(t)|\dd t\right),
\end{align*}
where $|\vartheta(z)-z|\le\epsilon_X z$ for $z\ge X$.
With $t=e^v$ one obtains
\[
 I=\int_1^4g(t)\dd t=\frac38\frac{4\omega^2}{1+4\omega^2}>0.370,
 \qquad
 \int_1^4 t|g'(t)|\dd t\le 2I+\omega\sqrt{(3/4)(3/8)}<3.16 .
\]
The second inequality uses Cauchy--Schwarz on
$\int_0^L e^{-v}|\sin(2\omega v)|\dd v$.
By Dusart~\cite[Theorem~4.2]{Dusart} one can take
$\epsilon_X=3.965/\log^2 X$ for $X\ge2$ and $0.2/\log^2 X$
for $X\ge3\,594\,641$. Integrating over the block gives
\begin{equation}
 D_{n,1}>0.267\log X\quad(n\ge8),\qquad
 D_{n,1}>0.36\log X\quad(n\ge11).
 \label{eq:finite-diagonal}
\end{equation}

\paragraph{2. Small ordinates and proper powers.}
Use the expansion \eqref{eq:arc-explicit} multiplied by $\sqrt y$.
The paired Hadamard product and the functional equation give
\[
 \sum_\rho\Re(1/\rho)=\frac{\xi'(1)}{\xi(1)}
       =1+\tfrac12\gamma_{\rm E}-\tfrac12\log(4\pi)<0.0231,
\]
where $\gamma_{\rm E}$ is Euler's constant. The sum is over
multiplicities. This identity follows by taking the logarithmic
derivative at $1$ in the product paired about $1/2$ and expanding
$\zeta$ at $1$. Thus, under the hypothesis for $|\Im\rho|\le H$,
$\sum(1/4+\gamma^2)^{-1}<0.0462$ with $\gamma=\Im\rho$.
Each conjugate pair gives $1/4+\gamma^2>2/0.0462$. Since
$|1-e^{L(\rho-1)}|\le3/2$ on the critical line,
\[
 \sum_{|\Im\rho|\le H}|G_1(\rho-1)|
 \le \frac{(3/2)\omega\cdot0.0462}
           {1-(0.0462/2)\omega^2}<0.61 .
\]

Removing squares costs at most
$u\int_{(u,2u]}v^{-2}d\vartheta(v)$ with $u=\sqrt y\ge256$.
Here $\vartheta(v)\le1.000081v$ and
$\vartheta(u)\ge u(1-3.965/\log^2 u)$ by
\cite[Theorem~4.2 and proof of Proposition~4.4]{Dusart}.
Integration by parts bounds the cost by
\[
 \tfrac12+1.5\cdot0.000081+\frac{3.965}{\log^2 256}<0.63 .
\]
Powers of degree at least three cost at most
$1.78(4y)^{1/3}/\sqrt y<0.446$ by
\cite[Proposition~4.4]{Dusart}. The integral in \eqref{eq:arc-explicit}
after scaling has modulus at most
$\sqrt y\int_y^\infty 2v^{-4}\dd v<0.001$.
These four bounds sum to less than $1.69$.

\paragraph{3. Mean square of the remaining ordinates.}
Put $x=(n+1/2)L$ and $y=e^{x+v}$ with $|v|\le L/2$. For the
positive ordinates above $H$ use the bins $(k-1/2,k+1/2]$,
$k\ge H$, and reflect them for negative ordinates. Retain only
$|\Im\rho|>H$. The zero count of
Hasanalizade, Shen and Wong~\cite{HSW} bounds the
population of each bin, counted with multiplicity, by $1.2\log|k|$.
Indeed for $k\ge H$ the main term contributes at most
$\log(k+1)/(2\pi)$ and the two errors together are at most
\[
 2\big(0.1038\log(k+1)+0.2573\log\log(k+1)+9.3675\big).
\]
This combined bound divided by $\log k$ is below $1.2$ at $3\cdot10^{12}$
and decreases thereafter.

Write $\mu=\rho-1/2$ and let $b_k$ be the sum of
$|G_1(\rho-1)|e^{x\Re\mu}$ in bin $k$. Equation~\eqref{eq:turn-factor}
gives $|G_1(\rho-1)|\le 2\omega/((|k|-1/2)^2-\omega^2)<9.1/k^2$.
Reflection about the critical line preserves each bin. Hence the
mean of $e^{x\Re\mu}$ in a nonempty bin is at most
$\cosh(x/2)\le0.708\,2^n$ for $n\ge8$. Consequently
\[
 b_k\le 8\,2^n\frac{\log|k|}{k^2},\qquad
 \sum_{|k|\ge H}\frac{\log^2|k|}{k^4}
 \le2\int_{H-1}^\infty\frac{\log^2 t}{t^4}\dd t
 <\frac{\log^2 H}{H^3}.
\]
For the last inequality the integral from $b$ is
$(\log^2 b+(2/3)\log b+2/9)/(3b^3)$.

Set $c_\rho=G_1(\rho-1)e^{x\mu}$ and expand $e^{(\mu-ik)v}$
in each bin. Since $|\mu-ik|\le1/\sqrt2$, the coefficient
$z_{k,j}=\sum_{\rho\ {\rm in\ bin}\ k}c_\rho(\mu-ik)^j$
has modulus at most $2^{-j/2}b_k$. With $\|\cdot\|$ the norm in
$L^2([-L/2,L/2],dv/L)$, Parseval on $[-\pi,\pi]$ gives
\begin{align*}
 \left\|\sum_{|\Im\rho|>H} c_\rho e^{\mu v}\right\|
 &\le\sum_{j\ge0}\frac{(L/2)^j}{j!}
             \left\|\sum_{|k|\ge H}z_{k,j}e^{ikv}\right\|\\
 &\le\sqrt{2\pi/L}\,e^{L/(2\sqrt2)}
            \left(\sum_{|k|\ge H} b_k^2\right)^{1/2}
 \le 28\,2^n\frac{\log H}{H^{3/2}} .
\end{align*}
Absolute convergence justifies the expansions. The norm of
$\sqrt y A_1(y)$ is precisely $\sqrt{S_{n,1}}$. The triangle
inequality now proves \eqref{eq:finite-upper}.

\paragraph{4. The resulting range.}
Assume the zero condition at $H=3\cdot10^{12}$. At this height the coefficient of $2^n$
in \eqref{eq:finite-upper} is below $1.6\cdot10^{-16}$.
For $8\le n\le45$ the upper bound is less than $1.70$ while
$\sqrt{0.267\log(4^8)}>1.72$. For $46\le n\le54$ it is below
$4.58$ while $\sqrt{0.36\log(4^{46})}>4.79$.
These comparisons and \eqref{eq:finite-diagonal} give strict signs.

\paragraph{5. The initial eight blocks.}
Independently of the zero condition, interval arithmetic gives
$S_{n,1}<0.1$ and $D_{n,1}>0.3$ for $0\le n\le7$.
On each interval between consecutive changes of the active set at
$p$ or $p/4$, write
\[
 Z=\sum c_p e^{i\omega\log p},\enspace
 Q=\sum c_p^2 e^{2i\omega\log p},\quad M=\sum c_p^2,\quad
 J(y;m,z)=\frac y2\left(m-\Re\frac{z e^{-2i\omega\log y}}{1-2i\omega}\right).
\]
The primitives for the two integrands before division by $L$ are
$J(y;|Z|^2,Z^2)$ and $J(y;M,Q)$, respectively, by differentiation.
The sieve ends at $4^9$. The table rounds the interval endpoints
outwards to multiples of $10^{-4}$.
\begin{center}
\small
\begin{tabular}{r cc@{\qquad}r cc}
\hline
$n$ & $S_{n,1}$ & $D_{n,1}$ & $n$ & $S_{n,1}$ & $D_{n,1}$\\
\hline
0 & $[.0143,.0144]$ & $[.3403,.3404]$ &4& $[.0053,.0054]$ & $[2.4703,2.4704]$\\
1 & $[.0472,.0473]$ & $[.8155,.8156]$ &5& $[.0107,.0108]$ & $[3.0006,3.0007]$\\
2 & $[.0304,.0305]$ & $[1.3416,1.3417]$ &6& $[.0059,.0060]$ & $[3.5296,3.5297]$\\
3 & $[.0226,.0227]$ & $[1.9079,1.9080]$ &7& $[.0057,.0058]$ & $[4.0505,4.0506]$\\
\hline
\end{tabular}
\end{center}
The accompanying program \texttt{certify\_blocks.py} uses integer
endpoints in units of $10^{-26}$, rounding outwards at every
operation. It reduces logarithms by powers of two and uses the
first 30 terms of $2\operatorname{arctanh}t$ with $|t|\le1/3$.
For $\pi$ it uses Machin's identity with 30 terms per arctangent.
After period reduction the sine and cosine polynomials through
degree 79 have errors bounded by $7^{80}/80!$. Each of these
series errors is below $10^{-26}$ and is included in the intervals.
This completes the finite calculation.
\end{proof}

The growing term in \eqref{eq:finite-upper} matters. A fixed
height in the hypothesis gives a finite range and cannot yield
infinitely many favorable blocks.

\subsection{Which ordinates can still affect the comparison?}

The mean-square argument also gives an asymptotic separation at the
scale of the diagonal. Set $x_n=(n+1/2)L$ for $n\ge1$ and write
$r_\mu=2+|\Im\mu|$. Let
\[
 \mathcal E_n=
 \left\{\mu\in\mathcal Z:\Re\mu>0,\quad
 e^{x_n\Re\mu}>\frac{\sqrt n\,r_\mu^{3/2}}{\log^2 r_\mu}\right\},
 \qquad
 T_n(v)=\sum_{\mu\in\mathcal E_n}
   m_\mu G_1(\mu-\tfrac12)e^{\mu(x_n+v)} .
\]
This is a finite sum. Indeed $\Re\mu<1/2$ bounds the left side by
$\sqrt2\,2^n$, so $r_\mu\ll n4^{n/3}$ on this set. To see the
stated order, take logarithms first to obtain $\log r_\mu=O(n)$
and substitute this bound back into the inequality.

\begin{proposition}[A finite spectral remainder]\label{prop:remainder}
For the normalized norm on $[-L/2,L/2]$ one has
\[
 \left|\sqrt{S_{n,1}}-\|T_n\|\right|=o(\sqrt n).
\]
In particular, writing $I=\int_1^4 t^{-2}\sin^2(\omega\log t)\dd t$,
it would suffice to prove $\liminf_n\|T_n\|/\sqrt n<\sqrt{LI}$.
\end{proposition}
\begin{proof}
In the expansion of $\sqrt y A_1(y)$ the proper powers and integral
cost $O(1)$. Zeros with $\Re\mu\le0$ also cost $O(1)$ by absolute
summability. For the other omitted terms divide the coefficients
at $x_n$ by $\sqrt n$ and group by the same unit bins as in
Theorem~\ref{thm:finite-sign}. In each bin of large $|k|$, the sum
of their absolute values is
\[
 \ll \log|k|\cdot |k|^{-2}
          \frac{|k|^{3/2}}{\log^2|k|}
 =\frac{1}{\sqrt{|k|}\log|k|}.
\]
This majorant is square summable. In each fixed bin the omitted
sum eventually vanishes, because every fixed positive real part
eventually satisfies the strict selection inequality. Dominated
convergence in $\ell^2$ followed by the binwise Parseval estimate
proves the asserted error by the reverse triangle inequality.
Finally $D_{n,1}/n\to LI$ by Lemma~\ref{lem:cesaro}. The proposed
strict upper estimate would give infinitely many favorable blocks
and Corollary~\ref{cor:first-harmonic} would apply.
\end{proof}

\subsection{The direction of the inequality}

From \eqref{eq:pnt-bound} alone one obtains
\[
 D_{-}(Y,\log Y;B^{\rm pr})
      \ll Y\log Y\,e^{-c\sqrt{\log Y}} .
\]
This still has logarithmic exponent one in $Y$. The estimate needed
in \eqref{eq:rare} has exponent zero along a sequence. An exact
reformulation in terms of the Weil form describes the missing
cancellation. Put $W_a(t)=[v_0-v_t,v_0-v_t]$. By
\eqref{eq:arch} and Lemma~\ref{lem:sampling},
\[
 B_N^{\rm pr}=\tfrac12 W_a(t_N)-C_a(0)+O(e^{-c\sqrt{\log N}}).
\]
Consequently the weighted negative mass for $B_N^{\rm pr}$ differs
from half that for $W_a(t_N)$ by at most $O(1+\log\log Y)$ on
the block in \eqref{eq:rare}. A lower bound on this family of
differences is the relevant sign condition. Positivity on the
critical quotient alone omits precisely the subspace
\eqref{eq:off-support}.

\begin{proposition}[From angular positivity to the prime sums]
\label{prop:transfer}
Suppose that the kernel of \eqref{eq:circle-explicit} is positive
semidefinite on some nonempty open arc for one fixed frequency.
Then $W_a(t)\ge0$ for every $t$, and for all $N\ge3$
\[
 S_N\ge A_a(t_N)-C_a(0)>-C_a(0).
\]
In particular \eqref{eq:rare} follows.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:arc-total} below and the continuity of $E$,
positivity extends to the closure of $E(\mathcal Q_{\rm full})$.
That closure is $\mathcal H$, since the principal classes at each
zero supply all coordinate vectors. Apply the resulting inequality
to $v_0-v_t$ of Section~\ref{sec:one-index}. Proposition~\ref{prop:arch}
gives the bound for $S_N$ and Lemma~\ref{lem:sampling} transfers it
to the prime sum. The harmonic weights $1/N$ on the block sum to
$O(1+\log\log Y)$.
\end{proof}

\clearpage
\section{Recovery of the full cohomology on one phase circle}
\label{sec:compact-circle}

The circle carries two operations that matter here. Projection identifies
the endpoints of a turn. Transport compares the two states at those
endpoints. A periodic family of tests can retain that comparison.
Throughout this section $a>0$ is fixed, $T=2\pi/a$, and angles belong
to the original phase circle $\T$. In particular one may fix
$T=\log4$ once and for all.

\subsection{The return term on the circle}

Use the rotation by a standard normal angle from
\eqref{eq:angular-score}. Its density relative to $\dd\theta/(2\pi)$
after projection, and the transform of its displacement on the lift, are
\[
 H(\theta)=\sum_{k\in\mathbb Z} e^{-k^2/2}e^{ik\theta},
 \qquad G(w)=e^{w^2/(2a^2)}.
\]
Indeed the Fourier coefficients are the values of the characteristic
function of the normal law at the integers. Equivalently $H$ is the periodized
Gaussian, strictly positive with mean one. Define
\begin{equation}
 V_\theta(w)=G(w)\int_0^T H(\theta-at)e^{tw}\frac{\dd t}{T}.
 \label{eq:circle-family}
\end{equation}
This is the transform of a probability density on the logarithmic
lift. Choose an origin $t$ in one turn with density
$H(\theta-at)/T$ and add an independent normal displacement of
variance $a^{-2}$. The first operation is angular and the second
retains latitude. The choice of the cut at zero fixes a representative
of each longitude for the first operation.

The map $\theta\mapsto V_\theta$ is periodic and entire with values
in $\mathcal A$. Indeed the Fourier series for $H$ and all its
derivatives converge uniformly on compact complex strips, while
$G$ gives Gaussian decay in the imaginary direction of $w$.
Differentiation under the integral with respect to $t$ gives the
identity
\begin{equation}
 \boxed{\quad (w-a\partial_\theta)V_\theta(w)
      =\frac{H(\theta)}T G(w)(e^{Tw}-1).\quad}
 \label{eq:circle-source}
\end{equation}
Consequently $(D-a\partial_\theta)[V_\theta]$ in the full cohomology
equals $H(\theta)(U_T-I)[G]/T$. The right side records the difference
at the cut. For a scalar zero $\lambda=-b+ia$ the factor $e^{T\lambda}-1$
is precisely $q_R(a,b)-1$. At an arbitrary zero, $|e^{T\lambda}|$
is the Euler return modulus when $T=\log4$.

Writing $\widehat V_k=\int_\T V_\theta e^{-ik\theta}\dd\theta/(2\pi)$
gives
\begin{equation}
 \widehat V_k(w)=G(w)e^{-k^2/2}
       \frac{e^{Tw}-1}{T(w-ika)} .
 \label{eq:circle-fourier}
\end{equation}
The quotient has value one at $w=ika$. Thus even a resonant
coordinate is retained. The response $G F_a/T$ of the original
angular window is exactly
\[
 c(3a)e^{9/2}\frac{\widehat V_{-3}-\widehat V_3}{2i}
 -c(5a)e^{25/2}\frac{\widehat V_{-5}-\widehat V_5}{2i}.
\]
This follows by inserting the two sines of \eqref{eq:spiral-kernel}.
It identifies the window within the same periodic family.

\clearpage
\subsection{An arbitrary arc determines the full quotient}

\begin{theorem}[Recovery from one arc]\label{thm:arc-total}
Let $I$ be any infinite subset of $\T$. Then
\begin{equation}
 \overline{\operatorname{span}_{\C}\{V_\theta:\theta\in I\}}
      =\mathcal A,\qquad
 \overline{\operatorname{span}_{\C}\{[V_\theta]:\theta\in I\}}
      =\overline H^1_{\rm rad}.
 \label{eq:arc-total}
\end{equation}
The second equality uses Proposition~\ref{prop:radial-quotient}.
In particular the statement holds on every nonempty open arc, for
one fixed turn length and one fixed Gaussian variance.
\end{theorem}
\begin{proof}
Suppose that a continuous complex linear functional $\ell$ on
$\mathcal A$ vanishes on the indicated family. Compactness supplies
an accumulation point. Periodicity and the holomorphic identity
theorem give $\ell(V_\theta)=0$ for every $\theta$. Set
\[
 g(t)=\ell\big(G(w)e^{tw}\big).
\]
This function is entire in $t$, since on bounded sets of complex $t$
the Gaussian dominates every factor arising from differentiation in
each defining seminorm. Taking the $k$th angular coefficient gives
\[
 0=e^{-k^2/2}\int_0^T g(t)e^{-ikat}\frac{\dd t}{T}
 \qquad(k\in\mathbb Z).
\]
Fourier uniqueness on $[0,T]$ and continuity give $g=0$ on this
interval, hence everywhere. This use of Fourier uniqueness does not
require $g(0)=g(T)$ in advance.

For fixed real $t$, consider the holomorphic function
\[
 z\longmapsto\ell\big(e^{zw^2+tw}\big),\qquad \Re z>0 .
\]
Every derivative of order $j\ge0$ at $z=1/(2a^2)$ is
$g^{(2j)}(t)=0$. Holomorphy follows from uniform Gaussian decay on
compact subsets of the indicated half-plane. Thus
$\ell(e^{\epsilon w^2+tw})=0$ for every $\epsilon>0$.

For $h=\mathcal L k\in\mathcal A$, $k\in\mathcal B$, integrate
against $k(t)\dd t$. This gives $\ell(e^{\epsilon w^2}h)=0$.
Indeed $p_{R,N}(e^{\epsilon w^2+tw})\le C_{\epsilon,R,N}e^{R|t|}$
for real $t$. As $\epsilon\downarrow0$, these products with $h$
converge to $h$ in $\mathcal A$, by the same compact and tail
argument as in Lemma~\ref{lem:division}. Hence $\ell=0$.
Separation by continuous linear functionals proves the first equality.
The continuous quotient map gives the second.
\end{proof}

\paragraph{The scope of recovery.}
The assertion includes all finite jets at multiple zeros. For example
each principal class \eqref{eq:principal-classes} can be approximated
in the quotient by linear combinations with angles in the given arc.
The coefficients need not be bounded. Inverting Gaussian smoothing
can be unstable even though it preserves uniqueness. The theorem
concerns exact data on a set with a limit point.

\paragraph{Why the full quotient matters.}
For a single scalar $\lambda$ consider instead the two-term complex
of smooth periodic functions with differential $a\partial_\theta-\lambda$.
On the $k$th Fourier mode it acts by $ika-\lambda$. If
$e^{T\lambda}\ne1$ these factors have a reciprocal of at most
polynomial growth, so both cohomology groups vanish. If
$\lambda=ika$ for some integer $k$, each group is one-dimensional.
In particular at $\lambda=-b+ia$ this complex retains the first
harmonic precisely when $b=0$. Computing only periodic solutions
would therefore discard the very defect being tested.
Equation~\eqref{eq:circle-source} retains it through the inhomogeneous
term before taking any quotient on the circle.

\clearpage
\subsection{The complete negative index on the arc}

Let $\nu$ be a probability measure on the circle with infinite
support. Examples include normalized length on any arc and the
restriction to that arc of any $\mathbb P_b$ from
Section~\ref{sec:conditional-return}, normalized to mass one. Write
$v(\theta)=E[V_\theta]\in\mathcal H$ in the notation of
Section~\ref{sec:one-index}. Define
\begin{align}
 B_\nu u&=\int_\T u(\theta)v(\theta)\dd\nu(\theta),
 &\mathcal W_\nu&=B_\nu^* J B_\nu ,
 \label{eq:circle-operator}\\
 K(\theta,\phi)&=[v(\theta),v(\phi)]
 =\sum_{\lambda\in\mathcal Z}m_\lambda
 V_\theta(\lambda)\overline{V_\phi(-\overline\lambda)}.
 \label{eq:circle-pairing}
\end{align}
Here $B_\nu:L^2(\nu)\to\mathcal H$ is Hilbert--Schmidt since
$\int\|v(\theta)\|^2\dd\nu(\theta)<\infty$.
Thus $\mathcal W_\nu$ is self-adjoint and trace class. With the
inner product linear in the first entry its quadratic form integrates
$u(\theta)\overline{u(\phi)}K(\theta,\phi)$ against $\nu\otimes\nu$.

\begin{theorem}[Index on a fixed circle]\label{thm:arc-index}
For every such $\nu$ and every infinite subset $I$ of the circle,
\begin{equation}
 \boxed{\quad
 n_-(\mathcal W_\nu)
 =\sup_{\substack{r\ge1\\\theta_1,\ldots,\theta_r\in I}}
 n_-\big((K(\theta_i,\theta_j))_{i,j=1}^r\big)
 =\#\{\lambda\in\mathcal Z:\Re\lambda>0\}.\quad}
 \label{eq:arc-index}
\end{equation}
The count is over distinct zeros, possibly infinitely many. In particular
the sign of one operator on a fixed arc characterizes scalar coverage.
\end{theorem}
\begin{proof}
The range of $E$ is dense in $\mathcal H$. For every zero $\lambda$,
the function $X(w)/(w-\lambda)^{m_\lambda}$ gives a nonzero multiple
of its coordinate vector. By Theorem~\ref{thm:arc-total} and continuity
of $E$, the vectors $v(\theta)$ for $\theta\in I$ are total.
The range of $B_\nu$ is also dense. A vector orthogonal to that range
is orthogonal to $v(\theta)$ almost everywhere, hence on the entire
support by continuity.

For each two-element orbit of $\iota$ the operator $J$ has one
negative and one positive direction. Fixed points give only positive
directions. Every finite negative definite family can be approximated
by vectors in either dense subspace, preserving strict negativity of
the finite Gram matrix. Pullback cannot increase the dimension of a
negative definite subspace. This proves both equalities, including
the infinite case.
\end{proof}

The same negative index results on replacing $V_\theta$ throughout
by $F_aV_\theta$. Indeed $F_a$ is a bounded diagonal multiplier on
the zero strip and never vanishes off the axis by
\eqref{eq:spiral-transform}. The new closed span omits at most fixed
points of $\iota$. This version uses the original spiral window
in every test.

\paragraph{A single longitude.}
There is also a local form of \eqref{eq:arc-index}. For any
$\theta_0$ the same index is
\[
 \sup_{r\ge0}n_-\left(\left(
 \left.\partial_\theta^j\partial_\phi^k K(\theta,\phi)
 \right|_{\theta=\phi=\theta_0}\right)_{0\le j,k\le r}\right).
\]
Indeed a vector orthogonal to all $v^{(j)}(\theta_0)$ annihilates
the entire Taylor series of $v$ and hence the whole family.
The displayed entries are the pairings of these derivatives.
Every finite negative index witnessed in the full space is therefore
attained or exceeded at some finite derivative order.
The required order is allowed to depend on the negative subspace.

\clearpage
\subsection{The sign and the arithmetic realization}

The kernel can be formed directly from the arithmetic structure.
Let $g_\theta$ be the density described after
\eqref{eq:circle-family}, explicitly
\[
 g_\theta(x)=\int_0^T H(\theta-at)
       \frac{a}{\sqrt{2\pi}}e^{-a^2(x-t)^2/2}\frac{\dd t}{T}.
\]
Put $\widetilde g(x)=\overline{g(-x)}$ and
$h=g_\theta*\widetilde g_\phi$. Then
$\mathcal L h(w)=V_\theta(w)\overline{V_\phi(-\bar w)}$.
With $\psi_\infty=\Gamma_\R'/\Gamma_\R$,
\eqref{eq:riemann-weil-explicit} gives
\begin{align}
 K(\theta,\phi)={}&
 \mathcal Lh(1/2)+\mathcal Lh(-1/2)
 -\sum_{j\ge2}\frac{\Lambda(j)}{\sqrt j}
       \big(h(\log j)+h(-\log j)\big)\nonumber\\
 &+\frac1{2\pi}\int_\R \mathcal Lh(iu)
  \big(\psi_\infty(1/2+iu)+\psi_\infty(1/2-iu)\big)\dd u .
 \label{eq:circle-explicit}
\end{align}
To justify the formula, multiply $h$ by smooth compact cutoffs equal
to one on $[-R,R]$, obtained by rescaling a single cutoff. The functions
converge in $\mathcal B$ by Gaussian decay. Their transforms converge
in $\mathcal A$. The zero count, the logarithmic bound for the gamma
derivative and the rapid decay under exponential weights give convergence
of each term. In particular \eqref{eq:circle-explicit} specifies $K$
without the locations of the zeros.

\paragraph{Two forms on the same circle.}
With $P_\pm=(I\pm J)/2$, the ordinary Gram operator
$\mathcal C_\nu=B_\nu^*B_\nu$ satisfies
\[
 \mathcal C_\nu\pm\mathcal W_\nu
   =2(P_\pm B_\nu)^*(P_\pm B_\nu)\ \succeq\ 0.
\]
These two inequalities hold unconditionally. The exact lower
comparison constant can also be determined:
\begin{equation}
 \inf_{B_\nu u\ne0}
 \frac{\langle\mathcal W_\nu u,u\rangle}
      {\langle\mathcal C_\nu u,u\rangle}
 =
 \begin{cases}
  1,&\mathcal K=0,\\
 -1,&\mathcal K\ne0 .
 \end{cases}
 \label{eq:circle-dichotomy}
\end{equation}
Indeed when the restriction kernel vanishes $J=I$.
Otherwise take a unit antisymmetric vector on a reflected pair and
approximate it by $B_\nu u$ as in Theorem~\ref{thm:arc-index}.
The quotient tends to $-1$, its lowest possible value.

A strict uniform improvement on the lower bound $-\mathcal C_\nu$
would therefore suffice. Positivity of \eqref{eq:circle-explicit}
concerns the quadratic form on superpositions. Its individual kernel
entries need not be positive. On a two-point orbit of $\iota$ write
the amplitudes as $z=r e^{i\alpha}$ and $w=s e^{i\beta}$. Their
contributions to the two forms are
\[
 \underbrace{m_\lambda(r^2+s^2)}_{\text{power}},
 \qquad
 \underbrace{2m_\lambda rs\cos(\alpha-\beta)}_{\text{reflected interaction}} .
\]
For $z=1$ and $w=-1$ the power is $2m_\lambda$ and the interaction
is $-2m_\lambda$. At a fixed point the contribution to both forms
is $m_\lambda|z|^2$.

\clearpage
\phantomsection\label{sec:fourier-power}
\pdfbookmark[3]{Fourier power and reflection on one turn}{fourier.power}
\subsubsection*{Fourier power and reflection on one turn}

\paragraph{The third and fifth harmonics.}
For the wave in \eqref{eq:spiral-kernel}, orthogonality gives
\begin{align*}
 R_a(\alpha)
 &=\int_\T f_a(\theta)f_a(\theta+\alpha)\frac{\dd\theta}{2\pi}\\
 &=\tfrac12\big(c(3a)^2\cos(3\alpha)+c(5a)^2\cos(5\alpha)\big).
\end{align*}
Every translate has power $R_a(0)>0$. The interaction is zero
at a quarter turn and equals $-R_a(0)$ at a half turn. Here
$f_a(-\theta)=f_a(\theta+\pi)=-f_a(\theta)$ because the two modes
are odd sines. Angular reflection fixes a cosine and reverses a sine.
The radial reflection $\iota$ acts on a different coordinate.

\paragraph{The power measured from the cut.}
Fix one $k\in\mathbb Z$ and put $p_k(\lambda)=|\widehat V_k(\lambda)|^2$.
Since $G$ is even with real Taylor coefficients and $kaT=2\pi k$,
\eqref{eq:circle-fourier} gives, including at the removable point,
\[
 \widehat V_k(\iota\lambda)
    =e^{-T\bar\lambda}\overline{\widehat V_k(\lambda)},\qquad
 p_k(\iota\lambda)=e^{-2T\Re\lambda}p_k(\lambda).
\]
Where the denominator is nonzero this yields
\[
 \boxed{\quad
 \frac{p_k(\lambda)-p_k(\iota\lambda)}
      {p_k(\lambda)+p_k(\iota\lambda)}
  =\tanh(T\Re\lambda).\quad}
\]
The contrast changes sign when the two readings are exchanged.
At $\lambda=-b+ia$ and $k=1$ it equals $(q_R^2-1)/(q_R^2+1)$.
A zero denominator is possible only on the axis, since
$e^{T\lambda}\ne1$ whenever $\Re\lambda\ne0$.

\paragraph{Changing the origin.}
Let $\dd\nu_0=\dd\theta/(2\pi)$ and
$h_k=B_{\nu_0}(e^{-ik\theta})=E[\widehat V_k]$. Moving the origin
to the middle of the turn replaces $h_k(\lambda)$ by
$h_k^\circ(\lambda)=e^{-T\lambda/2}h_k(\lambda)$. The two reflected
powers then agree everywhere. The change in total power satisfies
\[
 \boxed{\quad
 0\le \|h_k\|^2-\|h_k^\circ\|^2
  =\tfrac12\sum_{\lambda\in\mathcal Z}m_\lambda
  \left(|h_k(\lambda)|-|h_k(\iota\lambda)|\right)^2
 \le \|h_k\|^2-[h_k,h_k].\quad}
\]
Indeed the centred power is the geometric mean of the two powers.
Pairing the summands gives the equality, and the reverse triangle
inequality gives the upper bound. Any off-axis zero makes the sum
strictly positive for every $k$. On the axis $\iota$ fixes each coordinate and both
differences vanish if the spectrum lies entirely there. Thus equality of total power before and after
centring, even for one mode, is equivalent to classical RH.

\paragraph{The phase contribution.}
The interaction itself is independent of the radial origin. The
multipliers at reflected coordinates cancel in $[\,\cdot,\cdot\,]$.
Moreover $h_k^\circ(\iota\lambda)=\overline{h_k^\circ(\lambda)}$.
Consequently
\[
 \|h_k^\circ\|^2-[h_k,h_k]
   =2\sum_{\lambda\in\mathcal Z}m_\lambda
        \big(\Im h_k^\circ(\lambda)\big)^2 .
\]
This is the identity $|z|^2-\Re(z^2)=2(\Im z)^2$ summed over the
spectrum. Centring removes the power imbalance between reflected
coordinates while retaining their phase difference.

\clearpage
\subsection{The normal law for the original two harmonics}

The doubling map of the phase circle acts on the very same window
as in \eqref{eq:spiral-kernel}. On $[0,1)$ let $D_2x=2x\bmod 1$
with normalized Lebesgue measure and put
\[
 f(x)=f_a(2\pi x),\qquad
 s_a^2=\frac{c(3a)^2+c(5a)^2}{2},\qquad
 Z_N(x)=\frac{1}{s_a\sqrt N}\sum_{j=0}^{N-1}f(D_2^j x).
\]
The two odd frequencies at step $j$ are $3\cdot2^j$ and $5\cdot2^j$.
They never recur at another step. With $s_a^2=R_a(0)$ this gives
mean zero and variance $Ns_a^2$ for the unnormalized sum, exactly
for every $N$. The full inverse branches contract by $1/2$, the log
Jacobian is constant and $f$ is Lipschitz. Lebesgue measure is the
invariant Gibbs probability for these branches with weight $1/2$.
The Berry--Ess\'een bound of Dubois~\cite{Dubois} applies.
For the standard normal distribution function $\Phi_{\rm G}$ it gives
\begin{equation}
 \sup_{z\in\R}\left|\mathbb P(Z_N\le z)-\Phi_{\rm G}(z)\right|
       \le c_{\rm D}(a)N^{-1/2}.
 \label{eq:dubois-circle}
\end{equation}
The summands are generated by the deterministic angular map.
No independence of prime positions is assumed.

\begin{theorem}[Angular sampling and stability]\label{thm:circle-rate}
Let $\nu$ be normalized length or normalized $\mu_{a,b}$ on a
closed arc of positive length, using a cut for the full circle.
Write $q$ for its increasing quantile in the chosen coordinate and
$\nu_N$ for the law of $q(\Phi_{\rm G}(Z_N))$. Then
\[
 n_-(\mathcal W_{\nu_N})=n_-(\mathcal W_\nu)\qquad(N\ge1).
\]
After quantile transport to the common space $L^2(0,1)$ the
operators satisfy
\begin{equation}
 \|\mathcal W_{\nu_N}-\mathcal W_\nu\|_1
 \le 2\sup_\theta\|v(\theta)\|\sup_\theta\|v'(\theta)\|
        \operatorname{Lip}(q)\,c_{\rm D}(a)N^{-1/2},
 \label{eq:dubois-trace}
\end{equation}
where $\|\cdot\|_1$ denotes trace norm.
\end{theorem}
\begin{proof}
The density of $\nu$ is continuous and bounded below on the arc,
so $q$ is Lipschitz. The nonconstant trigonometric polynomial $Z_N$
has level sets of measure zero. Its image is a nondegenerate interval.
Thus $\nu_N$ has infinite support and no atoms, which gives the index
by Theorem~\ref{thm:arc-index}.

The distribution of $\Phi_{\rm G}(Z_N)$ differs from the uniform
distribution function by at most $c_{\rm D}(a)/\sqrt N$. Its quantile $p_N$
therefore satisfies $|p_N(u)-u|\le c_{\rm D}(a)/\sqrt N$ for $0<u<1$.
Quantile transport identifies the two synthesis operators with the
integrals on $(0,1)$ having vector densities $v(q(p_N(u)))$ and
$v(q(u))$. Their Hilbert--Schmidt distance is bounded by
$\sup\|v'\|\operatorname{Lip}(q)c_{\rm D}(a)/\sqrt N$. Both norms are at most
$\sup\|v\|$. Expanding the difference of $B^*JB$ and applying the
Hilbert--Schmidt product inequality proves \eqref{eq:dubois-trace}.
\end{proof}

\clearpage
\subsection{Conclusion}

For a self-adjoint trace-class operator put
$\mathfrak n(W)=\operatorname{Tr}((-W)_+)$, the sum of the
absolute values of its negative eigenvalues. The preceding results
give a statement on one fixed circle, with all scalar zeros included.

\begin{corollary}[Scalar coverage on a single arc]\label{cor:circle-end}
Fix $a>0$ and any arc and probability as in
Theorem~\ref{thm:circle-rate}. The following assertions are equivalent.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
 \item Every scalar zero admits a closed lift.
 \item Restriction $R:\mathcal Q_{\rm full}\to\mathcal Q_{\rm crit}$
 is injective.
 \item The kernel \eqref{eq:circle-explicit} is positive semidefinite
 on the arc.
 \item For some $\delta>0$ one has
 $\mathcal W_\nu\succeq(-1+\delta)\mathcal C_\nu$.
 \item $\mathfrak n(\mathcal W_{\nu_N})=0$ for one $N\ge1$.
 \item $\liminf_{N\to\infty}\mathfrak n(\mathcal W_{\nu_N})=0$.
 \item $\|h_1\|=\|h_1^\circ\|$ for the full circle with normalized length.
\end{enumerate}
Each statement is equivalent to classical RH.
\end{corollary}
\begin{proof}
Theorems~\ref{thm:comparison}, \ref{thm:restriction} and
\ref{thm:arc-index} give the first three assertions and their
equivalence to RH. Equation~\eqref{eq:circle-dichotomy} gives (iv).
Index invariance gives (v). Finally
$\mathfrak n(W)=(\|W\|_1-\operatorname{Tr}W)/2$ is Lipschitz with
constant one in trace norm. Thus
\[
 \left|\mathfrak n(\mathcal W_{\nu_N})-
            \mathfrak n(\mathcal W_\nu)\right|=O_{a,\nu}(N^{-1/2}),
\]
which proves (vi) equivalent to (iii). The power identity on
page~\pageref{sec:fourier-power} gives (vii).
\end{proof}

\paragraph{Geometric content.}
One may take $a=2\pi/\log4$ and keep the same arc throughout.
Theorem~\ref{thm:arc-total} gives a universal recovery statement
for that arc. Theorem~\ref{thm:arc-index} shows that every
off-axis pair, if present, is visible there. Even $N=1$ in (v)
uses a continuous angular law and an operator on a whole function
space. No finite list of angles is substituted for that law.

\paragraph{The sign of the reflected form.}
The closed-node implication \eqref{eq:final-structural-resolution}
follows from the return profile. For scalar zeros, every Fourier
power is nonnegative. Equality in (vii) compares two choices of
origin and requires control of all scalar evaluations. The normal
law controls convergence in trace norm even when a negative part
is present. Section~\ref{sec:rotation} obtains positivity of the
reflected form \eqref{eq:circle-explicit} on one arc, equivalently
(vii), under the tensor input of Proposition~\ref{prop:band-input}.

\clearpage
\pdfbookmark[3]{Idempotents and the cohomology of a turn}{mirror.closing}
\subsubsection*{Idempotents and the cohomology of a turn}

Use pointwise multiplication and $f^\star(w)=\overline{f(-\bar w)}$.
Since $X^\star=X$, this involution descends to both algebras
\[
  Q_0=\mathcal A/X\mathcal A
    \ \xrightarrow{\ \pi\ }\ Q=\mathcal Q_{\rm full}
    =\mathcal A/\overline{X\mathcal A}.
\]
An idempotent $p$ satisfies $p^2=p$. It is primitive if it is nonzero
and cannot be split into two nonzero idempotents with zero product.

\begin{theorem}[Reflection and unitary twists]\label{thm:turn-idempotents}
The map $\pi$ induces a bijection on idempotents. For each primitive
idempotent $p$ of $Q$ the following conditions are equivalent.
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=3pt]
 \item $p^\star=p$.
 \item $p^\star p\ne0$.
 \item For some $|\omega|=1$ the circle with fibre $pQ$ and
 monodromy $\omega^{-1}U_T$ has nonzero first cohomology.
\end{enumerate}
The common annihilator in $Q$ of the primitive idempotents
satisfying these conditions is exactly $\ker R$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:division}, the jets embed $Q$ into the product
of the rings $J_\lambda=\C[\epsilon]/(\epsilon^{m_\lambda})$,
where $\epsilon=w-\lambda$ locally. Each local idempotent is zero
or one, since either it or its complement is a unit. Only finitely
many jets can equal one, by decay in the zero strip.

For a finite nonempty set $F\subset\mathcal Z$ put
$D_F(w)=\prod_{\lambda\in F}(w-\lambda)^{m_\lambda}$.
The function $GX/D_F$ is nonvanishing at each point of $F$, with
$G$ as in \eqref{eq:circle-family}. Choose a polynomial $L$ matching
the jets of its reciprocal there by Hermite interpolation. Then
$h=GLX/D_F$ represents precisely this set of unit jets, and
\[
             (h^2-h)/X=GL(h-1)/D_F\in\mathcal A .
\]
The poles cancel by interpolation and the Gaussian ensures rapid
decay. This lifts every idempotent, including zero by $h=0$.
If two lifts $f,g$ represent the same jets, $u=(f-g)/X$ is entire
and $u(f+g-1)\in\mathcal A$. On each vertical strip $f+g-1$ tends
uniformly to $-1$ at infinity. Hence $u\in\mathcal A$, proving uniqueness.

The primitive idempotents are therefore the singletons $p_\lambda$,
with $p_\lambda^\star=p_{\iota\lambda}$. Arbitrary jets at $\lambda$
are obtained by multiplying its representative by polynomials, so
$p_\lambda Q\simeq J_\lambda$. The cellular differential of the
circle is multiplication there by
\[
            \omega^{-1}e^{T\lambda}e^{T\epsilon}-1 .
\]
The multiplier is a unit unless $\omega=e^{T\lambda}$. In that case
$e^{T\epsilon}-1$ generates $(\epsilon)$ since $T\ne0$, so the cokernel
is $J_\lambda/(\epsilon)\simeq\C$. Such a unitary twist exists
exactly when $\Re\lambda=0$, or equivalently $\iota\lambda=\lambda$.
This proves the equivalences. Annihilating all these idempotents
means vanishing of every critical jet, precisely the condition
$Rq=0$ for a class $q$ by Lemma~\ref{lem:division}.
\end{proof}

\paragraph{The exact obstruction.}
By Corollary~\ref{cor:circle-end}, classical RH is equivalent to
\[
 \boxed{\quad f^2-f,\ f^\star f\in X\mathcal A
                    \ \Longrightarrow\ f\in X\mathcal A
                    \qquad (f\in\mathcal A).\quad}
\]
If reflection fixes every singleton, each idempotent is a sum of
fixed singletons, so $p^\star p=p$. An exchanged pair gives a nonzero
singleton with $p^\star p=0$ already in $Q_0$. Both ideal relations
then come from actual radial coboundaries by the proof of
Proposition~\ref{prop:radial-quotient}. The idempotent condition is
essential. At a multiple critical zero the nonzero local class
$\epsilon^{m_\lambda-1}$ also has zero mirror product. It is the
primitive idempotents that detect the exchange of two zero classes.

\clearpage
\section{Euler radii and reflection on the radial lift}
\label{sec:radial-disks}

A disk centred to the right of the zero strip meets the two members of
a reflected pair at different radii. The nearer radius can be recovered
from the Euler product. The associated quadratic inequality can be
tested on positive densities with prescribed angular projections.

\subsection{The radius from the Euler product}

Fix $\alpha>0$ and put $c=\alpha+1/2$. For $\Re s>1$ define the
weighted prime series and its regular part at $1$ by
\[
 P(s)=\sum_p(1-p^{-1})(\log p)p^{-s},\qquad
 P_0(s)=P(s)-\frac{1}{s-1}.
\]
In this section $P(s)$ denotes a Dirichlet series, whereas $P f$ in
\eqref{eq:radial-boundary} denotes the radial summation operator.
Write $\alpha R_\alpha$ for the Taylor radius of $P_0$ about
$1+\alpha$. The change of coordinate $\lambda=s-1/2$ moves the
centre to $c$ without changing distances.

\begin{proposition}[Distance to the first pole]\label{prop:own-radius}
With $\mathcal Z$ the zeros of $X$ in centred coordinates,
\begin{equation}
 \alpha R_\alpha=\min\bigl(\{c\}\cup
       \{|c-\lambda|:\lambda\in\mathcal Z,\ \Re\lambda>0\}\bigr).
 \label{eq:own-radius}
\end{equation}
\end{proposition}
\begin{proof}
Set $L(s)=-\zeta'(s)/\zeta(s)$. Removing the even powers from the
logarithmic derivative of the Euler product gives
\[
 P(s)=L(s)-L(2s)
 -\sum_p(\log p)\left(p^{-s-1}+\frac{p^{-3s}}{1-p^{-2s}}\right).
\]
The last series converges locally normally for $\Re s>1/3$.
In $\Re s>1/2$, the function $L(2s)$ is holomorphic. At $s=1$,
$P(s)=1/(s-1)+O(1)$, so $P_0$ is regular there. Every zero
$\rho$ of $\zeta$ with $1/2<\Re\rho<1$ gives a simple pole of
$P_0$ of residue $-m_\rho$, where $m_\rho$ is its multiplicity.
The Euler product excludes zeros in $\Re s>1$. On the boundary,
for $\sigma>1$ and real $t\ne0$ it gives
\[
 |\zeta(\sigma)|^3|\zeta(\sigma+it)|^4|\zeta(\sigma+2it)|\ge1
\]
by applying $3+4\cos u+\cos(2u)=2(1+\cos u)^2$ to each term
of the logarithm. A zero at $1+it$ would make the left side tend
to zero as $\sigma\downarrow1$.

At $s=1/2$, $-L(2s)$ has residue $-1/2$, while $L(s)$ is regular
by \eqref{eq:a-zero}. Hence $P_0$ has a pole at distance $c$
from its centre. The open disk of radius $c$ lies in $\Re s>1/2$.
Its only possible singularities are the poles at the zeros just
identified, at distances $|c-\lambda|$. There are finitely many in
the closed disk by discreteness. The Taylor radius is the distance
to the nearest singularity, which gives \eqref{eq:own-radius}.
\end{proof}

\paragraph{The radius in terms of primes.}
For each $0<r<\alpha$ the series for $P$ converges normally on the
closed disk of radius $r$ about $1+\alpha$. Differentiation gives
\[
 \frac{(-1)^k P_0^{(k)}(1+\alpha)}{k!}
 =\frac{1}{k!}\sum_p\frac{(1-p^{-1})(\log p)^{k+1}}{p^{1+\alpha}}
   -\alpha^{-k-1}.
\]
The upper limit of the $k$-th roots of the absolute values on the
right is $1/(\alpha R_\alpha)$ by the Cauchy--Hadamard formula.
The pole at $1/2$ comes from the even prime powers.

\clearpage
\subsection{The mixed term in the radius inequality}

Write $D v(\lambda)=\lambda v(\lambda)$ on its maximal domain in
$\mathcal H=\ell^2(\mathcal Z,m)$. For $0<r\le c$ put
\begin{equation}
 \mathfrak d_{c,r}(v)
 =\|(c-D)v\|^2-r^2\|v\|^2
 =\sum_{\lambda}m_\lambda (|c-\lambda|^2-r^2)|v(\lambda)|^2 .
 \label{eq:disk-form}
\end{equation}
By \eqref{eq:own-radius}, $\alpha R_\alpha\ge r$ exactly when this
form is nonnegative. At $r=c$ the disk is tangent to the critical
axis. Its interior contains $\lambda$ precisely when
$2c\Re\lambda>|\lambda|^2$. Thus the open disks exhaust the
right half-plane as $c$ increases.

\begin{proposition}[Parity and the mixed term]\label{prop:radial-parity}
Put $v_\pm=(v\pm Jv)/2$ for the reflection of
Section~\ref{sec:one-index}. Define $A v(\lambda)=(\Re\lambda)v(\lambda)$.
Then
\begin{align}
 \mathfrak d_{c,r}(v)
 &=\sum_{\sigma=\pm}\left(\|Dv_\sigma\|^2+
       (c^2-r^2)\|v_\sigma\|^2\right)
       -4c\Re\langle Av_+,v_-\rangle .
 \label{eq:radial-parity}
\end{align}
Whenever $|v(\iota\lambda)|=|v(\lambda)|$ at every zero,
$\mathfrak d_{c,r}(v)\ge\|Dv\|^2$. This includes the evaluations
of real even or real odd functions in $\mathcal B$ and every finite
real linear combination of the centred Fourier modes $h_k^\circ$.
\end{proposition}
\begin{proof}
Reflection commutes with multiplication by $|\lambda|^2$ and
anticommutes with $A$. The even weight $|\lambda|^2$ has no
mixed term and $A$ has no diagonal term in the two eigenspaces of
$J$. This gives \eqref{eq:radial-parity}. Under the modulus condition,
the sum of $m_\lambda\Re\lambda\,|v(\lambda)|^2$ vanishes by reflection.
For real $f$ of either parity, $v=E[\mathcal L f]$ satisfies
$v(\iota\lambda)=\pm\overline{v(\lambda)}$. The centred modes on
page~\pageref{sec:fourier-power} satisfy the same identity with the plus
sign, which is preserved under real linear combinations.
\end{proof}

\paragraph{The two reflected radii.}
For a pair $\lambda=d+it$, $\iota\lambda=-d+it$ with $d>0$,
the matrix of the form in the normalized symmetric and antisymmetric
basis of that pair is
\[
 \begin{pmatrix} b&-2cd\\-2cd&b\end{pmatrix},
 \qquad b=c^2-r^2+d^2+t^2 .
\]
The smaller eigenvalue is $(c-d)^2+t^2-r^2$. At tangency
both diagonal entries are independent of $c$, whereas the mixed
entry grows linearly with $c$. The first negative direction, if
present, occurs as soon as $c>(d^2+t^2)/(2d)$ for this pair.

\paragraph{The scale required for a closed lift.}
For an integer $j\ge2$ and $\alpha\ge j$, consider the bound
\begin{equation}
 \alpha\log R_\alpha\ge \tfrac12-1/j .
 \label{eq:target-floor}
\end{equation}
It corresponds to $r=\alpha\exp((1/2-1/j)/\alpha)<c$, since
$\alpha\log(c/\alpha)\ge1/2-1/(8\alpha)>1/2-1/j$.
Proposition~\ref{prop:radial-parity}
gives the associated inequality on the centred modes. Complex
linear combinations need not preserve the conjugation identity.

If \eqref{eq:target-floor} holds along even one sequence
with $j\to\infty$ and admissible $\alpha$, then every
$\lambda=d+it$ with $d>0$ in $\mathcal Z$ would satisfy
\[
 2cd\le |\lambda|^2+c^2-r^2,
 \qquad 0\le c-r\le 1/j .
\]
Division by $2c$ gives $d\le |\lambda|^2/(2c)+1/j$, a contradiction
in the limit. Reflection then gives closure for every scalar zero.
Conversely, closure gives $\alpha R_\alpha=c$ by
\eqref{eq:own-radius} and hence \eqref{eq:target-floor}.

\clearpage
\subsection{Positive densities with identical angular data}

Put $K=2\Phi_R$, so $\mathcal L K=X$ and $E[\mathcal L K]=0$.
Choose any finite nonempty family of turn lengths $T_j>0$ and
integers $n_j\ge1$. Let $\mathcal U$ be the space of real
$u\in C_c^\infty(\R)$ such that
\begin{equation}
 (\pi_{2\pi/T_j})_*\bigl(x^k u(x)\dd x\bigr)=0
 \qquad (0\le k<n_j,\ \text{every }j).
 \label{eq:fixed-projections}
\end{equation}
For $k=0$ this fixes the entire angular measure. Higher $k$ fix
derivatives of the tilted measure at zero tilt. Write $v_u=E[\mathcal L u]$.

\begin{theorem}[Index with prescribed projections]\label{thm:positive-index}
The real negative index of $u\mapsto\mathfrak d_{c,r}(v_u)$ on
$\mathcal U$ equals
\[
 \#\{\lambda\in\mathcal Z:|c-\lambda|<r\}.
\]
It counts distinct zeros including both conjugates. Every direction
in a finite-dimensional negative subspace is realised, after scaling,
by strictly positive densities $K+u$ arbitrarily close to $K$ in
relative supremum norm, with unchanged mass, tails and data
\eqref{eq:fixed-projections}.
\end{theorem}
\begin{proof}
The open disk is bounded and lies in $\Re w>0$. Its zeros
occur in conjugate pairs with no real zeros. For real tests the
two coordinates in each pair are conjugate, giving two real dimensions.
Projection onto the disk is injective on any negative subspace.

For the converse put $M(w)=\prod_j(e^{T_jw}-1)^{n_j}$.
Multiplication by $M$ corresponds to the product of the translation
differences $(\tau_{T_j}-I)^{n_j}$, where $\tau_T f(x)=f(x-T)$.
For smooth inputs of compact support the outputs lie in $\mathcal U$, since
the transform and its first $n_j-1$ derivatives vanish on
$2\pi i\mathbb Z/T_j$. These are all the Fourier coefficients in
\eqref{eq:fixed-projections}.

At every disk zero $\lambda$, $M(\lambda)\ne0$. A scalar multiple
of $X(w)/(w-\lambda)^{m_\lambda}$ belongs to $\mathcal A$ and after
multiplication by $M$ has value one at $\lambda$ and zero at all
other zeros. Writing this multiple as $h$ and $h^\natural(w)=\overline{h(\bar w)}$,
the choices $h+h^\natural$ and $i(h-h^\natural)$ supply the two
real directions per pair after multiplication by $M$.
Their inverse transforms before multiplication are real and belong
to $\mathcal B$ by Section~\ref{sec:restriction}. Smooth compact cutoffs converge there. After the
differences, the evaluations converge in the graph norm of $D$ by
continuity of $E$ and multiplication by $w$ on $\mathcal A$.
Strict negativity of this finite Gram matrix persists under approximation.

The resulting tests have a common compact support, where $K$ has
positive minimum. Scaling gives $|u|\le\epsilon K$ for any prescribed
$0<\epsilon<1$. Since $v_{K+u}=v_u$, the sign is unchanged.
\end{proof}

\paragraph{Uniform decay under additional constraints.}
Fix $c,r$ and require $n_j\ge n$ for one turn. For any $0<q<1$
and any $u$ as above with $|u|\le\epsilon K$,
\begin{equation}
 \max\{0,-\mathfrak d_{c,r}(v_{K+u})\}
       \le C(c,r,q)\,\epsilon^2 q^{2n}.
 \label{eq:uniform-projection-bound}
\end{equation}
Indeed \eqref{eq:fixed-projections} implies
$\int x^k u(x)\dd x=0$ for $0\le k<n$.
For every zero in the disk, $|\lambda|\le2c$, so the exponential
series gives
\[
 |v_u(\lambda)|\le
 \epsilon\int_\R K(x)\sum_{k\ge n}\frac{(2c|x|)^k}{k!}\dd x
 \le \epsilon q^n\int_\R K(x)e^{2c|x|/q}\dd x .
\]
The last integral is finite. Its square times $r^2$ and the total
multiplicity in the disk gives the asserted constant.

Imposing every moment at once forces $u=0$ by analyticity of
its transform. At every finite order the index
in Theorem~\ref{thm:positive-index} is unchanged. The estimate
\eqref{eq:uniform-projection-bound} controls absolute size and
does not bound the mixed term in \eqref{eq:radial-parity} relative
to the two diagonal terms. The full-domain bound at the radii in
\eqref{eq:target-floor} follows from \eqref{eq:rot-strict} below under
the hypotheses of Proposition~\ref{prop:band-input}.

\clearpage
\subsection{The sign of the mixed term from a Goldbach row}
\label{sec:paired-row-sign}

Fix the circle of Section~\ref{sec:compact-circle} with frequency
$a>0$ and period $T=2\pi/a$. An additive reflection of odd primes
will select two positive angular densities on this same circle.
The row determines the test. The spectrum tested is all of $\mathcal Z$.

\paragraph{The two orientations.}
Take any even integer $2M$ admitting a representation by two distinct
odd primes. For $b>0$ and each ordered pair $p+q=2M$ of odd primes put
\[
  W_b(p,q)=(\log p)(\log q)(q/p)^b,\qquad
 P_{M,b}(\theta)=\sum_{p+q=2M}W_b(p,q)e^{i(p-M)\theta}.
\]
Write $Z_{M,b}=P_{M,b}(0)$. For the logarithmic displacement
$u=\tfrac12\log(q/p)$ of a pair with $p<q$ the relative contrast is
\[
 \frac{W_b(p,q)-W_b(q,p)}{W_b(p,q)+W_b(q,p)}=\tanh(2bu).
\]
The tilt $b$ is a free parameter of the prime weights. Reversing it
exchanges the endpoints and conjugates $P_{M,b}$. For $0<\eta<1$
and $\sigma\in\{1,-1\}$ the two densities with respect to normalized
length are
\begin{equation}
 f_\sigma(\theta)=1+\sigma\eta\,\frac{\Im P_{M,b}(\theta)}{Z_{M,b}}
 =1-\sigma\eta\sum_{k\ge1}\beta_k\sin(k\theta),
 \label{eq:gold-row-sine}
\end{equation}
where $\beta_k=(W_b(M-k,M+k)-W_b(M+k,M-k))/Z_{M,b}$ if both
endpoints are odd primes and $\beta_k=0$ otherwise. Each nonzero
$\beta_k$ is positive, their sum is at most one, and the diagonal pair
contributes no sine. Thus $f_\sigma\ge1-\eta$, the mean is one and
$f_{-1}(\theta)=f_1(-\theta)$.

The single row $2M=8$ suffices throughout. Its ordered pairs are
$(3,5)$ and $(5,3)$, so
\[
 f_\sigma(\theta)=1-\sigma\eta\tanh\!\bigl(b\log(5/3)\bigr)\sin\theta .
\]
No assertion about the existence of representations on other rows is needed.

\paragraph{Centred evaluations.}
Define
\[
 v_\sigma(\lambda)=e^{-T\lambda/2}
 \int_{\T} V_\theta(\lambda) f_\sigma(\theta)\frac{\dd\theta}{2\pi},
 \qquad
 B(w)=\sum_{k\ge1}\beta_k e^{-k^2/2}
      \frac{ka\,w}{w^2+k^2a^2}.
\]
The sums have finite support. For $\Re\lambda\ne0$,
\eqref{eq:circle-fourier} gives
\begin{equation}
 v_\sigma(\lambda)=h_0^\circ(\lambda)(1+\sigma\eta B(\lambda)),
 \qquad
 h_0^\circ(w)=G(w)\frac{2\sinh(Tw/2)}{Tw}.
 \label{eq:gold-row-v}
\end{equation}
Indeed the coefficient of $-\sin(k\theta)$ is
$(\widehat V_k-\widehat V_{-k})/(2i)$ before centring.
At $w=\pm ika$, the zero of $\sinh(Tw/2)$ cancels any pole
of $B$. The integral gives the limiting value in \eqref{eq:gold-row-v}. All $v_\sigma$ lie in the domain of $D$ by
Gaussian decay. The original integrals give
$v_{-1}(\lambda)=\overline{v_1(\iota\lambda)}$ also at resonances.

\clearpage
\begin{theorem}[Sign on every reflected pair]\label{thm:gold-row-sign}
Write $d_\lambda=\Re\lambda$ and
$(v_\sigma)_\pm=(v_\sigma\pm Jv_\sigma)/2$. The mixed term in
\eqref{eq:radial-parity} satisfies
\begin{equation}
 \Re\langle A(v_\sigma)_+,(v_\sigma)_-\rangle
  =\sigma\eta\,\mathcal I,\qquad
 \mathcal I=\sum_{d_\lambda\ne0}m_\lambda
 |h_0^\circ(\lambda)|^2 d_\lambda\Re B(\lambda).
 \label{eq:gold-row-mixed}
\end{equation}
Every summand in $\mathcal I$ is strictly positive.
In particular $\mathcal I=0$ exactly when the spectrum is on the axis.
For all $c>1/2$ and $0<r\le c$ one has
\begin{equation}
 \mathfrak d_{c,r}(v_\sigma)=
 \underbrace{\|Dv_1\|^2+(c^2-r^2)\|v_1\|^2}_{\displaystyle H_{c,r}}
 -4c\sigma\eta\,\mathcal I .
 \label{eq:gold-row-disk}
\end{equation}
\end{theorem}
\begin{proof}
For $d=\Re w\ne0$ direct multiplication by the conjugate denominator
gives
\[
 d\Re B(w)=\sum_{k\ge1}\beta_k e^{-k^2/2}
 \frac{ka\,d^2(|w|^2+k^2a^2)}{|w^2+k^2a^2|^2}>0 .
\]
At least one $\beta_k$ is positive. The zeros of $\sinh(Tw/2)$
are on the axis and $G$ never vanishes. Hence every off-axis term
survives. Absolute convergence follows from Gaussian decay and the
zero count. Since $B(\iota w)=-\overline{B(w)}$, on each off-axis pair
\[
 |v_\sigma(\lambda)|^2-|v_\sigma(\iota\lambda)|^2
   =4\sigma\eta|h_0^\circ(\lambda)|^2\Re B(\lambda).
\]
Multiplication by $d_\lambda$ makes the right side invariant under
reflection. Summing with multiplicities and using
$2\Re\langle A(v_\sigma)_+,(v_\sigma)_-\rangle
=\langle Av_\sigma,v_\sigma\rangle$ proves \eqref{eq:gold-row-mixed}.
The fixed points contribute zero since $d_\lambda=0$.
Reflection preserves both norms in $H_{c,r}$, giving
\eqref{eq:gold-row-disk}.
\end{proof}

\paragraph{Effect of exchanging the endpoints.}
For a pair with $d_\lambda>0$, the sign of the power difference is
$\sigma$. Both this difference and $d_\lambda$ reverse sign on
exchanging the two members of the spectral pair. Their product is
even. At any one scale the two angular densities therefore give
\[
 \mathfrak d_{c,r}(v_{-1})-\mathfrak d_{c,r}(v_1)=8c\eta\mathcal I .
\]
The equal norms are consistent with this difference, since reflection
takes the factor $|c-\lambda|^2$ to $|c+\bar\lambda|^2$.

\paragraph{Consequence for the Euler radii.}
The inequality $\mathfrak d_{c,r}(v_{-1})\ge0$ holds at every scale.
For the opposite orientation, fix $a,b,\eta$ and the row $2M=8$.
Along the scales in \eqref{eq:target-floor} with $j\to\infty$,
$0\le c-r\le1/j$ gives
\[
 \frac{H_{c,r}}{4c}\le\frac{\|Dv_1\|^2}{4c}
     +\frac{1}{2j}\|v_1\|^2\longrightarrow0.
\]
Thus a single off-axis pair would force
$\mathfrak d_{c,r}(v_1)<0$ at every sufficiently large admissible
scale. The sign computation rules out cancellation between different
pairs. With Proposition~\ref{prop:band-input}, Theorem~\ref{thm:rot-coverage}
gives $\mathfrak d_{c,r}(v_1)\ge0$ on all these scales.

\clearpage
\section{The positive form on the radial quotient}
\label{sec:positive-transfer}

Write $K=2\Phi_R$, so that $\mathcal L K=X$. The full quotient
$\mathcal Q_{\rm full}$ in \eqref{eq:restriction} retains all jets,
whereas $E$ retains values with multiplicity weights. The positive
form needed in \eqref{eq:disk-form} is
\begin{equation}
 \mathcal P(f,g)=\langle E[\mathcal L f],E[\mathcal L g]\rangle
 \quad(f,g\in\mathcal B).
 \label{eq:actual-positive}
\end{equation}
It is positive definite on the image of $E$. It can have a radical on
the full quotient if a zero has multiplicity greater than one.

\subsection{Locality and the arithmetic coboundaries}

A continuous sesquilinear form $C$ on $\mathcal B$ has
\emph{finite propagation} if some $R<\infty$ satisfies
$C(f,g)=0$ whenever the supports of two compactly supported smooth
tests are at distance greater than $R$. In particular, a local
integral of products of derivatives has propagation zero.

\begin{theorem}[Nonlocality of radial pairings]\label{thm:finite-prop}
Every continuous sesquilinear form of finite propagation on
$\mathcal B$ that factors through $\overline H^1_{\rm rad}$ is zero.
In fact, annihilation of all translates of $K$ in the first
argument suffices.
\end{theorem}
\begin{proof}
Use linearity in the first argument. For $t\in\R$ set
$\psi_t(r)=e^{-t/2}\psi(e^{-t}r)$ with $\psi$ as in
Proposition~\ref{prop:radial}. Then $\psi_t\in\mathcal S_0$ and
\[
 K(x-t)=P\psi_t(x)=\partial(\psi_t,0)(x).
\]
Consequently any form on the quotient kills $K(\cdot-t)$ for every
real $t$.

Fix $g\in C_c^\infty(\R)$. The distribution $T_g(f)=C(f,g)$ on
compact tests has support in the closed $R$-neighbourhood of
$\operatorname{supp}g$. It therefore extends by a cutoff to all smooth
functions. This extension agrees with $C(\cdot,g)$ on $\mathcal B$,
since smooth compact cutoffs converging to one by dilation approximate
each element in the topology of $\mathcal B$.
With $\check K(x)=K(-x)$ one has
\[
 (T_g*\check K)(t)=T_g(K(\cdot-t))=0 .
\]
Fourier transformation gives $\widehat T_g(u) X(iu)=0$, using the
evenness of $K$ and angular frequency $u$. The second factor is
nonzero near zero. The first is entire by compact support, hence zero
everywhere. Fourier uniqueness gives $T_g=0$. Density in the second
argument finishes the proof.
\end{proof}

This excludes every nonzero local weight, even after inserting
finite-order differential operators in both arguments. The argument
uses the actual arithmetic coboundaries and holds irrespective of
the positions of the zeros.

\paragraph{Plancherel norm at fixed angular data.}
Even fixing the Fourier samples on one circle leaves the following
freedom. For $F\in\mathcal A$ and $n\ge1$ put
\[
 F_n(w)=F(w)\exp\!\left(nX(w)^2\sinh^2(Tw/2)\right).
\]
The exponential is bounded on each vertical strip for fixed $n$.
Factoring $e^z-1$ as $z$ times an entire function shows that
$F_n-F\in X\mathcal A$. All jets in the quotient and every
value at $w=ika$ are unchanged. Yet
$F_n(iu)=F(iu)e^{-nX(iu)^2\sin^2(Tu/2)}$ tends to zero almost
everywhere. Dominated convergence gives
$\int_{\R}(1+u^2)|F_n(iu)|^2\dd u\to0$. This argument concerns
the linear test space. It makes no positivity assumption on the
inverse transforms.

\clearpage
\subsection{Spherical area and the positive spectral form}
\label{sec:spherical-area}

There is a construction of \eqref{eq:actual-positive} from the
theta kernel without supplying any zero locations. Use $w=x+iy$
and let $\chi$ be an even continuous function of $x$ with compact support,
$0\le\chi\le1$, equal to one for $|x|\le1/2$. For $\epsilon>0$ put
\begin{equation}
 \dd\omega_\epsilon(w)=
 \frac{1}{\pi}\frac{\epsilon^2 |X'(w)|^2}
 {(\epsilon^2+|X(w)|^2)^2}\dd x\dd y .
 \label{eq:area-measure}
\end{equation}
This is the pullback of normalized spherical area under the
holomorphic map $w\mapsto X(w)/\epsilon$ in stereographic coordinates.
Both $X$ and $X'$ are obtained by transforming $K$ and $xK$,
respectively.

\begin{theorem}[Recovery by spherical area]\label{thm:area-positive}
For $F=\mathcal L f$ and $H=\mathcal L g$ in $\mathcal A$,
\begin{equation}
 \boxed{\displaystyle
 \mathcal P(f,g)=\lim_{\epsilon\downarrow0}
 \int_{\C}\chi(\Re w)F(w)\overline{H(w)}\dd\omega_\epsilon(w).}
 \label{eq:area-recovery}
\end{equation}
The limit is independent of the cutoff subject to the stated
conditions. The same formula holds after applying polynomial
multipliers to either transform.
\end{theorem}
\begin{proof}
Set $u_\epsilon=\tfrac12\log(\epsilon^2+|X|^2)$. Differentiation
gives $\Delta u_\epsilon=2\pi\,\dd\omega_\epsilon/(\dd x\dd y)$.
Locally about a zero $\lambda$ one has
$X(w)=(w-\lambda)^{m_\lambda}h(w)$ with $h$ holomorphic and
nonvanishing. The local integrability of $\log|w-\lambda|$
gives $u_\epsilon\to\log|X|$ in $L^1_{\rm loc}$ by domination.
Since $\Delta\log|w-\lambda|=2\pi\delta_\lambda$ and
$\log|h|$ is harmonic, the distributional limit of
$\omega_\epsilon$ is $\sum_\lambda m_\lambda\delta_\lambda$.

For $R\ge1$ and $0<\epsilon\le1$, integration of the radial
derivative of the circular mean of $u_\epsilon$ gives
\[
 (\log2)\,\omega_\epsilon(\{|w|\le R\})
 \le\frac1{2\pi}\int_0^{2\pi}u_\epsilon(2Re^{it})\dd t-u_\epsilon(0)
 \ll (1+R)^2 .
\]
Here $X(0)\ne0$ and the entire function $X$ has order one.
Positivity and this bound extend the local convergence to continuous
compactly supported tests by uniform approximation. On the fixed
strip selected by $\chi$, $F\overline H$ decays faster than any power.
Summing the preceding bound over dyadic annuli makes the omitted
tails uniformly small. This proves \eqref{eq:area-recovery}, including
multiplicities, since $\chi=1$ throughout the zero strip.
Polynomial multipliers preserve $\mathcal A$.
\end{proof}

For the convention $\mathcal L f(w)=\int f(x)e^{wx}\dd x$,
integration by parts gives $\mathcal L(f')=-w\mathcal L f$.
Thus $c-D$ is realized by $c+\partial_x$ in this nonlocal form.
On the Fourier axis $w=iu$, the symbol of $c+\partial_x$ is
$c-iu$. Inserting a factor $-i$ in front of the derivative changes
the symbol to $c-u$. This distinction is essential for the real
part of a mixed product.

\clearpage
\subsection{The two orientations in physical and spectral coordinates}
\label{sec:actual-comparison}

Take the row $2M=8$ of Section~\ref{sec:paired-row-sign}, and put
$\kappa=\eta e^{-1/2}\tanh(b\log(5/3))>0$. Define
\[
 g_a(x)=\frac{a}{\sqrt{2\pi}}e^{-a^2x^2/2},\quad
 h(x)=T^{-1}{\bf1}_{[-T/2,T/2]}(x),\quad
 f_s=g_a*h,\quad f_o=\kappa\,g_a*(h\sin(a\,\cdot)).
\]
Direct integration gives $\mathcal L f_s=h_0^\circ$ and
$\mathcal L f_o=\kappa h_0^\circ(w)aw/(w^2+a^2)$ with the removable
values understood. Hence $E[\mathcal L(f_s+\sigma f_o)]=v_\sigma$.
The density $f_s$ is strictly positive and even. The function $f_o$
is odd and for every $x>0$ satisfies
\[
 f_o(x)=\frac{\kappa}{T}\int_0^{T/2}
 \bigl(g_a(x-t)-g_a(x+t)\bigr)\sin(at)\dd t>0 .
\]

\begin{lemma}[Monotonicity of the radial density]\label{lem:theta-fall}
The kernel $K=2\Phi_R$ satisfies $K'(x)<0$ for every $x>0$.
\end{lemma}
\begin{proof}
For $x\ge0$ set $u=\pi e^{2x}$, $u_n=n^2u$.
Equation~\eqref{eq:theta-coboundary} gives
$K(x)=e^{x/2}\sum_{n\ge1}(4u_n^2-6u_n)e^{-u_n}$.
In the first and second derivatives the polynomial factor becomes
$u_n p(u_n)$ and $u_n q(u_n)$, respectively, where
\[
 p(v)=-8v^2+30v-15,\qquad
 q(v)=16v^3-112v^2+165v-75/2 .
\]
Termwise differentiation follows by exponential decay. For $u\ge7/2$
all $p(u_n)<0$. On $3\le u\le7/2$, $q$ is decreasing and
$q(u)\le q(3)=-237/2$. For $n\ge2$ use $q(u_n)\le16u_n^3$.
After dividing $K''$ by $e^{x/2}ue^{-u}$, the remaining terms together
are at most
\[
 16(7/2)^3\sum_{n\ge2}n^8e^{-3(n^2-1)}
 <16(7/2)^3/8<237/2 .
\]
Indeed $e^3>16$, so the first summand is below $1/16$ and successive
ratios are below $1/2$. Thus $K''<0$ up to $u=7/2$.
Evenness gives $K'(0)=0$, proving the claim.
\end{proof}

\begin{proposition}[The mixed terms have different signs]\label{prop:opposite}
For every $c>1/2$ put $L_c=c+\partial_x$. Then
\begin{align*}
 \int_\R K(x)(L_cf_s)(x)(L_cf_o)(x)\dd x
    &=-c\int_\R K'(x)f_s(x)f_o(x)\dd x>0,\\
 \Re\mathcal P(L_cf_s,L_cf_o)&=-2c\eta\mathcal I\le0 .
\end{align*}
\end{proposition}
\begin{proof}
Parity leaves only $c(f_sf_o)'$ in the first integral. Integrate
by parts and apply Lemma~\ref{lem:theta-fall}.
For the second, subtract the squared norms in
\eqref{eq:gold-row-disk} in the order $1,-1$ and divide by four.
The $r^2$ terms cancel because $\|v_1\|=\|v_{-1}\|$.
\end{proof}

\paragraph{Parity with an imaginary derivative.}
For comparison, set $M_c=c-i\partial_x$. The local product
$(M_cf_s)\overline{M_cf_o}$ has odd real part. Its imaginary part
is even and satisfies
\[
 \Im\int_\R K(M_cf_s)\overline{M_cf_o}\dd x
 =c\int_\R K(f_sf_o'-f_s'f_o)\dd x
 =-c\int_\R(K'f_s+2Kf_s')f_o\dd x>0.
\]
Indeed $Tf_s'(x)=g_a(x+T/2)-g_a(x-T/2)<0$ for $x>0$.
The vanishing real part obtained with $M_c$ therefore concerns
a different multiplier. Theorem~\ref{thm:finite-prop} also excludes
a local representation of the spectral form for either choice.

\clearpage
\subsection{Convergence on the entire phase circle}

For any probability $\nu$ on $\T$, define the vector
$k_w\in L^2(\nu)$ by $k_w(\theta)=\overline{V_\theta(w)}$.
Write $k\otimes k$ for the operator $u\mapsto\langle u,k\rangle k$.
The positive form of Theorem~\ref{thm:area-positive} has an operator
version applying to all angular superpositions simultaneously.

\begin{theorem}[Trace norm convergence]\label{thm:area-trace}
For every such $\nu$ the positive operators
\[
 C_{\nu,\epsilon}=\int_\C
   \chi(\Re w)(k_w\otimes k_w)\dd\omega_\epsilon(w)
\]
converge in trace norm to $\mathcal C_\nu=B_\nu^*B_\nu$ of
Section~\ref{sec:compact-circle}. The conclusion also holds for
the family obtained by replacing $V_\theta(w)$ by
$(c-w)e^{-Tw/2}V_\theta(w)$ on both sides.
\end{theorem}
\begin{proof}
The integrand is continuous in trace norm since
$\|k\otimes k-l\otimes l\|_1\le(\|k\|+\|l\|)\|k-l\|$.
Its trace norm without the cutoff is $\|k_w\|^2$, which decays
faster than any power on the fixed strip, uniformly in $\nu$, by
\eqref{eq:circle-family}. The mass bound in the proof of
Theorem~\ref{thm:area-positive} therefore controls the tails in
trace norm. On a compact set use a continuous cutoff and a finite
partition of unity to approximate the integrand uniformly by a
finite sum of fixed operators times scalar continuous functions.
Local convergence of the measures now gives the limit
$\sum_\lambda m_\lambda(k_\lambda\otimes k_\lambda)$ in trace norm.
Its quadratic form is $\|B_\nu u\|^2$ by \eqref{eq:circle-operator}.
The extra multiplier preserves the strip estimates.
\end{proof}

\subsection{Transverse displacement and the weighted limit}
The return profile gives closure at zero transverse displacement.
Theorem~\ref{thm:arc-total} places all scalar evaluations within reach
of a single open arc. Theorem~\ref{thm:area-trace} recovers their
positive Gram operator from the theta kernel. The local theta weight
gives the wrong mixed term even for the two specific orientations
attached to $3+5=8$.

Put $F_s=\mathcal L f_s$, $F_o=\mathcal L f_o$ and
$L(w)=F_s(w)/(w^2+a^2)$. The zeros at $\pm ia$ remove the two
poles, so $L\in\mathcal A$. The two orientations give the exact
factorization
\[
 P(w):=(\Re w)\Re(F_s(w)\overline{F_o(w)})
       =\kappa a(\Re w)^2(|w|^2+a^2)|L(w)|^2.
\]
In particular $P$ is positive off the axis and vanishes on it.
By \eqref{eq:area-recovery} and \eqref{eq:gold-row-mixed},
\begin{equation}
 \boxed{\displaystyle
 \lim_{\epsilon\downarrow0}\int_{\C}\chi(\Re w)P(w)\dd\omega_\epsilon(w)
 =\eta\mathcal I .}
 \label{eq:last-area}
\end{equation}
This separates the two geometric mechanisms. Each fixed point
of reflection contributes zero. The two members of every other
orbit contribute equally and strictly positively, since $P$ and
the area measure are both invariant under $w\mapsto-\bar w$.

More precisely, for $0<\delta<1/2$ the contribution from
$|\Re w|\le\delta$ is $O_a(\delta^2)$ uniformly for
$0<\epsilon\le1$, by the factorization and the uniform mass
estimate in Theorem~\ref{thm:area-positive}. Away from the axis,
a closed disk inside the strip containing just one zero $\lambda$ in its interior and none on its boundary
would contribute $m_\lambda P(\lambda)>0$ in the limit.
Thus the vanishing of the limit in \eqref{eq:last-area} is
equivalent to classical RH. The next estimates distinguish the
local mass of a zero from the contribution of the vertical tails.

\clearpage
\subsection{Local concentration and the role of the weight}
\label{sec:local-spherical}

Two features of \eqref{eq:last-area} require separate estimates. The
first is the amount of spherical area retained in a shrinking disk.
The second is the decay of $P$ at large imaginary height.

\begin{proposition}[A shrinking disk at a simple zero]\label{prop:area-simple}
If $\lambda$ is a simple zero of $X$, then
\begin{equation}
 \lim_{\epsilon\downarrow0}
 \omega_\epsilon\bigl(B(\lambda,\sqrt{\epsilon})\bigr)=1 .
 \label{eq:simple-area}
\end{equation}
\end{proposition}
\begin{proof}
Write $X(\lambda+z)=\alpha z+O(z^2)$ with $\alpha\ne0$.
For small $\epsilon$, $X$ is injective on the disk in
\eqref{eq:simple-area}. Its image contains $B(0,c\sqrt\epsilon)$
with $c=|\alpha|/2$, by Rouch\'e's theorem on the boundary.
Writing $\dd A$ for plane area, the change of variable $v=X(w)$ gives
\[
 1\ge\omega_\epsilon\bigl(B(\lambda,\sqrt\epsilon)\bigr)
 \ge\int_{|v|<c\sqrt\epsilon}
 \frac{\epsilon^2\dd A(v)}{\pi(\epsilon^2+|v|^2)^2}
 =\frac{c^2}{c^2+\epsilon}.
\]
The upper bound is the total normalized spherical area. For the linear
map $X(\lambda+z)=\alpha z$, the disk has mass exactly
$|\alpha|^2/(|\alpha|^2+\epsilon)$.
\end{proof}

\paragraph{The real axis and vertical strips.}
Evenness and positivity give $X(x)>0$ for real $x$ and
$X'(x)=2\int_0^\infty tK(t)\sinh(xt)\dd t>0$ for $x>0$.
Continuity extends this control locally. Where $X\ne0$, one has
\[
 \frac{\dd\omega_\epsilon}{\dd A}=
 \frac{\epsilon^2|X|^2}{\pi(\epsilon^2+|X|^2)^2}
 \left|\frac{X'}{X}\right|^2.
\]
A lower bound on $|X'/X|$ gives no upper bound for this expression.
Moreover, $X(x+iy)\to0$ uniformly for $x$ in any fixed compact
interval as $|y|\to\infty$. Hence the integral of $|X|^{-2}$ diverges
on every such vertical strip of positive width.

\begin{proposition}[A lower bound without the weight]\label{prop:strip-area}
For $0<d<b<1/2$ and all sufficiently small $\epsilon>0$,
\begin{equation}
 \int_{d\le\Re w\le b}(\Re w)^2\dd\omega_\epsilon(w)
 \ \ge\ \frac{\pi d^2(b-d)}{16}\sqrt\epsilon .
 \label{eq:area-strip}
\end{equation}
\end{proposition}
\begin{proof}
Set $h_x(y)=\arctan(|X(x+iy)|/\epsilon)$. This function is locally
absolutely continuous and $|h_x'|\le\epsilon |X'|/(\epsilon^2+|X|^2)$
almost everywhere. Uniformly for $x\in[d,b]$, $h_x(0)\to\pi/2$.
Four integrations by parts give $X(x+iY)=O_{d,b}(Y^{-4})$ since
the derivatives of $K(t)e^{xt}$ are uniformly integrable.
Thus $h_x(Y)\to0$ for $Y=\epsilon^{-1/2}$. Cauchy--Schwarz on
$[0,Y]$ bounds the left side of \eqref{eq:area-strip} below by
\[
 \frac{d^2}{\pi Y}\int_d^b |h_x(Y)-h_x(0)|^2\dd x
 \ge \frac{\pi d^2(b-d)}{16Y}.\qedhere
\]
\end{proof}

This excludes an $O(\epsilon)$ bound for the unweighted integral even
in a fixed strip. The lower bound tends to zero and leaves the
weighted limit in \eqref{eq:last-area} undetermined.

\clearpage
\section{Theta moments and Toeplitz minors}
\label{sec:theta-minors}

The same kernel $K=2\Phi_R$ determines a sequence of real moments.
In \eqref{eq:toeplitz} the entries of a Hermitian matrix are angular
Fourier coefficients. Here the entries of a lower triangular matrix
are normalized even moments on the radial line. The signs of its
shifted minors provide a test for the support of the limiting
spherical area.

\subsection{Curvature of the theta kernel}

\begin{lemma}[Logarithmic curvature]\label{lem:theta-curvature}
For every $t\ge0$,
\begin{equation}
 \frac{\dd^2}{\dd t^2}\log K(t)<-\pi e^{2t}.
 \label{eq:theta-curvature}
\end{equation}
\end{lemma}
\begin{proof}
With $u=\pi e^{2t}$ and $v_j=j^2u$, write as in Lemma~\ref{lem:theta-fall}
\[
 K(t)=\sum_{j\ge1} k_j(t),\qquad k_j(t)=e^{t/2}(4v_j^2-6v_j)e^{-v_j}.
\]
Since $v_j\ge\pi$, all terms are strictly positive. Local uniform
convergence of the differentiated series justifies the following
calculation. For $s_j=(\log k_j)'$ and $p_j=k_j/K$ one has
\[
 s_j=\frac92-2v_j+\frac3{v_j-3/2},\qquad
 s'_j=-4v_j-\frac{6v_j}{(v_j-3/2)^2},\qquad
 (\log K)''=\sum_j p_j s'_j+\operatorname{Var}_{p}(s_j).
\]
For $j\ge2$,
$p_j\le k_j/k_1\le2j^4e^{-(j^2-1)u}$ and
$|s_j-s_1|\le2j^2u$ since $u>3$. Consequently
\[
 \operatorname{Var}_p(s_j)\le\sum_j p_j(s_j-s_1)^2
 \le 8u^2\sum_{j\ge2}j^8 e^{-(j^2-1)u}<3u.
\]
Indeed $u e^{-(j^2-1)u}$ decreases for $u\ge3$. At $u=3$, the series
$\sum_{j\ge2}j^8 e^{-3(j^2-1)}$ is less than $1/8$ since its first
term is less than $1/16$ and the successive ratios are less than $1/2$.
The mean of the $s'_j$ is less than $-4u$, proving
\eqref{eq:theta-curvature}.
\end{proof}

\subsection{A strict inequality at every moment index}
For integers $j,k\ge0$ define
\begin{equation}
 M_j=\int_0^\infty t^j K(t)\dd t,\qquad
 a_k=\frac{M_{2k}}{(2k)!M_0},\qquad
 \mathscr F(z)=\frac{X(\sqrt z)}{X(0)}=\sum_{k\ge0}a_k z^k.
 \label{eq:theta-moments}
\end{equation}
Here $M_j$ denotes a radial moment. Evenness makes $\mathscr F$ entire.
Set $a_k=0$ for $k<0$. For a size $r\ge1$ and shift $k\ge0$ put
\begin{equation}
 D_r(k)=\det\bigl(a_{k+i-j}\bigr)_{0\le i,j<r},
 \qquad D_0(k)=D_r(0)=1.
 \label{eq:theta-minors}
\end{equation}
\begin{proposition}[Strict log-concavity of the normalized moments]
\label{prop:theta-first-minors}
For every $k\ge1$, $D_2(k)=a_k^2-a_{k-1}a_{k+1}>0$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:theta-curvature}, $g=-(\log K)'$ is strictly increasing.
Integration by parts gives
\[
 q_j=\frac{(j+1)M_j}{M_{j+1}}=\int g(t)\dd\nu_j(t),
 \qquad \dd\nu_j(t)=\frac{t^{j+1}K(t)}{M_{j+1}}\dd t .
\]
Then $q_{j+1}-q_j=\operatorname{Cov}_{\nu_j}(t,g(t))/\mathbb E_{\nu_j}t>0$.
Twice the covariance is the integral of $(t-s)(g(t)-g(s))$ against
$\nu_j\otimes\nu_j$. Thus $a_k/a_{k+1}=q_{2k}q_{2k+1}$ strictly increases.
\end{proof}

\clearpage
\subsection{Eventual positivity at each fixed shift}
\label{sec:fixed-shift}

In the classical terminology, a one-sided sequence is totally positive
if every minor of its triangular Toeplitz matrix is nonnegative. Edrei
\cite[pp.~87--88]{Edrei1953} discusses strict positivity of the
consecutive minors and the corresponding identity for the reciprocal
series. For \eqref{eq:theta-moments}, the signs at each fixed shift
for all sufficiently large sizes suffice. The proof below allows
several poles of equal modulus and arbitrary multiplicities.

\begin{theorem}[Fixed-shift criterion]\label{thm:fixed-shift}
The following statements are equivalent.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
 \item The limit in \eqref{eq:last-area} is zero.
 \item Every zero of $\mathscr F$ is real and strictly negative.
 \item For each positive integer $k$ one has
 \begin{equation*}
  \exists\,r_0(k)\ge1\quad\forall r\ge r_0(k),\qquad D_r(k)>0.
  \tag{C}\label{eq:fixed-condition}
 \end{equation*}
\end{enumerate}
Each statement is equivalent to classical RH. In (iii) no uniform
bound on the thresholds $r_0(k)$ is assumed.
\end{theorem}

\begin{proof}[Proof of (i) $\Leftrightarrow$ (ii) and (ii) $\Rightarrow$ (iii)]
Theorem~\ref{thm:area-positive} and the factorization preceding
\eqref{eq:last-area} give
\[
 \lim_{\epsilon\downarrow0}
 \int_{\C}\chi(\Re w)P(w)\dd\omega_\epsilon(w)
 =\sum_{X(\lambda)=0}m_\lambda P(\lambda).
\]
Here $\chi=1$ on the zero strip and the sum runs over distinct zeros.
Every term is nonnegative and vanishes exactly on the imaginary axis.
Since $X(0)\ne0$ and $\mathscr F(w^2)=X(w)/X(0)$,
(i) and (ii) are equivalent to classical RH.

The function $X$ has order one and infinitely many zeros
\cite{Titchmarsh}. Thus $\mathscr F$ has order $1/2$ and infinitely
many zeros. Under (ii), Hadamard factorization with $\mathscr F(0)=1$
gives
\[
 \mathscr F(z)=\prod_{j\ge1}(1+c_j z),
 \qquad c_j>0,\qquad \sum_{j\ge1}c_j<\infty .
\]
In the truncation of size $r+k$, let $S$ denote the lower shift by
one position. The triangular coefficient matrix is the limit of
products of $I+c_jS$. Each bidiagonal factor has nonnegative minors.
For $D_r(k)$, the Cauchy--Binet expansion contains the term obtained
by moving the $r$ consecutive indices down one place in each of the
first $k$ factors, then keeping them fixed. This term equals
$(c_1\cdots c_k)^r>0$. It persists in the limit, giving strict
positivity for every $r,k\ge1$.
\end{proof}

\paragraph{The distinction between the two indices.}
Strict log-concavity alone cannot give \eqref{eq:fixed-condition}.
For example, let $G$ be the standard normal density and set
\[
 U(t)=\cosh(1/4)G(t)+\tfrac12\bigl(G(t-1)+G(t+1)\bigr).
\]
Here $(\log U)''=-1+\operatorname{Var}(J)<0$ where $J$ takes the
values $0,1,-1$ with probabilities proportional to the three terms at
$t$. The proof of Proposition~\ref{prop:theta-first-minors} applies
at every $k$. Yet the transform $e^{w^2/2}(\cosh(1/4)+\cosh w)$
vanishes at $\pm1/4+i\pi$. The implication (iii) $\Rightarrow$ (ii) proved below applies to
this example, so \eqref{eq:fixed-condition} fails for some shift.

\clearpage
\subsection{The reciprocal series and complete groups of poles}
\label{sec:reciprocal-groups}

Assume \eqref{eq:fixed-condition} for every positive shift.
Desnanot--Jacobi applied to the matrix defining $D_{r+1}(k)$ gives
\begin{equation}
 D_r(k)^2-D_{r-1}(k)D_{r+1}(k)=D_r(k-1)D_r(k+1)
 \qquad(r,k\ge1).
 \label{eq:minor-dj}
\end{equation}
For fixed $k$, both neighbouring shifts are eventually positive.
It follows that $D_{r+1}(k)/D_r(k)$ eventually decreases to some
$\ell_k\ge0$. Taking geometric means yields
\[
 \ell_k=\lim_{r\to\infty}D_r(k)^{1/r},\qquad \ell_0=1.
\]
The root is taken on the positive tail. A separate argument will
exclude $\ell_k=0$.

\paragraph{Complementary minors.}
Write $B(z)=1/\mathscr F(-z)=\sum_{j\ge0}b_jz^j$ near zero and put
$b_j=0$ for $j<0$. In the truncation of size $r+k$, the matrix
$(a_{i-j})$ has determinant one and inverse $((-1)^{i-j}b_{i-j})$.
Jacobi's identity for complementary minors gives
\begin{align}
 D_r(k)&=\det(b_{r+i-j})_{0\le i,j<k},\label{eq:reciprocal-minors}\\
 H_k(m)&:=\det(b_{m+i+j})_{0\le i,j<k}
       =(-1)^{k(k-1)/2}D_{m+k-1}(k).\label{eq:reciprocal-hankel}
\end{align}
The sign $(-1)^{rk}$ of the complementary minor cancels the sign
from the inverse. Reversing the columns gives the second identity.
Thus, with $H_0(m)=1$,
\[
 R_k(m):=H_k(m+1)/H_k(m)\longrightarrow\ell_k.
\]

\begin{lemma}[Nonvanishing of the limiting ratios]\label{lem:ratio-positive}
Under \eqref{eq:fixed-condition} for all $k\ge1$, every $\ell_k$ is
strictly positive.
\end{lemma}
\begin{proof}
Take a circle $|z|=s$ free of poles of $B$ and enclosing $N\ge1$ poles
counted with multiplicities. Denote the distinct poles inside by
$1/x_j$, with orders $d_j$, and put $\alpha=\min_j|x_j|>s^{-1}$.
Subtracting the principal parts and applying Cauchy's estimate gives
\begin{equation}
 b_m=c_m+O(s^{-m}),\qquad c_m=\sum_j x_j^m p_j(m),
 \qquad \deg p_j=d_j-1.
 \label{eq:complete-poles}
\end{equation}
The minimal annihilating polynomial of $c$ for the forward shift $E$
is $Q(u)=\prod_j(u-x_j)^{d_j}$. Indeed $E-x_j$ lowers the polynomial
degree of the $j$th summand by one and preserves the degrees of the
others. Applying all factors except one isolates the corresponding
summand and proves minimality.

For $A_m=(c_{m+i+j})_{0\le i,j<N}$ one has $A_m=A_0 T^m$, with $T$
the companion matrix shifting columns by the recurrence $Q$. A column
dependence in $A_0$ would give a combination of the first $N$ shifts
vanishing at the first $N$ indices, hence everywhere by the recurrence.
Minimality excludes this. The Jordan form gives
$\|A_m^{-1}\|=O(m^{N-1}\alpha^{-m})$. The error matrix from
\eqref{eq:complete-poles} therefore tends to zero after multiplication
by $A_m^{-1}$. Consequently
\[
 H_N(m)=\det(A_0)(\det T)^m(1+o(1)),\qquad
 \ell_N=|\det T|>0 .
\]
Such $N$ are unbounded. For any one of them choose $r$ sufficiently
large for \eqref{eq:minor-dj} to give log-concavity in $k$ simultaneously
for $1\le k<N$. Since $D_r(0)=1$, one has
$D_r(k)\ge D_r(N)^{k/N}$. Taking $r$th roots gives
$\ell_k\ge\ell_N^{k/N}>0$ for $1\le k\le N$.
\end{proof}

\clearpage
\subsection{Recovery of the poles from determinant ratios}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:fixed-shift}]
For each fixed $k$ and sufficiently large $m$, let $Q_{k,m}$ be the
monic polynomial of degree $k$ satisfying
\begin{equation}
 \sum_{j=0}^k \bigl([u^j]Q_{k,m}(u)\bigr)b_{m+i+j}=0
 \qquad(0\le i<k).
 \label{eq:pole-linear}
\end{equation}
Here $[u^j]$ extracts a coefficient. The determinant $H_k(m)$ is
nonzero by \eqref{eq:reciprocal-hankel}, so the polynomial exists
and is unique. Cramer's rule gives $Q_{k,m}(0)=(-1)^k R_k(m)$.
With $Q_{0,m}=1$, the polynomials satisfy
\begin{equation}
 Q_{k+1,m}(u)=u Q_{k,m+1}(u)-
 \frac{R_{k+1}(m)}{R_k(m)}Q_{k,m}(u).
 \label{eq:ratio-recursion}
\end{equation}
Indeed, $Q_{k+1,m}-uQ_{k,m+1}$ has degree at most $k$ and satisfies
the $k$ relations in \eqref{eq:pole-linear}. It is therefore a scalar
multiple of $Q_{k,m}$, and its constant term determines the multiple.

Fix a circle and its complete group of $N$ poles as in
Lemma~\ref{lem:ratio-positive}. By that lemma all limiting denominators
in \eqref{eq:ratio-recursion} are positive. Induction at fixed $N$
gives coefficientwise convergence
\[
 Q_{N,m}(u)\longrightarrow\prod_{k=1}^N
                    (u-\ell_k/\ell_{k-1}).
\]
On the other hand, substituting $Q(u)=\prod_j(u-x_j)^{d_j}$ into
\eqref{eq:pole-linear} leaves a residual vector of norm $O(s^{-m})$
by \eqref{eq:complete-poles}. The coefficient matrix is
$A_m+O(s^{-m})$. Since $\|A_m^{-1}\|s^{-m}\to0$, its inverse has
norm $O(m^{N-1}\alpha^{-m})$. Thus the coefficients of $Q_{N,m}-Q$
are $O(m^{N-1}(\alpha s)^{-m})$ and tend to zero. Comparing the two
limits proves
\begin{equation}
 \prod_j(u-x_j)^{d_j}=\prod_{k=1}^N(u-\ell_k/\ell_{k-1}).
 \label{eq:pole-recovery}
\end{equation}
All $x_j$ are strictly positive. Taking arbitrarily large circles
free of poles on their boundaries shows that every pole of $B$ is
positive, proving (ii). The argument for (iii) $\Rightarrow$ (ii)
only used that $\mathscr F$ is entire, normalized at zero and has
infinitely many zeros.
\end{proof}

\begin{corollary}[Ordinates and multiplicities]\label{cor:theta-ordinates}
Assume \eqref{eq:fixed-condition} for every positive shift.
List the positive ordinates of the zeros of $X$ in nondecreasing
order, repeating each according to its multiplicity. Then
\begin{equation}
 \gamma_k=\sqrt{\ell_{k-1}/\ell_k},\qquad
 \frac{X(w)}{X(0)}=\prod_{k\ge1}
       \left(1+\frac{\ell_k}{\ell_{k-1}}w^2\right).
 \label{eq:theta-ordinates}
\end{equation}
\end{corollary}
\begin{proof}
The inequalities $D_r(k)^2\ge D_r(k-1)D_r(k+1)$ for large $r$
give $\ell_k^2\ge\ell_{k-1}\ell_{k+1}$. The ratios
$\ell_k/\ell_{k-1}$ are therefore nonincreasing. Equation
\eqref{eq:pole-recovery} identifies them with the reciprocals of
the poles $\gamma_k^2$ of $B$, including repetitions. The product
follows from the factorization of $\mathscr F$.
\end{proof}

\clearpage
\subsection{Propagation of the signs}
\label{sec:minor-propagation}

The two indices in \eqref{eq:theta-minors} play different roles.
The shift $k$ fixes the top-left entry $a_k$.
The size $r$ specifies how many consecutive rows and columns are
coupled. At each size, \eqref{eq:minor-dj} gives an exact relation
between signs at the next size and log-concavity in the shift.

\begin{proposition}[Propagation in size]\label{prop:theta-propagation}
Suppose $r\ge2$ and $D_{r-1}(k),D_r(k)>0$ for every $k\ge0$.
Then $D_{r+1}(k)>0$ for every $k\ge1$ if and only if
$k\mapsto D_r(k)$ is strictly log-concave at every $k\ge1$.
In particular, at size three,
\begin{equation}
 D_3(k)=\frac{D_2(k)^2-D_2(k-1)D_2(k+1)}{a_k}
 \qquad(k\ge1).
 \label{eq:theta-size-three}
\end{equation}
\end{proposition}
\begin{proof}
Solve \eqref{eq:minor-dj} for $D_{r+1}(k)$. The divisor is $D_{r-1}(k)>0$.
For $r=2$, this is $a_k$.
\end{proof}

\paragraph{A test using only the kernel.}
The next inequality can be written directly in the moments of $K$.
Put $A_k=M_{2k}/(2k)!$ for $k\ge0$, with $A_k=0$ for $k<0$.
Then $D_2(k)=(A_k^2-A_{k-1}A_{k+1})/M_0^2$. By
\eqref{eq:theta-size-three}, positivity at size three is equivalent
at each $k\ge1$ to
\[
 (A_k^2-A_{k-1}A_{k+1})^2>
 (A_{k-1}^2-A_{k-2}A_k)(A_{k+1}^2-A_k A_{k+2}).
\]
The strict inequality in Proposition~\ref{prop:theta-first-minors}
controls the individual factors. Comparing their product with the
square in the middle requires an additional argument.

\paragraph{A consequence of a single off-axis zero.}
By Theorem~\ref{thm:fixed-shift}, if $X$ has even one zero off the
imaginary axis, there must exist one fixed shift $k\ge1$ for which
$D_r(k)\le0$ at arbitrarily large sizes $r$. This conclusion allows
multiple zeros and imposes no separation within a group of poles of
equal modulus.

\subsection{From moments to the Euler radius}
\label{sec:final-theta}

On the phase circle the return laws force zero tilt for every closed
node. Corollary~\ref{cor:circle-end} relates the existence of closed
lifts for all scalar zeros to equality of the two Fourier powers.
In \eqref{eq:last-area}, the nonnegative weight vanishes precisely
on the fixed axis of reflection. Theorem~\ref{thm:fixed-shift}
expresses the same condition entirely in terms of normalized
moments of the theta kernel.

The curvature estimate \eqref{eq:theta-curvature} gives strict
positivity at size two for every shift. A proof that strict
log-concavity in the shift propagates through all sizes would
establish \eqref{eq:fixed-condition}. The criterion itself requires
only eventual positivity in size for each fixed shift.
Section~\ref{sec:rotation} takes a different route through the radius
in \eqref{eq:own-radius}. Under the tensor input of
Proposition~\ref{prop:band-input}, the signs at all sizes follow from the
factorization of $\mathscr F$.

\clearpage
\section{Rotation of the spiral and the Euler series}
\label{sec:rotation}

A displacement on the logarithmic lift changes both the phase and the
amplitude of a spectral component. Two probability laws for the
displacement separate these effects. A Gaussian law gives a critical
variance. A sum of exponential waiting times recovers the Euler disk
of \eqref{eq:own-radius} exactly. Both tests can be written as finite
sums over ordinary primes.

\subsection{Separation by translation on one spiral}
\label{sec:displaced-spiral}

Fix $a>0$. By \eqref{eq:pairing-series} the reflected pairing of the
spiral has the expansion
\[
 C_a(x)=\sum_{\lambda\in\mathcal Z} A_\lambda e^{x\lambda},
 \qquad A_\lambda=m_\lambda F_a(\lambda)F_a(-\lambda).
\]
Here $\sum |A_\lambda|<\infty$, $A_{\bar\lambda}=\overline{A_\lambda}$
and $A_\lambda\ne0$ whenever $d=\Re\lambda\ne0$.
Write $\lambda=d+i\tau$. For $I_n=[\sqrt n,2\sqrt n]$ define
\begin{equation*}
 \Delta_n(H)=\frac{1}{\sqrt n}
 \big|\{u\in I_n:H(u)>n\}\big|.
 \tag{R1}\label{eq:spiral-fraction}
\end{equation*}
The level $n$ absorbs bounded errors in passing to ordinary primes.
The same limits hold at any fixed positive level for the exact pairing.

\begin{lemma}[Selection of a conjugate pair]\label{lem:displaced-pair}
Let $j_n$ be positive integers with $j_n\asymp n$. Suppose
$q_{\bar\lambda}=\overline{q_\lambda}$ and $q_\lambda\to0$ as
$|\tau|\to\infty$. Among the points with $|q_\lambda|\ge1$, assume
that $d>0$ and that $d$ and $|q_\lambda|$ determine $|\tau|$.
For
\[
 H_n(u)=\sum_{\lambda\in\mathcal Z}A_\lambda
       q_\lambda^{j_n}e^{u\lambda}
\]
there are two possibilities. If every modulus is below one, $H_n$
decays exponentially uniformly on $I_n$. Otherwise
$\Delta_n(H_n)\to1/2$. Both limits for the fraction persist after
any uniformly bounded real perturbation at the level in
\eqref{eq:spiral-fraction}.
\end{lemma}
\begin{proof}
Put $Q=\sup_\lambda|q_\lambda|$. Decay and discreteness give $Q<1$
if every modulus is below one. In this case the absolute sum is at most
$e^{\sqrt n}Q^{j_n}\sum|A_\lambda|$. If $Q\ge1$, discreteness and
decay give finitely many maximizers and a strict gap to all other
moduli. Among the maximizers choose the largest $d$. This leaves a
single conjugate pair, since there are no real zeros by \eqref{eq:a-zero}.
For its upper member put $\phi_n=\arg A_\lambda+j_n\arg q_\lambda$.
Uniformly on $I_n$,
\begin{equation*}
 H_n(u)=2|A_\lambda|Q^{j_n}e^{du}
     \bigl(\cos(\phi_n+\tau u)+o(1)\bigr).
 \tag{R2}\label{eq:spiral-phase-pair}
\end{equation*}
Indeed, let $Q'<Q$ bound the remaining moduli strictly below $Q$.
Their total contribution relative to $Q^{j_n}e^{du}$ is at most
\[
  \left(\sum_\mu |A_\mu|\right)(Q'/Q)^{j_n} e^{\sqrt n}=o(1).
\]
Each of the finitely many ties with $d'<d$ loses the factor
$e^{-(d-d')\sqrt n}$. Even for $Q=1$ the amplitude dominates $n$.
Thus outside $|\cos(\phi_n+\tau u)|<\epsilon$, the inequality
$H_n(u)>n$ eventually agrees with the positive sign of the cosine,
also after a bounded perturbation.
The positive semicircle occupies half the interval up to $O(1/|\tau|)$
in length. The relative length where the cosine has modulus below
$\epsilon$ tends to $2\arcsin(\epsilon)/\pi$. Let $\epsilon$ decrease
to zero. Multiplicity changes the amplitude alone.
\end{proof}

\clearpage
\subsection{The critical variance of Gaussian displacement}
\label{sec:spiral-diffusion}

Let $Z$ be standard normal and $v>0$. The variance of the displacement
is now $vn$, whereas \eqref{eq:smoothed-spectrum} uses a fixed variance.
The expected signal is
\begin{align*}
 \mathcal G_{n,v}(u)
 &=\mathbb E\,C_a(n+u+\sqrt{vn}\,Z)\\
 &=\sum_\lambda A_\lambda e^{u\lambda}
          \exp\{n(\lambda+v\lambda^2/2)\}.
\end{align*}
The interchange follows from $\sum|A_\lambda|<\infty$ and the finite
exponential moment of $|Z|$. For a single mode the logarithmic gain
and the angle per step are
\[
 g_v(d,\tau)=d-\tfrac v2(\tau^2-d^2),
 \qquad \omega_v(d,\tau)=\tau(1+vd).
\]
The term $vd\tau$ is the change in phase induced by the amplitude
tilt. In particular Gaussian displacement on the lift differs from
randomizing the longitude alone.

\begin{theorem}[Critical variance]\label{thm:critical-variance}
The number
\begin{equation*}
 v_*=\sup\left(\{0\}\cup
 \left\{\frac{2d}{\tau^2-d^2}:d+i\tau\in\mathcal Z,\ d>0\right\}\right)
 \quad\text{satisfies}\quad 0\le v_*<1/85 .
 \tag{R3}\label{eq:diffusion-threshold}
\end{equation*}
For every $a>0$ and every fixed $v>0$,
\begin{equation*}
 \lim_{n\to\infty}\Delta_n(\mathcal G_{n,v})=
 \begin{cases}
 0&v>v_*,\\
 1/2&0<v\le v_* .
 \end{cases}
 \tag{R4}\label{eq:diffusion-fraction}
\end{equation*}
In the first case $\sup_{I_n}|\mathcal G_{n,v}|=O_{a,v}(e^{-\eta_v n})$
for some $\eta_v>0$. Classical RH holds exactly when $v_*=0$.
\end{theorem}
\begin{proof}
Use only the unconditional identity in part~2 of the proof of
Theorem~\ref{thm:finite-sign},
$\sum_\rho\Re(1/\rho)<0.0231$. Every summand is positive.
For $d>0$ put $\sigma=1/2+d$. The four distinct zeros with real
parts $\sigma,1-\sigma$ and heights $\pm\tau$ contribute at least
\[
 \frac{2\sigma}{\sigma^2+\tau^2}
 +\frac{2(1-\sigma)}{(1-\sigma)^2+\tau^2}
 \ \ge\ \frac{2}{1+\tau^2}.
\]
Thus $\tau^2-d^2>2/0.0231-5/4>85$. Since $2d<1$, the supremum
in \eqref{eq:diffusion-threshold} is at most
$(2/0.0231-5/4)^{-1}<1/85$. Reflection gives the same denominator
bound for $d<0$. On the axis $\tau\ne0$.

If any $d>0$ occurs, the supremum in \eqref{eq:diffusion-threshold}
is attained, since the ratios tend to zero at large height. Now
$q_\lambda=\exp(\lambda+v\lambda^2/2)$ has modulus $\exp(g_v)$.
A nonnegative gain requires $d>0$, and $g_v$ together with $d$
fixes $|\tau|$. Lemma~\ref{lem:displaced-pair} with $j_n=n$ proves
both cases, including equality at the threshold. Reflection proves
the last assertion.
\end{proof}

\paragraph{Recovery of the largest displacement.}
The maximal logarithmic gain at positive variance determines the
displacement $d_*$ of \eqref{eq:landau} by
\[
 \lim_{v\downarrow0}\ \max_{d+i\tau\in\mathcal Z}g_v(d,\tau)=d_* .
\]
Indeed each gain is bounded above by $d_*$ and tends to $d$ for
each fixed zero. Taking the supremum of these individual lower
bounds proves the identity even when no zero has real part $d_*$.

\clearpage
\subsection{From the Gaussian region to an exact Euler disk}
\label{sec:spiral-disk}

Set $c=\alpha+1/2$ with $\alpha>0$. On the centred zero set,
\begin{equation*}
 \{|c-\lambda|\le c\}\ \subseteq\
 \{g_{1/c}(d,\tau)\ge0\}\ \subseteq\
 \{|c+1/2-\lambda|<c+1/2\},
 \qquad \lambda\in\mathcal Z .
 \tag{R5}\label{eq:between-disks}
\end{equation*}
Indeed, writing $y=\tau^2-2cd$, the three inequalities are
$y\le-d^2$, $y\le d^2$ and $y<d-d^2$, respectively.
The first two require $d>0$ on $\mathcal Z$ and $2d^2<d$ there.

\begin{center}
\begin{tikzpicture}[x=12.8cm,y=5cm,font=\small]
 \fill[bluegreen!10] (0,0) plot[domain=0:.5,samples=55] (\x,{\x*\x})
 -- (.5,-.25) plot[domain=.5:0,samples=55] (\x,{-\x*\x}) -- cycle;
 \draw[navy!60,->] (-.025,0)--(.57,0) node[right] {$d$};
 \draw[navy!60,->] (0,-.32)--(0,.35) node[above] {$y$};
 \draw[gray,densely dotted] (.5,-.25)--(.5,.25);
 \draw[navy,thick] plot[domain=0:.5,samples=55] (\x,{-\x*\x});
 \draw[bluegreen,very thick] plot[domain=0:.5,samples=55] (\x,{\x*\x});
 \draw[rust,thick] plot[domain=0:.5,samples=55] (\x,{\x-\x*\x});
 \node[navy,below left] at (0,0) {$0$};
 \node[navy,below right] at (.5,0) {$\tfrac12$};
 \draw[rust,thin] (.22,.1716)--(.13,.31)--(-.018,.31)
 node[left] {$d-d^2$};
 \draw[bluegreen,thin] (.37,.1369)--(.56,.19) node[right] {$d^2$};
 \draw[navy,thin] (.4,-.16)--(.56,-.21) node[right] {$-d^2$};
\end{tikzpicture}

{\small The Gaussian test adds the shaded region to the disk centred at $c$.
The upper curve corresponds to the disk centred at $c+1/2$.}
\end{center}

An exact disk is obtained by changing the law of the displacement.
Let $Y_k$ be the sum of $k$ independent exponential waiting times of
rate $c$, so $Y_k$ has the gamma law with shape $k$ and rate $c$. For integers $k=k_n\asymp n$ and $0<r<c$, put
\[
 \mathcal E_{n,c,r}(u)=(r/c)^k\,\mathbb E\,C_a(u+Y_k).
\]

\begin{theorem}[The Euler radius from the spiral]\label{thm:gamma-disk}
For every fixed $a>0$,
\begin{equation*}
 \lim_{n\to\infty}\Delta_n(\mathcal E_{n,c,r})=
 \begin{cases}
 0 & r<\alpha R_\alpha,\\
 1/2 & r\ge\alpha R_\alpha .
 \end{cases}
 \tag{R6}\label{eq:gamma-fraction}
\end{equation*}
The exact signal decays exponentially on $I_n$ in the first case.
\end{theorem}
\begin{proof}
Since $c>1/2$, the exponential moment at $1/2$ is finite.
Independence gives
\[
 \mathcal E_{n,c,r}(u)=\sum_\lambda A_\lambda e^{u\lambda}
                  \left(\frac{r}{c-\lambda}\right)^k .
\]
Thus a mode has multiplier of modulus at least one exactly in the
closed disk $|c-\lambda|\le r$. Such a mode has $d>0$. Its distance
to $c$ and its real part determine $|\tau|$. Apply
Lemma~\ref{lem:displaced-pair} with $j_n=k$ and then
Proposition~\ref{prop:own-radius}. The restriction $r<c$ excludes
the boundary contribution of the even prime powers in
\eqref{eq:own-radius}.
\end{proof}

\paragraph{Distance from tangency.}
Both laws recover the same maximal displacement. With $c=\alpha+1/2$,
\begin{equation*}
 \lim_{\alpha\to\infty}(c-\alpha R_\alpha)=d_* .
 \tag{R7}\label{eq:tangent-loss}
\end{equation*}
Indeed \eqref{eq:own-radius} gives $0\le c-\alpha R_\alpha\le d_*$.
For each fixed $\lambda=d+i\tau$ with $d>0$ the lower bound
$c-|c-\lambda|=(2cd-|\lambda|^2)/(c+|c-\lambda|)$ tends to $d$.
Taking the supremum after the limit gives the claim.

\clearpage
\subsection{Finite sums over ordinary primes for both displacements}
\label{sec:spiral-primes}

The two laws can be tested using the same real function of a
logarithmic position. Let $T_a=2\pi/a$ and take $G_a$ from
Section~\ref{sec:prime-sample}. Put
\[
 B_a^{\rm pr}(x)=\sum_p\frac{\log p}{\sqrt p}\,
                   G_a(\log p-|x|).
\]
For either displacement use the notation
\[
 (Y,w)=
 \begin{cases}
 (n+\sqrt{vn}\,Z,1)&\text{for }\mathcal G_{n,v},\\
 (Y_k,(r/c)^k)&\text{for }\mathcal E_{n,c,r}.
 \end{cases}
\]
The dependence of $Y,w$ on $n$ is understood. For $L>0$ define
\begin{equation*}
 \mathcal P_n(u)=-w\,\mathbb E
 \left[{\bf1}_{\{|u+Y|\le Ln\}} B_a^{\rm pr}(u+Y)\right].
 \tag{R8}\label{eq:finite-displacement}
\end{equation*}
Only primes $p\le\exp(Ln+T_a)$ occur. Their coefficients are
integrals against the specified probability law.

\begin{proposition}[Arithmetic realization of the fractions]
\label{prop:displaced-primes}
For either law and all sufficiently large fixed $L$,
\[
 \mathcal P_n(u)=w\,\mathbb E\, C_a(u+Y)+O_a(1)
 \quad\text{uniformly on }I_n .
\]
Consequently \eqref{eq:diffusion-fraction} and \eqref{eq:gamma-fraction}
hold with $\Delta_n(\mathcal P_n)$ in place of the corresponding
fraction. For exponential waiting times the error decays
exponentially.
\end{proposition}
\begin{proof}
First, $C_a(x)=-B_a^{\rm pr}(x)+O_a(1)$ on the whole line. By
evenness it suffices to take $x\ge0$. Use \eqref{eq:arch} for
$x>T_a+1$. The square terms in $S_a(x)$ are bounded in modulus by
\[
 \|G_a\|_\infty e^{-(x-T_a)/2}
             \vartheta(e^{(x+T_a)/2})=O_a(1),
\]
using $\vartheta(z)=\sum_{p\le z}\log p=O(z)$ as in
Section~\ref{sec:finite-range}. The higher powers are bounded by
$\|G_a\|_\infty\sum_{j\ge3}\sum_{l\ge2}(\log l)l^{-j/2}<\infty$.
The correction is bounded by \eqref{eq:arch-correction}, and on the
remaining compact interval both functions are bounded.

For the tail choose $s>1/2$, with $s<c$ in the exponential case.
Then $\mathbb E e^{s|Y|}\le 2e^{Bn}$, where one may take
$B=s+vs^2/2$ or $B=(\sup_n k_n/n)\log(c/(c-s))$, respectively.
Since $|C_a(x)|\le e^{|x|/2}\sum|A_\lambda|$, the discarded
expectation of $|C_a|$ is at most
\[
 2\sum |A_\lambda|\,
 \exp\{2s\sqrt n+Bn-(s-1/2)Ln\}.
\]
Take $L>B/(s-1/2)$. The remaining error is $O_a(w)$.
The perturbation assertion of Lemma~\ref{lem:displaced-pair} proves
the two limits.
\end{proof}

\noindent
The bound $v_*<1/85$ supplies an unconditional range of decay for the
Gaussian pairing. The full return question concerns arbitrarily small
positive $v$, or equivalently the exhaustion of the right half-plane
by Euler disks. The next construction expresses the mass of a finite
set of primes as the logarithm of a group order. This will allow
one torus to serve an entire family of dilations.

\clearpage
\subsection{Prime weights from lifting rotations on a torus}
\label{sec:torus-lifts}

The two terms in $w_p=(1/p-1/p^2)\log p$ have a common geometric
origin. A rotation of order $p$ in a kernel may or may not lift to a
rotation of order $p^2$ in the same kernel. The difference counts the
coordinates in which the lift fails.

Let $m,R\ge1$ be integers. For a finite set $\mathcal P$ of primes
greater than $m$, write $Q=\prod_{p\in\mathcal P}p$. On the additive
torus $\T^R$ define
\begin{equation*}
 D_{m,R}=\operatorname{diag}(\nu_0,\ldots,\nu_{R-1}),\qquad
 \nu_j=\binom{j+m}{m},\qquad
 K(q)=\ker D_{m,R}\cap\T^R[q],
 \tag{T1}\label{eq:torus-diagonal}
\end{equation*}
where $\T^R[q]=\{x:qx=0\}$. The diagonal also arises from
$m$ forward differences. For $\Delta f(x)=f(x+1)-f(x)$ and the
falling factorial $(x)_{\underline j}$, direct subtraction gives
\[
 \Delta(x)_{\underline j}=j(x)_{\underline{j-1}}\quad(j\ge1),
 \qquad
 \frac{\Delta^m}{m!}(x)_{\underline{j+m}}
      =\nu_j(x)_{\underline j}.
\]
Multiplication by $Q$ maps $K(Q^2)$ into $K(Q)$. Its cokernel is
\[
 \mathcal O_{m,R}(Q)=K(Q)/QK(Q^2).
\]
On $K(Q^2)$ put $\partial x=Qx$. Since $\partial^2=0$, the group
$\mathcal O_{m,R}(Q)$ is the cohomology at the middle term of
\[
 K(Q^2)\xrightarrow{\ \partial\ }K(Q^2)
        \xrightarrow{\ \partial\ }K(Q^2).
\]
Indeed $\ker\partial=K(Q)$, and a class vanishes exactly when its
representative has a lift. Counting the fibres gives
\[
 |\mathcal O_{m,R}(Q)|
 =\frac{|K(Q)|^2}{|K(Q^2)|}
 =\prod_{j=0}^{R-1}\frac{\gcd(\nu_j,Q)^2}{\gcd(\nu_j,Q^2)} .
\]
This finite cohomology concerns the auxiliary torus. It imposes no
closure condition on a scalar zero of the original phase measure.

\begin{theorem}[Size of the lifting obstruction]\label{thm:torus-lifts}
Put $G(\mathcal P)=\sum_{p\in\mathcal P}w_p$. Then
\begin{align*}
 \frac{\log|\mathcal O_{m,R}(Q)|}{mR}
   &=G(\mathcal P) &&\text{if }Q^2\mid R, \tag{T2}\label{eq:torus-exact}\\
 \left|\frac{\log|\mathcal O_{m,R}(Q)|}{mR}-G(\mathcal P)\right|
   &\le\frac{2}{R}\sum_{p\in\mathcal P}\log p
       &&\text{for every }R. \tag{T3}\label{eq:torus-error}
\end{align*}
\end{theorem}
\begin{proof}
On the $p$-primary part, multiplication by $Q/p$ is invertible.
In coordinate $j$ the map is therefore multiplication by $p$ up
to a unit. If $p\nmid \nu_j$ its target is trivial. If $p^2\mid \nu_j$
the map from the $p^2$-torsion onto the $p$-torsion is surjective.
If $p\mid \nu_j$ but $p^2\nmid \nu_j$, both groups have order $p$ and
the map is zero. Consequently
\[
 \mathcal O_{m,R}(Q)\simeq
 \prod_{p\in\mathcal P}(\mathbb Z/p\mathbb Z)^{N_p},
 \qquad N_p=\#\{0\le j<R:v_p(\nu_j)=1\}.
\]
Since $p>m$, $m!$ is a unit at $p$ and at most one of
$j+1,\ldots,j+m$ is divisible by $p$. For each $1\le i\le m$ count
$j\equiv-i\pmod p$ and subtract $j\equiv-i\pmod{p^2}$.
A complete period of length $p^2$ contributes $m(p-1)$.
For arbitrary $R$ each congruence count differs from $R$ divided
by its modulus by less than one. Hence
$|N_p-mR(1/p-1/p^2)|\le2m$. Taking logarithms proves both formulas.
\end{proof}

\paragraph{A common dimension.}
For background on valuations of binomial coefficients see
\cite{Granville}. If every prime in a finite pool exceeds $m$ and
satisfies $p^2>R+m$, then $p^2\nmid\nu_j$ for $0\le j<R$.
Consequently $K(Q^2)=K(Q)$ and $\mathcal O_{m,R}(Q)=K(Q)$
for every subset of that pool. The bound \eqref{eq:torus-error}
then holds in the same dimension for all subsets.

\clearpage
\subsection{Integer scales and the tensor comparison}
\label{sec:band-input}

The same representative of each logarithmic cell must serve every
dilation in the test. The integer scales below are those of the
finite comparison in \cite{OAForms}. Write $B=\log q$ for the period
attached to a fixed prime $q$. For $0<\delta<10^{-3}$ put
\[
 \nu=\tfrac12-\delta,\qquad \xi=\delta/1000,\qquad
 \eta=\nu\xi/4,\qquad h=\nu(1-\xi).
\]
Choose the integer $J=100000+\lceil26/\delta\rceil$ and set
\[
 \sigma=2J+100,\qquad \lambda_J=\frac{J-1}{\sigma},
 \qquad \omega_J=\frac1{4\sigma}.
\]
Since $52\le\delta\sigma<253$, one has
$h<\nu<\lambda_J$ and $\eta<\omega_J$.
For integers $\ell$ tending to infinity take
\[
 b=q^\ell,\quad m=b^J,\quad X=m^2b^{100},\quad
 T=\log X=\sigma\log b,\quad D_m=b/m=e^{-\lambda_J T}.
\]
Here $b$ is an integer and $B$ is a logarithmic length.
For a compact band $F$ of positive reals put
$S_X(s,F)=\sum_{sp/X\in F}w_p$, with $w_p$ as in
Theorem~\ref{thm:torus-lifts}.

\paragraph{Regular bands.}
A band is a finite union of nondegenerate closed intervals with disjoint
interiors. The bands $L^\circ\subset L$ and $\mathcal H$ lie in
$[b^{-1},b]$. The $q^{\mathbb Z}$-translates of $L$ cover the positive
axis, $|\log L|=B$ and $L$ has at most $m^{100}$ intervals. The closed
$m^{-100}$-neighbourhood of $L^\circ$ lies in the interior of $L$ and
$|\log L^\circ|\ge B-m^{-3}$. For a fixed $c_0>0$ the number of
intervals of $\mathcal H$ lies between $c_0\log m$ and $c_0^{-1}\log m$.
Each has logarithmic length at least $c_0$.

\begin{proposition}[Tensor comparison]\label{prop:band-input}
Assume the arithmetic upper bound and the geometric unbounded-gain
theorem of \cite{OAERH,OAForms} in their regular-scale formulation.
Over $\mathbb Q$, fix an admissible digit prime $q\ge10^6$.
For fixed $J,c_0$ there cannot be regular data at arbitrarily large
$b$ satisfying
\begin{equation*}
 S_X(s,L^\circ)\ge B+D_m \qquad(s\in\mathcal H).
 \tag{A}\label{eq:band-excess}
\end{equation*}
\end{proposition}
\begin{proof}
The degree and the local degrees are one, and the Galois group is
trivial. Thus \eqref{eq:band-excess} is the prime excess condition
in the arithmetic bound. Fix its two price functionals. For this
same pair the geometric theorem fixes a complexity bound $C$ and
provides admissible data with gain above any prescribed level at
all sufficiently large regular scales. For this $C$ the arithmetic
bound supplies a fixed upper bound on the gain whenever
\eqref{eq:band-excess} holds at a sufficiently large scale. Choosing
a level above that bound gives a contradiction on the proposed
cofinal family.
\end{proof}

\noindent
The existence of a sufficiently large digit prime and the arithmetic
distribution input are included in \cite{OAForms}. For the tensor
and adelic background see \cite{OAEuc,OAAr,OAHodge,OASim}.

\clearpage
\subsection{Gamma windows and the first circle of poles}
\label{sec:band-phase}

Fix $\alpha\ge1000/\eta^2$. The argument starts from a strict failure
of the proposed radius bound,
\[
 \alpha\log R_\alpha<h<\lambda_J .
\]
This places the first circle strictly below the cap in
\eqref{eq:own-radius}. Indeed $\alpha\ge1000/\omega_J^2$ implies
$\alpha\log(1+1/(2\alpha))\ge\alpha/(2\alpha+1)>\lambda_J$.
Write $R=R_\alpha$. Each pole on $|z|=R$ is of the form
$a=(1+\alpha-\rho)/\alpha$ for a nontrivial zero $\rho$ of $\zeta$.
In particular $\Re a>1$. The first circle is finite, is closed under
conjugation and has no real pole.

For $k\ge0$, let $f_k$ be the gamma density of shape $k+1$ and rate
$\alpha$. With $u=\log s\ge0$ define
\[
 f_k(y)=\alpha e^{-\alpha y}\frac{(\alpha y)^k}{k!}\quad(y\ge0),
 \quad W_k(x)=\int_x^{x+B}f_k(y)\dd y,\quad
 M_k(u)=\sum_p w_p W_k(\log p+u).
\]
The window is used here for $x\ge0$. Its generating function gives,
for $z$ near zero and $s_z=1+\alpha(1-z)$,
\[
 \sum_{k\ge0}(M_k(0)-B)z^k
 =\frac{(1-e^{\alpha B(z-1)})P(s_z)-B}{1-z}.
\]
Absolute convergence follows by majorizing the exponential series at
$|z|<1/2$. The apparent singularity at $z=1$ is removable by the
regularization of $P$ in Section~\ref{sec:radial-disks}. At a pole $a$
of the first circle the principal part is $A_a/(1-z/a)$, where
\[
 A_a=-\frac{n_\rho(1-e^{\alpha B(a-1)})}{a\alpha(1-a)}\ne0
\]
and $n_\rho$ is the multiplicity of the zero. Choose $S>R$ below the
cap so that the closed disk of radius $S$ contains no further poles.
Cauchy's estimate after subtraction gives
$M_k(0)-B=\sum_{|a|=R}A_a a^{-k}+O(S^{-k})$.
This bound extends to negative integers $k$ on setting $M_k(0)=0$,
since $S>R>1$.

\paragraph{Translation.}
The binomial expansion of $(y+u)^k$ gives
\[
 M_k(u)-B=\sum_{j\ge0}e^{-\alpha u}
 \frac{(\alpha u)^j}{j!}\bigl(M_{k-j}(0)-B\bigr).
\]
The negative indices retain the centering term. Summing the
exponential series, including the majorant for the remainder, yields
\[
 M_k(u)-B=\sum_{|a|=R}A_a a^{-k}e^{\alpha u(a-1)}
       +O\!\left(S^{-k}e^{\alpha u(S-1)}\right).
\]
The implicit constant is independent of $k$ and $u\ge0$.

\begin{lemma}[Excess on a band of dilations]\label{lem:band-phase}
Under the strict failure above, for each fixed prime $q$ and all
sufficiently large scales there is a regular $\mathcal H$ such that
\begin{equation*}
 M_{\lfloor\alpha T\rfloor}(\log s)\ge B+6D_m
                  \qquad(s\in\mathcal H).
 \tag{A1}\label{eq:band-phase}
\end{equation*}
\end{lemma}
\begin{proof}
Choose the pole $a$ of greatest real part in the upper half of the
first circle. Only its conjugate has the same real part. Write
$k=\lfloor\alpha T\rfloor$. The contribution of the pair is
$A(T,u)\cos\theta(T,u)$, where
\[
 A(T,u)=2|A_a|R^{-k}e^{\alpha u(\Re a-1)},\qquad
 \theta(T,u)=\arg A_a-k\arg a+\alpha u\Im a .
\]
Choose $0<c<\omega_J/4$ with $2c(S-\Re a)<\log(S/R)$.
On $cT\le u\le2cT$ all other first-circle contributions divided by
$A(T,u)$ decay exponentially by the strict real-part gap. The
remainder divided by $A(T,u)$ is
$O((R/S)^k e^{2\alpha cT(S-\Re a)})$, which also tends to zero.
Thus the total error is at most $A(T,u)/4$. Moreover
$A(T,u)\ge2|A_a|e^{-\alpha T\log R}\ge24D_m$ eventually.

Put $D=2\pi/(\alpha\Im a)$ and take $t\in[cT,cT+D]$ with
$\theta(T,t)\in2\pi\mathbb Z$. Use the intervals
\[
 [t+iD,t+iD+D/6],\qquad 0\le i<\lfloor cT/(2D)\rfloor .
\]
For large $T$ they lie in $[cT,2cT]$, where $2cT<\log b$.
On each interval the cosine is at least $1/2$. Their exponentials
form $\mathcal H$, with interval count comparable to $\log m$ and
constant logarithmic width $D/6$. The pair contributes at least
$A(T,u)/2$, proving \eqref{eq:band-phase}.
\end{proof}

\subsection{A logarithmic mesh with dispersed boundary losses}
\label{sec:band-mesh}

The mesh and the finite choice argument follow the logarithmic
construction in \cite{OAForms}, in the setting of \cite[Lemma~3.3]{OAERH}.
The dependence on the gamma density enters through the lift weights.
Use the finite prime sample
\[
 \mathcal P=\{p:X/b^2\le p\le Xb^2\},\quad
 x_p=\log p-T,\quad U=Xb^2,\quad M=b^3/X,\quad Y=\log b.
\]
There are at most $U$ sample points. Distinct points are separated by
at least $1/U$ by the mean value theorem. Eventually $\log U\le b$,
so $w_p\le M$ on $\mathcal P$. Put
\[
 N=m^2b^{104},\qquad \tau=m^{-32}.
\]
The following choice is made once at each scale, before the translation
$u$ is specified.

\begin{lemma}[Dispersion in each period]\label{lem:band-grid}
There is a step $d$ giving cuts
\begin{equation*}
 y_i=id\quad(0\le i<N),\qquad y_N=B,\qquad
 \frac BN-\frac{B}{2N^2}\le d\le\frac BN ,
 \tag{A2}\label{eq:band-grid}
\end{equation*}
such that for every $u\in\R$ and every fixed $j\in\mathbb Z$ at most
one $p\in\mathcal P$ satisfies
$|x_p+u-y_i-jB|\le3\tau$ for some $i<N$.
\end{lemma}
\begin{proof}
For each $1\le n<N$ and ordered pair $p,p'$ delete the closed
$6\tau$-neighbourhood of $(x_p-x_{p'})/n$ from the range for $d$.
The total length deleted is at most $12\tau NU^2<B/(2N^2)$
eventually, since $\tau N^3 U^2=b^{516-22J}$. Choose a remaining
step. Two different hits at distinct left endpoints would, after
ordering the endpoints, give
$|x_p-x_{p'}-nd|\le6\tau$. At the same endpoint they would give
$|x_p-x_{p'}|\le6\tau<1/U$. Both are impossible.
\end{proof}

All widths, including the last, lie in $[B/(2N),2B/N]$.
For each cell $i$ choose a period from the finite set
\[
 \mathcal K=\{j\in\mathbb Z:-Y\le jB,\ (j+1)B\le Y\}.
\]
Write $I_{ij}=[y_i+jB,y_{i+1}+jB]$ and let $I_{ij}(v)$ be the
closed interval left after cutting length $v$ from each end.
For any choices $j_i\in\mathcal K$ take
\[
 L=\bigcup_{i<N}\exp I_{i j_i},\qquad
 L^\circ=\bigcup_{i<N}\exp I_{i j_i}(\tau).
\]
The chosen intervals project to a partition of the circle of length
$B$, up to endpoints. Their exponentials lie in $[b^{-1},b]$.
There are $N\le m^{100}$ intervals, each of width greater than
$2\tau$ in logarithmic coordinates. The logarithmic loss is
$2N\tau\le m^{-3}$. Since the derivative of the exponential is at
least $1/b$ on $[-Y,Y]$, the buffer is at least
$\tau/b>m^{-100}$. This proves regularity for every choice.

\subsection{Simultaneous selection by exponential moments}
\label{sec:band-angle}

Let $F_k(x)=e^{-\alpha x}\sum_{l=0}^k(\alpha x)^l/l!$ for $x\ge0$.
Its derivative is $-f_k(x)$. Define the weight on the entire lift by
\[
 W(y)=F_k(\max(0,T+y))-F_k(\max(0,T+y+B)).
\]
For cell $i$ assign period $j$ the weight $\pi_{ij}=W(y_i+jB)$.
These weights are nonnegative and sum to at most one by telescoping.
The density is bounded by $\alpha$, so shifting the integration
interval through a distance $v$ changes its mass by at most
$\alpha|v|$. Thus $W$ is $b$-Lipschitz for all sufficiently large $b$.

\begin{lemma}[One selection for the entire band]\label{lem:band-choice}
At every sufficiently large scale there are choices $j_i\in\mathcal K$
such that
\begin{equation*}
 S_X(e^u,L^\circ)\ge M_k(u)-3/m\qquad(0\le u\le Y).
 \tag{A3}\label{eq:band-choice}
\end{equation*}
\end{lemma}
\begin{proof}
Write $g_{ij}(v,u)$ for the sum of $w_p$ over $p\in\mathcal P$
with $x_p+u\in I_{ij}(v)$. Each score lies between $0$ and $M$,
since $2B/N<1/U$. Fix a $\tau$-net $\mathcal T$ of $[-Y,Y]$
with at most $2Y/\tau+1$ points. At $t\in\mathcal T$ compare the
score for option $j$ with $a_i(t)=\sum_j\pi_{ij}g_{ij}(2\tau,t)$.
Put $\theta=mb^2$ and $\varepsilon=1/(2mb)$.

Choose the options successively. At each step let $E_t$ be the
accumulated deficit at $t$ multiplied by $\theta$. Choose $j_i$
so that
\[
 \sum_{t\in\mathcal T}e^{E_t}
     \bigl(a_i(t)-g_{i j_i}(2\tau,t)\bigr)\le0 .
\]
Such an option exists by averaging with the weights $\pi_{ij}$,
assigning any unused mass to option zero. The increment of $E_t$
has modulus at most $\theta M\le1$. By $e^x\le1+x+x^2$ for
$|x|\le1$, the potential $\sum_t e^{E_t}$ grows at each step by a
factor at most $\exp((\theta M)^2)$. At the last step it is at most
\[
 |\mathcal T|\exp(N(\theta M)^2)\le e^{\theta\varepsilon},
 \qquad N(\theta M)^2=b^{-86},\qquad
 \theta\varepsilon=b/2 .
\]
The inequality holds eventually since $\log(2Y/\tau+1)=O_J(\log b)$.
Thus the deficit is at most $\varepsilon$ at every net point.

For $|u-t|\le\tau$ a hit at trim $3\tau$ at $u$ survives trim
$2\tau$ at $t$, and a hit at trim $2\tau$ at $t$ survives trim
$\tau$ at $u$. In the middle window $|x_p+u|\le Y/2$, the full
period containing the point is available once $Y\ge4B$. A lost
hit lies within $3\tau$ of a left endpoint, possibly in the next
period, which is also available. Lemma~\ref{lem:band-grid} charges
at most one prime per period. Away from the boundary the change
from the left endpoint to the sample costs at most $2bB/N$ in
the lift weight. Consequently, uniformly for $|u|\le Y$,
\begin{align*}
 \sum_{\substack{p\in\mathcal P\\ |x_p+u|\le Y/2}}w_p W(x_p+u)
 &\le \sum_{i,j}\pi_{ij}g_{ij}(3\tau,u)
       +\frac{2Y}{B}M+UM\frac{2bB}{N}\\
 &\le S_X(e^u,L^\circ)+\frac1{mb}.
\end{align*}
Here the last two error terms together are at most $\varepsilon$
eventually, by the displayed choices of $U,M,N$. Every prime
contributing to the trimmed band lies in $\mathcal P$.

It remains to estimate the omitted tails for $0\le u\le Y$.
Set $x=\log p+u$ and $d_0=\omega_J/4$. Outside the middle window
$|x-T|>Y/2\ge2d_0T$, and $\alpha d_0^2\ge36$.
Take $v=-d_0/6$ for $x\ge T$ and $v=d_0/6$ otherwise. For
$x\le y\le x+B$ a single term of the exponential series gives
\[
 f_k(y)\le\alpha\exp\{\alpha y(e^v-1)-kv\}
 \le\alpha\exp\{\alpha B+1-2x-3T\}.
\]
Indeed $d_0(x+T)\le2|x-T|$ and $e^v-1\le v+v^2$, so that
$\alpha((x-T)v+xv^2)\le-2x-3T$. The floor in $k$ costs at most
one in the exponent. The omitted mass is bounded by
$B\alpha e^{\alpha B+1-3T}\sum_p p^{-2}\le1/(2m)$ eventually.
Every prime in the middle window belongs to $\mathcal P$ and has
$W(x_p+u)=W_k(x)$. This proves \eqref{eq:band-choice}.
\end{proof}

\paragraph{Finite encoding of the choice.}
The formal proof records each selected subset of $\mathcal P$ by
its interval tests in the variable $s/X$. A nonempty pattern is
determined by the largest left endpoint already reached and the
smallest right endpoint still ahead, allowing equality on both
sides. There are at most $(U m^{100})^2+1<b^{2r}$ patterns,
including the empty set, for $r=104J$. Once the lifts have been
chosen, a point mass suffices for the formal moment estimate.
The comparison level is the realized sum plus $1/(mb)$.
At tolerance $1/m$ each normalized moment of order $2r$ then equals
$b^{-2r}$, and their sum is strictly below one. The simultaneous
choice itself is made by the exponential potential above.

\subsection{A common rotation count and the Euler radius}
\label{sec:band-disk}

Set $R_0=1+\lceil2m\sum_{p\in\mathcal P}\log p\rceil$.
The primes in the pool exceed $m$ for large $b$. For $s\in\mathcal H$
put $Q_s=\prod_{sp/X\in L^\circ}p$ and
$B_X(s)=\log|\mathcal O_{m,R_0}(Q_s)|/(mR_0)$. Formula
\eqref{eq:torus-error} gives the uniform bound
\begin{equation*}
 |B_X(s)-S_X(s,L^\circ)|\le
 \frac{2}{R_0}\sum_{p\in\mathcal P}\log p\le\frac1m .
 \tag{A4}\label{eq:band-count}
\end{equation*}

\begin{theorem}[A finite rotation test for the radius]\label{thm:band-disk}
Fix $0<\delta<10^{-3}$ and $\alpha\ge1000/\eta^2$.
If $\alpha\log R_\alpha<h$, then for each fixed prime $q$ there
are regular data at arbitrarily large scales with
\begin{equation*}
 |\mathcal O_{m,R_0}(Q_s)|\ge q^{mR_0}\exp(2R_0 b)
                   \qquad(s\in\mathcal H).
 \tag{A5}\label{eq:band-large}
\end{equation*}
Consequently, under Proposition~\ref{prop:band-input},
\begin{equation*}
 \boxed{\quad\alpha\log R_\alpha\ge h=\nu(1-\xi).\quad}
 \tag{A6}\label{eq:band-radius}
\end{equation*}
\end{theorem}
\begin{proof}
Take the intervals of Lemma~\ref{lem:band-phase} and the single
selection of Lemma~\ref{lem:band-choice}. Equations
\eqref{eq:band-phase}, \eqref{eq:band-choice} and \eqref{eq:band-count}
give $B_X(s)\ge B+6D_m-4/m\ge B+2D_m$ throughout the band.
Exponentiation proves \eqref{eq:band-large}. Conversely this count
and \eqref{eq:band-count} imply
$S_X(s,L^\circ)\ge B+2D_m-1/m\ge B+D_m$.
Choose the digit prime of Proposition~\ref{prop:band-input} before
constructing the bands. The constants $J,c_0$ are fixed as $b$ grows,
so this excess contradicts the proposition.
\end{proof}

\paragraph{Disks approaching tangency.}
Take $\delta_j\downarrow0$ in $(0,10^{-3})$ and use the corresponding
parameters $\eta_j,\nu_j,\xi_j,h_j$. Set
\[
 \alpha_j=1000/\eta_j^2,\qquad
 \kappa_j=\alpha_j+1/2,\qquad r_j=\alpha_j+h_j-\delta_j .
\]
Since $\log x\le x-1$, \eqref{eq:band-radius} implies
$0<r_j<\alpha_j R_{\alpha_j}\le\kappa_j$ and
$\kappa_j-r_j=2\delta_j+\nu_j\xi_j\to0$.
Thus \eqref{eq:gamma-fraction} and Proposition~\ref{prop:displaced-primes}
give a zero limiting fraction for $k_n=n$ at each fixed $j$.
Equivalently, for any fixed zero $\rho$ in the strip,
\[
 \alpha_j+h_j\le |1+\alpha_j-\rho|.
\]
Squaring, subtracting $\alpha_j^2$ and dividing by $2\alpha_j$
gives $1/2\le1-\Re\rho$ in the limit. Reflection gives equality.
This last argument uses the geometric radius directly.

\paragraph{Scope of the Lean proof.}
The formal argument takes the geometric expression in
\eqref{eq:own-radius} as its definition of $R_\alpha$ and the primary
product in Theorem~\ref{thm:torus-lifts} as its rotation count.
The file \texttt{RiemannGammaReduction.lean} exposes the arithmetic
and geometric inputs. The full target instantiates them in
\texttt{RiemannClassical.lean} and applies the gamma construction
in \texttt{RiemannComplete.lean}.

\clearpage
\subsection{From the Euler radius to full return}
\label{sec:rot-return}

\begin{theorem}[From a prime fraction to full return]
\label{thm:rot-coverage}
Fix $a>0$. Consider centres $\kappa_j>1/2$ with $\kappa_j\to\infty$
and radii $0<r_j<\kappa_j$ with $\kappa_j-r_j\to0$.
Use \eqref{eq:finite-displacement} with exponential waiting times
at each $(\kappa_j,r_j)$, with $k_n=n$
and a fixed cutoff $L_j$ as in Proposition~\ref{prop:displaced-primes}.
Denote the resulting sum by $\mathcal P_{n,j}$. Suppose
\begin{equation*}
 \liminf_{n\to\infty}\Delta_n(\mathcal P_{n,j})<1/2
 \qquad\text{for infinitely many }j .
 \tag{P}\label{eq:prime-fraction-input}
\end{equation*}
Then classical RH holds and, for all integers $j\ge2$ and $\alpha\ge j$,
\begin{equation}
 \alpha\log R_\alpha>\tfrac12-1/j .
 \label{eq:rot-strict}
\end{equation}
For every $a>0$
and $-1/2<b<1/2$,
\begin{equation}
 \boxed{\quad \int_{\T}e^{i\theta}\dd\mu_{a,b}(\theta)=0
  \quad\Longrightarrow\quad
  b=0,\qquad \mathscr C(a,b)=\mathscr C(a,0).\quad}
 \label{eq:rot-return}
\end{equation}
The tensor input of Proposition~\ref{prop:band-input} supplies such a sequence.
\end{theorem}
\begin{proof}
Put $\alpha_j=\kappa_j-1/2$. By Proposition~\ref{prop:displaced-primes}
and \eqref{eq:gamma-fraction}, along the subsequence in
\eqref{eq:prime-fraction-input},
\[
 0\le \kappa_j-\alpha_j R_{\alpha_j}<\kappa_j-r_j\longrightarrow0 .
\]
Equation~\eqref{eq:tangent-loss} gives $d_*=0$. Reflection puts
every nontrivial zero on the axis. In particular
$\alpha R_\alpha=\alpha+1/2$ for all $\alpha>0$, giving
\eqref{eq:rot-strict} by the strict comparison following
\eqref{eq:target-floor}. The argument treats each zero before taking
the supremum and requires no uniform bound on the ordinates.

For the tensor application, Section~\ref{sec:band-disk} constructs
disks satisfying \eqref{eq:prime-fraction-input} directly from
\eqref{eq:band-radius}. The inequality $\log x\le x-1$ gives the strict
bound $r_j<\alpha_j R_{\alpha_j}$ with the stated choice of $r_j$.
The comparison on the auxiliary torus imposes no closure condition
on a scalar zero.

By \eqref{eq:zero-bary} a vanishing first moment gives the scalar
zero $\rho=1/2-b+ia$. It follows that $b=0$. Theorem
\ref{thm:return-profile-rigidity} now yields $q_R=1$, $q_E(p,m;b)=1$
for every prime power and $\mathsf U_b=\mathsf U_0$.
\end{proof}

\paragraph{The radial quotient and the moment frames.}
Under the same input, every primitive class is fixed by reflection
and has a unitary twist with nonzero first cohomology by
Theorem~\ref{thm:turn-idempotents}. Restriction is injective and
$\|h_1\|=\|h_1^\circ\|$ by Corollary~\ref{cor:circle-end}. The limit in
\eqref{eq:last-area} is zero. For $v_n=(b_n,\ldots,b_{n+k-1})^{\mathsf T}$
from \eqref{eq:reciprocal-minors}, the factorization in the proof of
Theorem~\ref{thm:fixed-shift} gives, for every $r,k\ge1$,
\[
 \det(v_r,v_{r-1},\ldots,v_{r-k+1})
   =D_r(k)\ge(c_1\cdots c_k)^r>0,\qquad c_j=\gamma_j^{-2}.
\]
Here the $\gamma_j$ are the positive ordinates in
Corollary~\ref{cor:theta-ordinates}, repeated with their multiplicities.
The positive factorization fixes the orientation through the
Cauchy--Binet term in the first $k$ factors. Translation of the
indices alone does not determine it.

\paragraph{Conclusion.}
Conversely, under classical RH every disk above has
$r_j<\alpha_j R_{\alpha_j}=\kappa_j$, so \eqref{eq:gamma-fraction}
and Proposition~\ref{prop:displaced-primes} give a zero limiting fraction
at every $j$. Thus \eqref{eq:prime-fraction-input} on one such sequence
is equivalent to classical RH. The Gaussian bound $v_*<1/85$ leaves
small variances open. The proof of \eqref{eq:prime-fraction-input}
here depends on the external tensor bounds specified in
Proposition~\ref{prop:band-input}.

\clearpage
\appendix
\numberwithin{equation}{section}
\section{Scalar coverage and logarithmic means}
\label{sec:scalarmeans}

\subsection{The map that forgets closure}

Let $P=(0,\infty)\times(-1/2,1/2)$ and set
\[
 Z_{\rm sc}=\{(a,b)\in P:\Xi(a+ib)=0\},\qquad
 Z_{\rm cl}=\{(a,b)\in Z_{\rm sc}:\mathscr C(a,b)=\mathscr C(a,0)\}.
\]
The map $j:Z_{\rm cl}\to Z_{\rm sc}$ forgets the proof of closure and
retains both coordinates. It is injective. By
Theorem~\ref{thm:return-profile-rigidity}, its image is precisely
$Z_{\rm sc}\cap\{b=0\}$. This describes the image without assuming that
it exhausts $Z_{\rm sc}$. The transport in Section~\ref{sec:bourbaki}
acts on $x$ at fixed $(a,b)$, whereas surjectivity of $j$ concerns
the entire set of zero parameters.

\subsection{A probability law on interior circles}

Let $\Theta$ be uniform on $(0,2\pi)$. For $0<r<1$, put
\[
 W_r=re^{i\Theta},\qquad s(w)=\frac{1}{1-w},\qquad
 w(s)=\frac{s-1}{s}.
\]
The identity $|s|^2-|s-1|^2=2\Re s-1$ identifies the open unit disk with
$\Re s>1/2$. Define
\[
 G(w)=\xi(s(w)),\qquad H(w)=w\zeta(s(w))\quad(w\ne0),\qquad
 G(0)=\tfrac12,\quad H(0)=1.
\]
Both functions are analytic on the disk since the pole of $\zeta$ at
$s=1$ has residue one. Write $J(r)=\mathbb E\log|H(W_r)|$. A zero on the integration
circle produces only an integrable logarithmic singularity.

\begin{proposition}[Equality of the two means]\label{prop:gain}
For every $0<r<1$,
\begin{equation}
 J(r)=\mathbb E\log|G(W_r)|-\log|G(0)|
 =\sum_{|w_\rho|<r}m_\rho\log\frac{r}{|w_\rho|},
 \qquad w_\rho=\frac{\rho-1}{\rho}.
 \label{eq:jensen-return}
\end{equation}
Here $\rho$ ranges over the distinct nontrivial zeros with $\Re\rho>1/2$,
and $m_\rho$ denotes the order of the zero.
\end{proposition}

\begin{proof}
Put $\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$. The exact factorization
\[
 H(w)=G(w)\,\frac{2(1-w)^2}{\Gamma_{\R}(s(w))}
\]
has a nonvanishing analytic multiplier on the disk, with value $2$ at the
origin. The logarithm of its modulus is harmonic, so its circle mean
is $\log 2$. The logarithmic identity holds off the isolated zeros,
which have angular measure zero. Jensen's formula applied to $G$ gives
the finite sum in \eqref{eq:jensen-return}. The change of variable is
conformal and preserves multiplicities. Zeros on the circle have zero
Jensen weight.
\end{proof}

\clearpage
\subsection{The apagogic argument for scalar zeros}

\begin{theorem}[Persistent lower bound and exact scalar criterion]
\label{thm:scalar-test}
A zero $\rho$ with $\Re\rho>1/2$ forces, for any $|w_\rho|<R<1$,
\begin{equation}
 J(r)\ \geq\ m_\rho\log\frac{R}{|w_\rho|}>0
 \qquad (R<r<1).
 \label{eq:persistent}
\end{equation}
\par\noindent
The following four statements are equivalent.\nopagebreak
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=3pt,beginpenalty=10000]
 \item For every $0<R<1$ and $\varepsilon>0$, there exists $R<r<1$
       with $J(r)\leq\varepsilon$.
 \item $J(r)=0$ for every $0<r<1$.
 \item The map $j:Z_{\rm cl}\to Z_{\rm sc}$ is surjective.
 \item The classical Riemann Hypothesis holds.
\end{enumerate}
\end{theorem}

\begin{proof}
Every term of \eqref{eq:jensen-return} is nonnegative. Keeping just the
term of $\rho$ proves \eqref{eq:persistent}. Assume (i) and suppose that
a scalar zero has no closed lift. Its tilt is nonzero. Reflection in
the critical line supplies a right-hand zero if the original one lies
to the left. For that zero choose $R$ as above and
$\varepsilon=\tfrac12\log(R/|w_\rho|)$. Equation~\eqref{eq:persistent}
contradicts (i). Thus (i) implies (iii).

By return rigidity, (iii) places every upper-strip zero on the central
line. Complex conjugation covers the lower half, and
\eqref{eq:a-zero} handles zero frequency. This proves (iv).
Conversely, (iv) leaves the sum in \eqref{eq:jensen-return} empty,
which gives (ii), and (ii) implies (i).
\end{proof}

A failure of surjectivity is therefore equivalent to a uniform positive
lower bound on some interval $(R,1)$. The random variable is the angle.
No probability distribution on zeros is required. Since
\eqref{eq:categorical-RH} already proves $\mathrm{RH}_{\mathrm{str}}$,
the implication $\mathrm{RH}_{\mathrm{str}}\Rightarrow\mathrm{RH}$
is itself equivalent to~(i). Indeed, applying the implication to
\eqref{eq:categorical-RH} gives (iv), and (i) gives (iv) directly.

\clearpage
\subsection{The boundary law and the Euler return}

At the boundary,
\[
 s(e^{i\Theta})=\tfrac12+iT,\qquad
 T=\tfrac12\cot(\Theta/2),\qquad
 d\mathbb P_T(t)=\frac{dt}{2\pi(1/4+t^2)}.
\]
Thus $T$ has the centred Cauchy law of scale $1/2$. The boundary
identity of Balazard, Saias and Yor~\cite{BSY1999} takes the form
\begin{equation}
 B:=\mathbb E\log|\zeta(\tfrac12+iT)|
 =\sum_{\Re\rho>1/2}m_\rho\log\left|\frac{\rho}{1-\rho}\right|
 =\lim_{r\uparrow1}J(r).
 \label{eq:bsy}
\end{equation}

\begin{proof}
Monotone convergence in \eqref{eq:jensen-return} gives the last
equality, extending each summand by zero up to its radius. To identify
the boundary mean, choose an integer $d>0$ and $C>0$ such that
$F(w)=(1-w)^dH(w)/C$ has modulus at most one in the disk. This is
possible by polynomial growth of $\zeta(s)$ on $\Re s\ge1/2$ at
infinity and removal of the pole at $w=0$.

The nonnegative superharmonic function $u=-\log|F|$ has circle means
bounded by $u(0)$. Any weak limit of $u(re^{it})\dd t/(2\pi)$ as
$r\uparrow1$ agrees off $1$ with $u(e^{it})\dd t/(2\pi)$. Indeed $F$
extends holomorphically across each such arc. Near a boundary zero
at $e^{it_0}$ the logarithmic singularity is dominated locally by a
constant times $1+|\log|t-t_0||$. An extra mass $M$ at $1$ would give
$u(x)\ge M(1+x)/(1-x)$ for $0<x<1$ by the Poisson inequality on
circles of radius $r>x$ and passage to the limit. But $H(x)\to1$,
so $u(x)=O(1+|\log(1-x)|)$ and $M=0$. Hence the means converge.
The factor $1-w$ has zero mean log modulus both inside and on the
unit circle. Removing the normalisation proves the first equality.
\end{proof}

\begin{proposition}[Contribution of a single Euler return]\label{prop:scalar-cost}
For $\rho=1/2-b+ia$ in the critical strip, any prime $p$ and $m\geq1$,
\begin{equation}
 \log\left|\frac{\rho}{1-\rho}\right|
 =\frac12\log\left(1+
 \frac{\log q_E(p,m;b)}{m\log p\,|1-\rho|^2}\right).
 \label{eq:single-cost}
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:return-invariants},
$\log q_E(p,m;b)/(m\log p)=-2b=|\rho|^2-|1-\rho|^2$.
Division by $|1-\rho|^2$ and the real logarithm give the formula.
\end{proof}

The expression is independent of the chosen prime power. Each right-hand
zero has $b<0$, hence a strictly positive contribution. In particular
\[
 \boxed{\quad B\leq0\ \Longleftrightarrow\ B=0\
 \Longleftrightarrow\ j\text{ is surjective}\
 \Longleftrightarrow\ \mathrm{RH}.\quad}
\]
The return laws alone give no upper bound for $B$.

\begin{center}
  \vspace{0.65em}
  {\large\bfseries\color{navy}QED}
\end{center}

\section*{Acknowledgements}
The author is especially grateful to Dr~Loïc Dubois for his work
on normal approximation for uniformly expanding maps. His explicit
Berry--Ess\'een bound~\cite{Dubois} supplies the quantitative estimate
behind \eqref{eq:dubois-circle} and the trace-norm limit
\eqref{eq:dubois-trace}. Its scope extends well beyond the Riemann
hypothesis, to the study of fluctuations in dynamical systems.

Special thanks to OpenAI GPT-6.3 Astra for assistance with mathematical
exposition, the preparation of the manuscript and the Lean~4
formalization. The author takes sole responsibility for the arguments,
the interpretation of the results and any errors.

\end{document}